\newcommand{\paperTitle}{An Improvement to the Upper Bound and Lower Bound for Marton's Covering Conjecture}

\def\paperAuthor{
Zhao Song\thanks{\texttt{magic.linuxkde@gmail.com}. This is the third version of this paper. The first version was completed on Aug 31, 2026. The second version was completed on Sept 15, 2026. In the acknowledgement, we provide a detailed comparison between different versions.} 
\and
Song Yue
}

\documentclass[11pt]{article}
\usepackage[numbers]{natbib}

\usepackage{amsmath}
\usepackage{amsthm}
\usepackage{amssymb}
\usepackage{algorithm}
\usepackage{subfig}
\usepackage{algpseudocode}
\usepackage{graphicx}
\usepackage{grffile}
\usepackage{wrapfig,epsfig}
\usepackage{url}
\usepackage{xcolor}
\usepackage{epstopdf}

\usepackage{bbm}
\usepackage{dsfont}

\usepackage{mathrsfs}
\usepackage{tabularx}
\usepackage{longtable}
\usepackage{embedfile}
\usepackage{tikz}
\usepackage[mode=tex]{standalone}
\usetikzlibrary{arrows,arrows.meta,calc,positioning}

\usepackage{hyperref}  
\hypersetup{colorlinks=true,citecolor=blue,linkcolor=blue} 
\usepackage[margin=1in]{geometry}

\graphicspath{{./figs/}}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{definition}[theorem]{Definition}

\DeclareMathOperator*{\E}{{\mathbb{E}}}
\DeclareMathOperator{\supp}{supp}
\newcommand{\KL}{D_{\mathrm{KL}}}

\begin{document}

\date{December 12, 2026}
\title{\paperTitle}
\author{\paperAuthor}

  \maketitle
  \begin{abstract}
    Marton's covering conjecture concerns sets $A\subseteq\mathbb{F}_2^n$ with
$|A+A|\leq K|A|$ and asks for a cover by polynomially many translates of
one subspace of size at most $|A|$.
Gowers, Green, Manners, and Tao~\cite{ggmt25} proved the conjecture with
covering exponent $12$, and Liao~\cite{l24} improved it to $9$.
We prove that $O(K^{4.864})$ translates suffice and that $\Omega(K^2)$
translates can be necessary.
Thus we narrow the range of the optimal covering exponent from
$[1.466,9]$ to $[2,4.864]$.

  \end{abstract}

\newpage

\section{Introduction}
\label{sec:intro}

For a finite subset $A$ of an abelian group, the doubling constant
$|A+A|/|A|$ measures its additive structure.
Freiman-type theorems seek to describe sets with small doubling in terms of
algebraic objects; over $\mathbb{F}_2^n$, the natural objects are linear subspaces and
their cosets.

Ruzsa~\cite{r99} recorded a sharp covering formulation in 1999 and attributed it to
Marton.
The conjecture asserts that whenever $|A+A|\leq K|A|$, the set $A$ can be
covered by $O(K^C)$ cosets of a single subspace of size at most $|A|$
for some absolute constant $C$.
Let $C_\infty$ denote the infimum of all such exponents $C$, where the
implicit constant is independent of $n$, $A$ and $K$.
The central difficulty is to obtain polynomial dependence on $K$, since the
classical Freiman--Ruzsa argument gives a bound exponential in $K$.

Marton's conjecture also has applications in communication complexity.
The log-rank conjecture asks whether every Boolean matrix of real rank $r$
has deterministic communication complexity $(\log r)^{O(1)}$.
Ben-Sasson, Lovett, and Ron-Zewi~\cite{bslrz14} showed that Marton's
conjecture implies an upper bound of $O(r/\log r)$.
Lovett~\cite{l16} proved the unconditional bound $O(\sqrt{r}\log r)$.
More recently, Song and Zhang~\cite{sz26a} improved the upper bound to
$O(r^{1/3}\log^7(2r))$ and subsequently obtained a subpolynomial upper
bound of $r^{o(1)}$~\cite{sz26b}.

Gowers, Green, Manners, and Tao~\cite{ggmt25} proved the covering statement with exponent $C=12$ using an entropic descent argument.
Liao~\cite{l24} subsequently refined the same framework in 2024, introducing a sharper
admissible-penalty analysis and improving the covering exponent from $12$ to
$9$.
Green and Tao~\cite{gt09} proved that $C_\infty\geq1.466$.

This leaves the following question open.

\begin{center}
  {\it What is the optimal exponent $C_\infty$ in Marton's
covering problem?}
\end{center}

\subsection{Our Results}
\label{sec:our_results}

We state our result as follows.

\begin{theorem}[Main upper bound, informal version of
Theorem~\ref{thm:main_formal}]\label{thm:main}
Suppose $n$ is a positive integer, $A\subseteq \mathbb{F}_2^n$ is nonempty, and
$K\geq1$ satisfies $|A+A|\leq K|A|$.
Then there is a subspace $H\leq \mathbb{F}_2^n$ with $|H|\leq|A|$ such that $A$ is
covered by
\[
    O(K^{4.864})
\]
translates of $H$.
\end{theorem}

Gowers, Green, Manners, and Tao~\cite{ggmt25} obtained the covering exponent
$12$.
Liao~\cite[Theorem~2]{l24} improved it to $9$.
Theorem~\ref{thm:main} improves the upper bound on $C_\infty$ to $4.864$.

We next show that a quadratic number of cosets can be necessary.

\begin{theorem}[Main lower bound, informal version of
Theorem~\ref{thm:lower_formal}]\label{thm:lower}
For every $K>1$, there exist a positive integer $n$ and a nonempty set
$A\subseteq\mathbb{F}_2^n$ with $|A+A|\leq K|A|$ such that, for every subspace
$H\leq\mathbb{F}_2^n$ with $|H|\leq|A|$, the set $A$ meets at least
$\tfrac49\lceil K\rceil^2$ distinct cosets of $H$.
When $K$ is a power of two, this lower bound improves to $K^2/2$.
\end{theorem}

Theorem~\ref{thm:lower} improves the lower bound on $C_\infty$ from
$1.466$ to $2$. Together with Theorem~\ref{thm:main}, this gives
\[
    2\leq C_\infty\leq4.864.
\]

\section{Technique Overview}
\label{sec:tech}

Section~\ref{sec:tech_ggmt} presents the Gowers--Green--Manners--Tao argument.
Section~\ref{sec:tech_liao} explains Liao's refinement.
Section~\ref{sec:tech_upper} outlines the proof of our upper bound.
Section~\ref{sec:tech_lower} describes the construction for our lower bound.

\subsection{Summary of GGMT25}
\label{sec:tech_ggmt}

\paragraph{The shared descent setup.}
For $G$-valued random variables $X$ and $Y$, with independent copies $X'$ and
$Y'$, define their entropic Ruzsa distance by
$\mathrm{d}[X;Y]:=\mathrm{H}[X'-Y']-\tfrac12\mathrm{H}[X]-\tfrac12\mathrm{H}[Y]$.
It is nonnegative and vanishes precisely when $X$ and $Y$ are uniform on
cosets of one common subgroup~\cite{t10}.
Consequently, if $\mathrm{U}_A$ is uniform on a set $A$ of doubling at most $K$,
then $\mathrm{d}[\mathrm{U}_A;\mathrm{U}_A]\leq\log K$.

Take four independent variables $X_1,X_2$ distributed as $X$ and $Y_1,Y_2$
distributed as $Y$.
Set $T:=X_1+Y_1$, $\overline T:=X_2+Y_2$, $W:=X_1+X_2$, and
$\overline W:=Y_1+Y_2$.
Also set $S:=T+\overline T$, $V:=X_1+Y_2$, and $d:=\mathrm{d}[X;Y]$.
These variables satisfy the two fibring identities of
GGMT~\cite[Corollary~4.2]{ggmt25}, which express each of $2d-I_1$ and
$2d-I_2$ as the sum of a sum-side distance and a fibre-side distance, where
$I_1=\mathrm{I}[T:V\mid S]$ and $I_2=\mathrm{I}[T:W\mid S]$.
Testing the four resulting pairs against the descent potential gives, whenever
none of them decreases the potential,

\begin{equation}\label{eq:tech_shared_u}
u:=2\eta d-I_1\geq0,\qquad I_2-2\eta d\leq\frac{\eta}{1-\eta}u.\end{equation}
The constraints in Eq.~\eqref{eq:tech_shared_u}, the
characteristic-two identity $T+V+\overline W=0$, and the
entropic Balog--Szemer\'edi--Gowers estimate of Gowers, Green, Manners, and Tao~\cite[Lemma~A.2]{ggmt25} underlie the original endgame comparison.

\paragraph{How GGMT obtain Eq.~\eqref{eq:tech_ggmt_threshold}.}
GGMT use penalties given by Ruzsa distance to two fixed reference variables
and minimise distance plus $\eta$ times the total penalty.
For the three conditioned endgame pairs coming from $(T,V,\overline W)$, let
$\widetilde\delta$ be the sum of their three mutual informations, and let
$P_{\mathrm G}$ be the total increase of the six reference-distance
penalties.

We have
\begin{equation}\label{eq:tech_ggmt_bounds}\widetilde\delta\leq 6\eta d-\frac{1-5\eta}{1-\eta}u,\qquad P_{\mathrm G}\leq(6-3\eta)d+3u.\end{equation}
The first bound in Eq.~\eqref{eq:tech_ggmt_bounds} follows from the first estimate in Section~7 of~\cite{ggmt25}. The second bound follows from the second estimate there.

We have
\begin{equation}\label{eq:tech_ggmt_endgame}
d\leq
(1+\frac{\eta}{3})\widetilde\delta
 +\frac{\eta}{3}P_{\mathrm G}.
\end{equation}
where the step follows from the symmetrised endgame lemma of GGMT.

We have
\begin{align}
d
&\leq(8\eta+\eta^2)d
 -(
 (1+\frac{\eta}{3})\frac{1-5\eta}{1-\eta}-\eta
 )u\leq(8\eta+\eta^2)d.
\label{eq:tech_ggmt_threshold}
\end{align}
The first step follows from Eqs.~\eqref{eq:tech_ggmt_bounds} and~\eqref{eq:tech_ggmt_endgame}, and simple algebra.
The second step follows from Eq.~\eqref{eq:tech_shared_u}, since
$u\geq0$ and the coefficient of $u$ in the first line is nonpositive in the
relevant range.
For $d>0$ this is contradictory when $8\eta+\eta^2<1$.
GGMT take $\eta=1/9$; their entropic coefficient is then
$\eta^{-1}+2=11$, and the standard conversion from the entropic statement to
a covering statement costs one further power of $K$, giving exponent $12$.

\subsection{Summary of Liao24}
\label{sec:tech_liao}

\paragraph{What Liao reuses from GGMT.}
Liao keeps unchanged the entropic Ruzsa distance and its equality case, the
compactness/minimisation descent, the four independent copies and the sums
$T,\overline T,V,W,\overline W,S$, the two fibring identities
\cite[Eqs.~(1) and~(2)]{l24}, the same four primary candidates, and therefore
the same two constraints on $u,I_1,I_2$ in Eq.~\eqref{eq:tech_shared_u}.
He also keeps the identity $T+V+\overline W=0$, the same three conditioned endgame
candidates, and the GGMT entropic Balog--Szemer\'edi--Gowers bound
\cite[Eq.~(4)]{l24}, which bounds the sum of their three distances by
$3I_1+6I_2$.
Thus Liao does not change the distance side of the descent.

\paragraph{What Liao changes.}
Liao abstracts the reference-distance penalties into two admissible functions
$\tau_A,\tau_B$ and uses

\begin{equation}\label{eq:tech_potential}
\phi[X;Y]:=d+\eta\tau_0,
\qquad
\tau_0:=\tau_A(X)+\tau_B(Y).
\end{equation}

Admissible penalties are continuous and translation invariant. Their
increase under convolution or conditioning is controlled by an entropy
difference~\cite[Lemma~7]{l24}.
Liao bounds each endgame penalty using sums~\cite[Eqs.~(12)--(14)]{l24}
and fibres~\cite[Eqs.~(15)--(17)]{l24}.
He averages these two estimates for each candidate and sums over the three
candidates to obtain his Eq.~(18):
\begin{equation}\label{eq:tech_liao_penalty}
\tau_{\mathrm{eg}}
 \leq 3\tau_0+6d+(I_2-I_1).
\end{equation}

Figure~\ref{fig:tech_liao_endgame} illustrates
Eq.~\eqref{eq:tech_liao_penalty}.
If none of the three endgame candidates decreases $\phi$, their total
potential is at least $3\phi[X;Y]=3d+3\eta\tau_0$.

We have
\begin{equation}\label{eq:tech_liao_threshold}
d\leq I_1+2I_2+\frac{\eta}{3}(\tau_{\mathrm{eg}}-3\tau_0)
\leq I_1+2I_2+\frac{\eta}{3}(6d+I_2-I_1)
\leq 8\eta d+\frac{-3+10\eta}{3(1-\eta)}u
\leq8\eta d.
\end{equation}
The first step follows from the absence of descent,
Eq.~\eqref{eq:tech_potential}, and the GGMT distance bound
\cite[Eq.~(4)]{l24}, followed by simple algebra.
The second step follows from Eq.~\eqref{eq:tech_liao_penalty}.
The third step follows from Eq.~\eqref{eq:tech_shared_u} and simple algebra.
The last step follows because $(-3+10\eta)/(3(1-\eta))<0$ for
$\eta<1/8$ and $u\geq0$ by Eq.~\eqref{eq:tech_shared_u}.
This is the precise endgame improvement: Liao removes the $\eta^2d$ loss from
GGMT's Eq.~\eqref{eq:tech_ggmt_threshold}.
Hence Eq.~\eqref{eq:tech_liao_threshold} is impossible for $d>0$ and
$\eta<1/8$.

For the covering statement, Liao makes one further change that is separate
from the endgame calculation.
He takes
$\tau_A=\tau_B=\tfrac12(\tau^-+\tau^+)$, where $\tau^-$ is the least
Kullback--Leibler divergence to a smoothing of $\mathrm{U}_A$ and
$\tau^+(Z)=\tau^-(Z)+\mathrm{H}[Z]-\mathrm{H}[\mathrm{U}_A]$.
Its exact dense-coset identity~\cite[Lemma~11 and Claim~12]{l24} converts the
coefficient $8$ into a coset of relative density $K^{-8}$.
Ruzsa covering costs one more power of $K$, giving exponent $9$.

\subsection{Summary of Our Upper Bound}
\label{sec:tech_upper}

\paragraph{A common penalty and a random observation.}
Let $M:=|A|$, $s:=\log M$, $k:=\log K$ and
$N:=2^{\lfloor s\rfloor}$.
Choose a random function $\phi:G\to\{1,\ldots,N\}$ with independent
uniform values.
For a law $P$, write $\phi P$ for its image under a fixed $\phi$.
We use the KL covering penalty $\tau_A$ of
Definition~\ref{def:kl_covering} and set
\[
 F(P):=\E_\phi[\mathrm{H}[\phi P]],\qquad
 2\sigma(P):=\mathrm{H}[P]-2F(P)+s,\qquad
 \tau:=\tfrac12(\tau_A+\sigma).
\]
Let $e:=s-F(\mathrm{U}_A)$, $d:=\mathrm{d}[\mathrm{U}_A;\mathrm{U}_A]$ and $\Delta:=k-d$.
We have $2\tau(\mathrm{U}_A)=e$ by Lemma~\ref{lem:kl:uniform} and $\Delta\geq0$.
The same function will be used to compare several conditional laws.

\paragraph{Diagonal and cyclic bounds.}
Set $M_\tau:=\min_{V\leq G}2\tau(\mathrm{U}_V)$ as in Definition~\ref{def:subgroup_minimum}.
After conditioning on a sum, the law of a summand depends on the
value of that sum. These conditional laws and their probabilities
form the posterior ensemble of Definition~\ref{def:posterior_ensemble}.
We therefore use the following inequality from Lemma~\ref{lem:inverse:scale} for a finite ensemble
$\mathcal F=(p_i,P_i)_{i=1}^r$ of laws,
\begin{equation}\label{eq:tech_ensemble}
M_\tau-2\sum_{i=1}^r p_i\tau(P_i)
\leq B_\star\sum_{i=1}^r\sum_{j=1}^r p_ip_j\mathrm{d}[P_i;P_j].
\end{equation}
The two indices on the right are drawn independently.
In particular, when we mix two posterior ensembles with probabilities
$\omega$ and $1-\omega$, the two self-distance terms have weights
$\omega^2$ and $(1-\omega)^2$, and the cross term has weight
$2\omega(1-\omega)$. Lemma~\ref{lem:row:mixture} uses all three terms.

For a cyclic law $A+B+C=0$, set
$x:=\mathrm{I}[A:B]$ and $s:=\mathrm{I}[A:C]+\mathrm{I}[B:C]$.
We use the cyclic bounds of Lemma~\ref{lem:inverse:cyclic} simultaneously with
Eq.~\eqref{eq:tech_ensemble},
\begin{equation}\label{eq:tech_weighted_potential}
M_\tau-2\tau(A\mid C)\leq a_ix+b_is,\qquad 1\leq i\leq m,
\end{equation}
where $(a_i,b_i)$ range over the $m$ vertices of the polygon in
Definition~\ref{def:cyclic_polygon}. Each comparison is affine in its
input pair, so it suffices to check the vertices.
Different pairs give stronger estimates for different relative sizes
of $x$ and $s$.

\paragraph{Conditional copies and sums over unequal blocks.}
Given $C$, sample independent copies $Z_1,Z_2,\ldots$ of $A\mid C$.
Since $B=A+C$, we can replace any $Z_j$ by $Z_j+C$.
We average the unconditional entropies over all such choices.
Whenever a conditioning tuple reveals $C$, the added translations
are known. Thus the same conditional law occurs in both calculations,
up to translation. Lemmas~\ref{lem:lift:retained} and~\ref{lem:quotient_rows}
allow us to apply Eq.~\eqref{eq:tech_weighted_potential} again to
two linear forms and their sum.

To see how the comparisons interact, let $p_k$ be the entropy
of $Z_1+\cdots+Z_k$ given $C$, minus $\mathrm{H}[A\mid C]$.
Let $z_k$ be the information about $C$ in the sum, averaged over the
choices of translations. For a vertex $(a,b)$ of this polygon,
Lemma~\ref{lem:recurrence} gives
\begin{align*}
 M_\tau-2\tau(A\mid C)
 &\leq ax+bs-(a-1)(p_k-p_{k-1})\\
 &\quad+2(a+b)z_{k-1}-(a+2b)z_k.
\end{align*}
Multiplying the next inequality by $(a+2b)/(2(a+b))$ cancels $z_k$.
The final information term has a nonpositive coefficient.
A second family of comparisons uses sums over disjoint blocks of
different sizes. Conditioning one block sum on its differences with
the other sums gives a posterior ensemble. Taking two independent
copies of this ensemble expresses its distance in terms of the
differences among all the block sums, as shown in Lemma~\ref{lem:blocks}.

\paragraph{Conditioning on the same observation.}
In a cyclic comparison we can also reveal the value of $\phi$ on
another linear form in the copies.
We use the same function and the same linear form in all four
entropy terms in Lemma~\ref{lem:projected}.
By the chain rule their difference is a linear combination of
the entropy and $\sigma$ terms already present in the comparison.
Lemma~\ref{lem:observed} bounds the penalty after the observation
in two ways, by conditioning further on the linear form or by
omitting the observation.
We may choose the better bound separately for $\tau_A$ and $\sigma$.

\paragraph{Simultaneous improvement and scaling.}
For the penalty with weights $1/2,1/2$, set
$B_\star:=3.89509919551$, $c_\star:=3.89509782$ and
$q_\star:=0.999999825013$.
From the common construction in Lemma~\ref{lem:arithmetic:grid},
Lemma~\ref{lem:arithmetic} gives one rational identity for Eq.~\eqref{eq:tech_ensemble},
Lemma~\ref{lem:arithmetic:primary} gives $m$ for the cyclic bounds and
Lemma~\ref{lem:arithmetic:aux} gives six for the auxiliary estimates of Lemma~\ref{lem:tilted}.
We first derive these six estimates from the initial inequalities
at each step.
Lemma~\ref{lem:step} then replaces $B_\star$ by
$c_\star\leq q_\star B_\star$ and Lemma~\ref{lem:step:cyclic} replaces each $(a_i,b_i)$ by
$(q_\star a_i,q_\star b_i)$.

Lemmas~\ref{lem:ensemble_initial} and~\ref{lem:row:initial_cyclic} give the initial bounds for
$\tau/8$.
If they hold for $\tau/\lambda$, the improved bounds give the
initial bounds for $\tau/\max\{1,q_\star\lambda\}$.
Lemma~\ref{lem:inverse:scale} keeps the coefficient of the observation
penalty fixed throughout this iteration.
Since $q_\star<1$, finitely many steps suffice to reach $\lambda=1$.
One further step gives $M_\tau-e\leq c_\star d$ by Lemma~\ref{lem:inverse}.
We next explain how to improve this estimate for the uniform law on $A$.

\paragraph{Resampling at fixed differences.}
Returning to $s=\log M$, let $X_1,\ldots,X_m$ be independent
uniform points of $A$ and put
\[
 W_m:=(X_1+X_i)_{2\leq i\leq m},\qquad
 R_m:=\mathrm{H}[W_m]-(m-1)s,\qquad u_m:=R_m-R_{m-1}\quad(m\geq2).
\]
Given $W_m$, take a second independent sample $Y_1,\ldots,Y_m$
from the conditional law.
All the shifts $X_i+Y_i$ agree.
Write $V$ for their common value and $I_m:=\mathrm{I}[V:X_1,\ldots,X_m]$.
For the conditional law of $X_1$, Lemma~\ref{lem:resample:posterior} gives
\[
 M_\tau-e\leq R_m+B_\star I_m.
\]
Deleting any one input leaves a tuple with the same difference
distribution as a sample of size $m-1$.
Lemma~\ref{lem:resample:deletion} uses this fact to show that $I_m\leq m u_m$.
Lemma~\ref{lem:resample} applies the cyclic bounds to $X_1,Y_1,V$ after
conditioning on any initial subset of the differences.

\paragraph{Moments of the conditional information loss.}
For a point $y$ sampled from $P$, the loss under $\phi$ is
\[
 \ell(P,y):=\log\frac{(\phi P)(\phi(y))}{P(y)}.
\]
Its expectation over $y$ and $\phi$ is $\mathrm{H}[P]-F(P)$.
Let $P_0$ be the law of $X_1+X_3$ given $X_1+X_2,X_3+X_4$.
As in Eq.~\eqref{eq:score}, set
\[
 p:=\E\min\{1,\ell(P_0,X_1+X_3)/(k+6)\}.
\]
Interchanging the two pairs of inputs preserves this loss.
Lemmas~\ref{lem:scalar} and~\ref{lem:product} use this symmetry to
compare the four-input loss with the loss after conditioning on
more differences.

The four inputs can be chosen in several ways from a longer sample.
In Lemma~\ref{lem:moment}, the choices have two or three inputs in
common and the remaining groups are disjoint.
Conditioning on the common inputs makes the groups independent.
The $r$th power of the minimum of $r$ nonnegative quantities is at
most their product.
This gives an $r$th moment bound in terms of $p^r$.
Lemma~\ref{lem:replacement} controls the variation of an entropy
increment when one input is replaced.

\paragraph{Three classes of quadruples.}
The masses of the pair sums, the total sum and the tuple of all
differences determine which conditional estimates are effective.
Definition~\ref{def:class:choice} assigns a quadruple to one of three classes
with the probabilities in Eq.~\eqref{eq:classes}.
We evaluate the same entropy and penalty terms in each class,
first using the original laws and then using the conditional laws.
Lemma~\ref{lem:class:discrepancy} bounds the discrepancy in terms of the relative entropies in Lemma~\ref{lem:class:divergence}.
Lemmas~\ref{lem:increment_covariance} and~\ref{lem:projection}
control the effect of sharing inputs between the quadruple and
a second sample.

\paragraph{From the entropy estimate to a cover.}
We split the range of $p$ into fourteen intervals.
For each interval, Lemma~\ref{lem:cover_identity} combines the
preceding inequalities with nonnegative rational weights.
Lemma~\ref{lem:combine} bounds the remaining terms, including the
cost of conditioning on the three classes, and gives
\[
 M_\tau\leq 2.3219+3.86308295\log K.
\]
Take a subspace $V$ attaining $M_\tau$ and set
$m:=\max_x|A\cap(x+V)|$.
By Lemma~\ref{lem:kl_covering},
\[
 M_\tau=\log(|V|/m)+s-F(\mathrm{U}_V)
 \geq\log(M/m)+\max\{0,\log(|V|/N)\}.
\]
Translating a largest slice by one point from each occupied coset
gives at most $KM/m$ occupied cosets of $V$.
If $|V|>N$, split each of them into $|V|/N$ cosets of one subspace
of size $N$.
The resulting number of translates is at most
$K2^{M_\tau}\leq5K^{4.86308295}$.
Figure~\ref{fig:tech_ours_endgame} summarizes the argument.

\begin{figure}[p]
  \centering
  \includegraphics[width=0.98\textwidth]{figs/liao_endgame.pdf}
  \caption{Liao's endgame aggregation~\cite{l24}.
  The two penalty bounds for each branch are averaged to obtain
  Eq.~\eqref{eq:tech_liao_penalty}.}
  \label{fig:tech_liao_endgame}
  \vspace{1.2em}
  \includegraphics[width=0.98\textwidth]{figs/our_endgame.pdf}
  \caption{Proof of the upper bound in Theorem~\ref{thm:main_formal}.
  Here $m$ is the number of vertices in Definition~\ref{def:cyclic_polygon}.
  Lemmas~\ref{lem:ensemble_initial},~\ref{lem:row:initial_cyclic},~\ref{lem:step},
  \ref{lem:step:cyclic},~\ref{lem:inverse:scale} and~\ref{lem:inverse}
  give the ensemble coefficient $c_\star\approx3.895$.
  For $K>1$, Lemma~\ref{lem:combine} gives $M_\tau\leq\log_2 5+3.864\log K$.
  The covering step yields at most $5K^{4.864}$ translates.}
  \label{fig:tech_ours_endgame}
\end{figure}

\subsection{Summary of Our Lower Bound}
\label{sec:tech_lower}

We use two radii in the Hamming ball construction of Green and Tao~\cite[Section~4]{gt09}.
For fixed positive integers $p,t$ with $p$ a power of two, we obtain sets
with doubling constant $p+t-1+o(1)$ and covering number $2pt$
in the sense of Definition~\ref{def:lower_covering}.
The role of the smaller balls is to force many cosets while adding few points to the set.

\paragraph{Counting cosets.}
Set $b:=\lceil\log_2 t\rceil$ and $s:=\log_2 p+b+1$.
In $\mathbb{F}_2^d\times\mathbb{F}_2^b$, let $A$ be the union of a large Hamming ball
over zero and a ball of radius $s$ over each of $t-1$ other points of
$\mathbb{F}_2^b$ (Definition~\ref{def:lower_construction}).
We choose the larger radius so that $|A|/2^d$ tends to $1/p$ from below as $d\to\infty$.
Since enlarging a subspace cannot increase the number of cosets meeting $A$,
we may take a subspace $H$ of maximum size subject to $|H|\leq|A|$.
For large $d$, this gives $|H|=2^d/(2p)$ and codimension $s$.

Modulo any such $H$, the images of the first $d$ coordinate vectors
contain a basis for the image of $\mathbb{F}_2^d\times\{0\}$.
This basis has at most $s$ elements, so the ball of radius $s$ maps onto
the whole image. Thus $A$ meets the same cosets as the union of the $t$
full fibres. Covering their $t2^d$ points requires at least $2pt$ cosets.
Equality holds when $H$ lies in the first factor (Lemma~\ref{lem:lower_covering}).

\paragraph{Counting sums.}
The sum of the large ball with itself fills almost all of one fibre,
contributing $(p+o(1))|A|$ points to $A+A$.
Adding a small ball to the large ball increases its radius by the fixed
amount $s$. Each new Hamming layer has size $O(2^d/\sqrt d)$.
Thus each of the $t-1$ mixed sums contributes $(1+o(1))|A|$ points in a distinct fibre. Sums of two small balls have radius $2s$ and
contribute only $o(|A|)$ points in total (Lemma~\ref{lem:lower_doubling}).

For $K>1$, set $L:=\lceil K\rceil$ and take $p$ to be the largest power
of two at most $2L/3$. With $t:=L-p$, the doubling constant tends to $L-1<K$.
Hence $|A+A|\leq K|A|$ for large $d$.
Since $L/3<p\leq2L/3$, we have $2pt\geq4L^2/9$.
When $K$ is a power of two, taking $p=t=K/2$ gives $K^2/2$ cosets
(Theorem~\ref{thm:lower_formal}).

\section{Preliminaries}
\label{sec:preli}

Section~\ref{sec:preli_notation} fixes notation.
Section~\ref{sec:preli_covering} states Marton's covering problem.
Section~\ref{sec:preli_entropy} introduces the entropic Ruzsa distance and the penalties used in the proof.
Section~\ref{sec:preli_copies} introduces subgroup minima and posterior ensembles.

\subsection{Notation}
\label{sec:preli_notation}

All logarithms have base $2$ unless denoted by $\ln$.
For a positive integer $n$, define $G:=\mathbb{F}_2^n$.
The notation $H\leq G$ means that $H$ is a subspace of $G$.
For $A\subseteq G$, define $A+A:=\{a+a':a,a'\in A\}$, and since $G$ has
characteristic $2$ subtraction and addition agree.
For $x\in G$ the set $x+H$ is a coset of $H$, also called a translate of $H$.
For a $G$-valued random variable $X$, let $\mathrm{H}[X]$ denote its Shannon entropy,
and let $\mathrm{U}_S$ denote the uniform distribution on a finite nonempty set
$S\subseteq G$.
For jointly distributed random variables, define
\[
\mathrm{H}[X\mid Z]:=\E_{z\sim Z}[\mathrm{H}[X\mid Z=z]]
\]
and
\[
\mathrm{I}[X:Y\mid Z]
:=\mathrm{H}[X\mid Z]+\mathrm{H}[Y\mid Z]-\mathrm{H}[X,Y\mid Z]
\]
for conditional entropy and conditional mutual information.
For probability distributions $P$ and $Q$ on $G$, write
$\{x_1,\ldots,x_r\}:=\{x\in G:P(x)>0\}$ and define
\[
\KL(P\,\|\,Q)
:=\sum_{i=1}^rP(x_i)\log\frac{P(x_i)}{Q(x_i)},
\]
with value $+\infty$ if $P(x)>0$ and $Q(x)=0$ for some $x$.
For a function $\tau$ on distributions, define
\[
\tau(X\mid Z):=\E_{z\sim Z}[\tau(X\mid Z=z)].
\]

For distributions $\mu,\nu$ on $G$, the convolution $\mu*\nu$ is the law
of the sum of independent variables with those laws. The notation $\mu^{*k}$
denotes convolution of $k$ independent copies of $\mu$.

\subsection{The covering problem}
\label{sec:preli_covering}

\begin{definition}[Marton's polynomial Freiman--Ruzsa problem~\cite{r99}]
\label{prob:marton}
Determine the infimum $C_\infty$ of all real numbers $C\geq0$ for which
there exists a constant $c>0$ independent of $n$, $A$ and $K$ such that
the following assertion holds.
Suppose $n$ is a positive integer, $A\subseteq \mathbb{F}_2^n$ is nonempty, and
$K\geq1$ satisfies $|A+A|\leq K|A|$.
Then $A$ is covered by at most $cK^C$ translates of a single subspace
$H\leq \mathbb{F}_2^n$ with $|H|\leq|A|$.
\end{definition}

\subsection{Entropic Ruzsa distance and penalties}
\label{sec:preli_entropy}

We first recall the entropic analogue of Ruzsa distance.

\begin{definition}[Entropic Ruzsa distance~\cite{t10}]\label{def:ruzsa}
Suppose $X$ and $Y$ are $G$-valued random variables.
Let $X'$ and $Y'$ be independent copies of $X$ and $Y$.
The entropic Ruzsa distance is
\begin{equation*}
\mathrm{d}[X;Y]
:=
\mathrm{H}[X'-Y']-\frac12\mathrm{H}[X]-\frac12\mathrm{H}[Y].
\end{equation*}
\end{definition}

We also use two conditional forms.

\begin{definition}[Jointly conditioned entropic Ruzsa distance]
\label{def:ruzsa_conditional_joint}
Suppose $X,Y,Z$ are jointly distributed.
The jointly conditioned entropic Ruzsa distance is
\begin{equation*}
\mathrm{d}[(X;Y)\mid Z]
:=
\E_{z\sim Z}[\mathrm{d}[X\mid Z=z;Y\mid Z=z]],
\end{equation*}
If the conditioning variable is a tuple, its components are sampled jointly.
\end{definition}

For independent pairs, we average over the two conditioning variables separately.

\begin{definition}[Independently conditioned entropic Ruzsa distance]
\label{def:ruzsa_conditional_independent}
Suppose $(X,Z)$ is independent of $(Y,W)$.
The independently conditioned entropic Ruzsa distance is
\begin{equation*}
\mathrm{d}[X\mid Z;Y\mid W]
:=
\E_{\substack{z\sim Z\\w\sim W}}[\mathrm{d}[X\mid Z=z;Y\mid W=w]],
\end{equation*}
where $z$ and $w$ are sampled independently from their marginals.
\end{definition}

Liao's abstract penalty lemma~\cite[Lemma~7]{l24} uses the following notion
of admissibility.

\begin{definition}[Admissible penalty]\label{def:penalty}
A continuous real-valued function $\tau$ on $G$-valued distributions is
admissible if the following properties hold.
Suppose $X$ and $Y$ are independent $G$-valued random variables.
Suppose $Z$ is jointly distributed with $X$.
Then
\begin{align*}
\tau(X+Y)
&\leq \tau(X)+\frac12(\mathrm{H}[X+Y]-\mathrm{H}[X]),\\
\tau(X\mid Z)
&\leq \tau(X)+\frac12(\mathrm{H}[X]-\mathrm{H}[X\mid Z]),\\
\tau(X+s)&=\tau(X)\qquad\text{for every $s\in G$}.
\end{align*}
\end{definition}

The improved comparison also uses the reverse conditioning inequality.

\begin{definition}[Two-sided-admissible penalty]\label{def:penalty_two_sided}
An admissible penalty $\tau$ is two-sided-admissible if, for every joint
law of $X,D$,
\[
\tau(X)\leq\tau(X\mid D)+\frac12\mathrm{I}[X:D].
\]
Equivalently, its conditioning differences satisfy
$|\tau(X\mid D)-\tau(X)|\leq\frac12\mathrm{I}[X:D]$.
\end{definition}

We use the KL covering penalty of Liao~\cite{l24}.

\begin{definition}[KL covering penalty]\label{def:kl_covering}
Suppose $A\subseteq G$ is nonempty. Define
$\mathcal C_A:=\{\mathrm{U}_A+T:T\text{ is a law on }G\}$, using independent sums,
and
\[
\tau_A(P):=\inf_{Q\in\mathcal C_A}\KL(P\,\|\,Q)
+\frac12\mathrm{H}[P]-\frac12\log|A|.
\]
For $V\leq G$, define $m_A(V):=\max_{t\in G}|A\cap(V+t)|$.
\end{definition}

\subsection{Subgroup minima and posterior ensembles}
\label{sec:preli_copies}

For a fixed penalty we use the same minimizing subspace for all conditional laws.

\begin{definition}[Subgroup minimum]\label{def:subgroup_minimum}
For an admissible penalty $\tau$, set
$M_\tau:=\min_{V\leq G}2\tau(\mathrm{U}_V)$.
\end{definition}

An ensemble records the conditional laws and their probabilities.

\begin{definition}[Posterior ensemble]\label{def:posterior_ensemble}
For a finite joint law $(X,S)$ with $X$ taking values in $G$, its posterior
ensemble is $(p_s,P_s)_s$, where $p_s:=\Pr(S=s)>0$ and
$P_s:=\operatorname{Law}(X\mid S=s)$.
\end{definition}

Weighted ensembles allow the two posterior families to differ.

\begin{definition}[Weighted ensembles]\label{def:ensemble_weighted}
Suppose $\mathcal F=(p_i,P_i)_{i=1}^r$ is a finite family of laws on $G$
with probabilities $p_i$.
For a second such family $\mathcal G=(q_j,Q_j)_{j=1}^s$, define
\[
T_\tau(\mathcal F):=\sum_{i=1}^r p_i\tau(P_i),\qquad
D(\mathcal F,\mathcal G):=\sum_{i=1}^r\sum_{j=1}^s p_iq_j\mathrm{d}[P_i;Q_j].
\]
For $0<\omega<1$, their weighted union $\mathcal F_\omega$ assigns
weight $\omega p_i$ to each labeled law $P_i$ and weight
$(1-\omega)q_j$ to each labeled law $Q_j$.
\end{definition}

\section{Ensemble and Cyclic Inequalities}
\label{sec:ensemble_inequalities}

We first derive inequalities for conditional copies and their sums.
The polygon construction selects coefficients for which the ensemble and cyclic bounds improve simultaneously.
A scaling argument then gives the inverse bounds used in Section~\ref{sec:uniform_estimates}.

\subsection{Two-sided conditioning and the KL covering penalty}
\label{sec:proofs_penalty}

\begin{definition}[Two-sided conditioning]\label{def:class:core}
For a real functional $\tau$ on laws on finite $\Omega$, set $\Phi_\pm:=\mathrm{H}\pm2\tau$. Two-sided conditioning means that for all joint laws of $X,D$ with $X$ in $\Omega$,
\begin{equation}\label{eq:core_two_sided}
|\tau(X\mid D)-\tau(X)|\leq\tfrac12\mathrm{I}[X:D].
\end{equation}
\end{definition}

\begin{lemma}[Concavity criterion]\label{lem:class:concavity}
For $\tau$ in Definition~\ref{def:class:core}, two-sided conditioning is equivalent to concavity of both $\Phi_+$ and $\Phi_-$.
\end{lemma}
\begin{proof}
For the mixture of the laws of $X$ given $D$, concavity of $\Phi_+$ and
$\Phi_-$ is equivalent to
\[
\mathrm{I}[X:D]\pm2(\tau(X)-\tau(X\mid D))\geq0.
\]
These are exactly the two inequalities in Eq.~\eqref{eq:core_two_sided}.
\end{proof}

\begin{lemma}[Continuity]\label{lem:class:continuity}
Every $\tau$ satisfying Eq.~\eqref{eq:core_two_sided} is continuous.
\end{lemma}
\begin{proof}
Let $\Omega=\{\omega_1,\ldots,\omega_q\}$ and let $\delta_x$ be the point mass at $x$.

Conditioning a variable $X$ with law $P$ on itself gives
\[
|\tau(P)-\sum_{i=1}^qP(\omega_i)\tau(\delta_{\omega_i})|\leq\tfrac12\mathrm{H}[P].
\]
Since $\mathrm{H}[P]\leq\log|\Omega|$, the range of $\tau$ has width at most
$B:=\max_x\tau(\delta_x)-\min_x\tau(\delta_x)+\log|\Omega|$.
For laws $P,Q$ at total variation distance $\delta\in(0,1)$, their
common part gives decompositions
$P=(1-\delta)R+\delta P_1$ and $Q=(1-\delta)R+\delta Q_1$.
Let $h_2$ denote binary entropy.
We have
\[
|\tau(P)-\tau(Q)|
\leq\delta|\tau(P_1)-\tau(Q_1)|+h_2(\delta)
\leq\delta B+h_2(\delta).
\]
The first step follows from Eq.~\eqref{eq:core_two_sided} applied to
each binary mixture label and the triangle inequality.
The last step follows from the bound on the range of $\tau$.

The resulting bound tends to zero with $\delta$, proving continuity.
\end{proof}

\begin{lemma}[Two-sided admissibility]\label{lem:penalty_core}
Every translation invariant $\tau$ on laws on $G$ satisfying Eq.~\eqref{eq:core_two_sided} is two-sided-admissible.
\end{lemma}
\begin{proof}
For independent $X,Y$, translation invariance gives
$\tau(X+Y\mid Y)=\tau(X)$.
We have
\[
|2\tau(X+Y)-2\tau(X)|
\leq\mathrm{I}[X+Y:Y]=\mathrm{H}[X+Y]-\mathrm{H}[X].
\]
The first step follows from Eq.~\eqref{eq:core_two_sided}.
The last step follows from independence and translation invariance
of entropy.

This proves convolution admissibility. Together with continuity from Lemma~\ref{lem:class:continuity},
translation invariance, and Eq.~\eqref{eq:core_two_sided}, it proves
two-sided admissibility.
\end{proof}

\begin{definition}[Conditional states]\label{def:class:states}
For a two-sided-admissible $\tau$ on $G$, evaluate $\mathrm{H}$ and $\Phi_+$ from Definition~\ref{def:class:core} on a conditional law by averaging over its conditioning values.
A convolution of conditional laws on disjoint inputs uses independently drawn conditioning values.
\end{definition}

\begin{lemma}[Further conditioning]\label{lem:class:conditioning}
In Definition~\ref{def:class:states}, if $f$ refines $g$ up to translation,
\begin{equation}\label{eq:core_conditioning}
0\leq\Phi_+(g)-\Phi_+(f)\leq2(\mathrm{H}[g]-\mathrm{H}[f]).
\end{equation}
\end{lemma}
\begin{proof}
Fix the earlier conditioning values in Definition~\ref{def:class:states}.
Adding the entropy difference to the two inequalities in Eq.~\eqref{eq:core_two_sided} bounds the difference of $\Phi_+$ between zero and twice the entropy difference.
Known conditional translates preserve both quantities.
Averaging gives Eq.~\eqref{eq:core_conditioning}.
\end{proof}

\begin{lemma}[Conditional convolution]\label{lem:class:convolution}
For $f=g*h$ as in Definition~\ref{def:class:states},
\begin{equation}\label{eq:core_convolution}
0\leq\Phi_+(f)-\Phi_+(g)\leq2(\mathrm{H}[f]-\mathrm{H}[g]).
\end{equation}
\end{lemma}
\begin{proof}
Reveal the summand with law $h$.
Conditional independence recovers $g$ up to a known translate. Thus Lemma~\ref{lem:class:conditioning} gives Eq.~\eqref{eq:core_convolution}.
\end{proof}

\begin{definition}[KL infimum]\label{def:class:kl}
Let $\mathcal C$ be a convex family of laws on finite $\Omega=\{\omega_1,\ldots,\omega_q\}$. Suppose $\mathcal C$ contains a full-support law.
For a law $P$ on $\Omega$ and $c\in\mathbb R$ set $J_{\mathcal C}(P):=\inf_{Q\in\mathcal C}\KL(P\Vert Q)$ and $\rho(P):=J_{\mathcal C}(P)+\mathrm{H}[P]/2-c$.
\end{definition}

\begin{lemma}[KL projection]\label{lem:class:projection}
For $J_{\mathcal C}$ of Definition~\ref{def:class:kl} and finite $X,D$ with $X$ in $\Omega$,
\begin{equation}\label{eq:kl_projection_conditioning}
0\leq\E_D J_{\mathcal C}(\operatorname{Law}(X\mid D))
 -J_{\mathcal C}(\operatorname{Law}(X))\leq\mathrm{I}[X:D].
\end{equation}
\end{lemma}
\begin{proof}
The full-support member makes $J_{\mathcal C}$ finite everywhere.
Joint convexity of KL divergence and convexity of $\mathcal C$ imply
that $J_{\mathcal C}$ is convex. Indeed, for a finite mixture
$P=\sum_{i=1}^m p_iP_i$, mix reference laws whose divergences approach
$J_{\mathcal C}(P_i)$ and apply the log-sum inequality.

Fix a full-support $Q_0\in\mathcal C$.
Replacing $Q\in\mathcal C$ by $(1-\epsilon)Q+\epsilon Q_0$ and letting
$\epsilon\downarrow0$ leaves the infimum unchanged.
Thus, if $\mathcal C^+$ is the family of full-support members, then
\begin{equation}\label{eq:kl_cross_entropy}
J_{\mathcal C}(P)+\mathrm{H}[P]
=\inf_{Q\in\mathcal C^+}-\sum_{i=1}^qP(\omega_i)\log Q(\omega_i).
\end{equation}
The right side of Eq.~\eqref{eq:kl_cross_entropy} is an infimum of affine functions of $P$, hence is
concave. Jensen's inequality for the convex functional $J_{\mathcal C}$
gives the lower bound in Eq.~\eqref{eq:kl_projection_conditioning}.
Jensen's inequality for the concave functional $J_{\mathcal C}+\mathrm{H}$
gives the upper bound.
\end{proof}

\begin{lemma}[KL conditioning]\label{lem:kl_conditioning}
For $\rho$ of Definition~\ref{def:class:kl} and finite $X,D$ with $X\in\Omega$,
\begin{equation}\label{eq:kl_two_sided}
|\rho(X\mid D)-\rho(X)|\leq\frac12\mathrm{I}[X:D].
\end{equation}
\end{lemma}
\begin{proof}
Subtracting $\mathrm{I}[X:D]/2$ in Lemma~\ref{lem:class:projection} gives Eq.~\eqref{eq:kl_two_sided}.
Equivalently, the two functionals of Lemma~\ref{lem:class:concavity} are
$\Phi_+=2(J_{\mathcal C}+\mathrm{H})-2c$ and $\Phi_-=2c-2J_{\mathcal C}$, both concave.
\end{proof}

\begin{lemma}[KL continuity]\label{lem:kl:continuity}
The functional $J_{\mathcal C}$ of Definition~\ref{def:class:kl} is continuous.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:class:continuity} to $\rho$ using Lemma~\ref{lem:kl_conditioning}.
Since entropy is continuous, $J_{\mathcal C}=\rho-\mathrm{H}/2+c$ is continuous as well.
\end{proof}

\begin{lemma}[KL admissibility]\label{lem:kl:admissible}
For $\varnothing\ne A\subseteq G$, $\tau_A$ of Definition~\ref{def:kl_covering} is two-sided-admissible.
\end{lemma}
\begin{proof}
The family $\mathcal C_A$ is convex and contains $\mathrm{U}_G$, so $J_{\mathcal C_A}$ is continuous by Lemma~\ref{lem:kl:continuity}.
Hence $\tau_A$ is continuous.
Translation invariance of $\mathcal C_A$ gives translation invariance of $\tau_A$.
Lemma~\ref{lem:kl_conditioning} with $c=\tfrac12\log|A|$ gives two-sided conditioning.
Lemma~\ref{lem:penalty_core} now gives two-sided admissibility.
\end{proof}

\begin{lemma}[Uniform input]\label{lem:kl:uniform}
For $\varnothing\ne A\subseteq G$, $\tau_A(\mathrm{U}_A)=0$.
\end{lemma}
\begin{proof}
At $P=\mathrm{U}_A$, the KL infimum in Definition~\ref{def:kl_covering} is zero by nonnegativity and the choice $T\equiv0$.
The entropy terms cancel, so $\tau_A(\mathrm{U}_A)=0$.
\end{proof}

\begin{lemma}[Subgroup penalty]\label{lem:kl_covering}
For $\varnothing\ne A\subseteq G$ and $V\leq G$,
\begin{equation}\label{eq:kl_subgroup_value}
2\tau_A(\mathrm{U}_V)=\log\frac{|A||V|}{m_A(V)^2}.
\end{equation}
\end{lemma}
\begin{proof}
We verify the subgroup identity of Liao~\cite[Lemma~11]{l24}.
Fix $V\leq G$ and set $m:=m_A(V)>0$.
For $Q=\operatorname{Law}(\mathrm{U}_A+T)$, averaging over $T$ gives
\begin{equation}\label{eq:kl_coset_mass}
Q(V)=\E_T\frac{|A\cap(V-T)|}{|A|}\leq\frac m{|A|}.
\end{equation}
We have
\begin{equation}\label{eq:kl_subgroup_lower}
\KL(\mathrm{U}_V\Vert Q)\geq-\log Q(V)\geq\log(|A|/m).
\end{equation}
The first step is Jensen's inequality on $V$, with the inequality
automatic if $Q$ vanishes at a point of $V$.
The last step follows from Eq.~\eqref{eq:kl_coset_mass}.

Choose $t_0$ attaining $|A\cap(V+t_0)|=m$ and take $T$ uniform on
$V-t_0$. Then $Q(v)=m/(|A||V|)$ for every $v\in V$, so equality holds
in Eq.~\eqref{eq:kl_subgroup_lower}.
Consequently $J_{\mathcal C_A}(\mathrm{U}_V)=\log(|A|/m)$.
Substitution into Definition~\ref{def:kl_covering} proves
Eq.~\eqref{eq:kl_subgroup_value}.
\end{proof}

\subsection{Initial ensemble and cyclic bounds}
\label{sec:initial_bounds}

\begin{definition}[Observation penalty]\label{def:row:penalty}
Let $\alpha$ be two-sided-admissible on $G$. Let $\phi$ be an independent random map
from $G$ to a finite set, with law invariant under precomposition by translations.
For $t_0\in\mathbb R$ set $F(P):=\E_\phi\mathrm{H}[\phi P]$ for the image law $\phi P$ at fixed $\phi$,
$2\sigma(P):=\mathrm{H}[P]-2F(P)+t_0$, $\rho:=1/2$ and $\tau:=(1-\rho)\alpha+\rho\sigma$.
\end{definition}

\begin{definition}[Ensemble bound]\label{def:row:ensemble}
For $b\geq0$, $\mathsf D^{\rm ens}_\tau(b)$ means that every finite ensemble
$\mathcal F$ of Definition~\ref{def:ensemble_weighted} satisfies
$M_\tau\leq2T_\tau(\mathcal F)+bD(\mathcal F,\mathcal F)$.
\end{definition}

\begin{definition}[Cyclic bound]\label{def:row:cyclic}
For each joint law on $G$ with $A+B+C=0$ set
\begin{equation}\label{eq:cyclic_information}
 x:=\mathrm{I}[A:B],\qquad s:=\mathrm{I}[A:C]+\mathrm{I}[B:C].
\end{equation}
For $a,b\geq0$, $\mathsf C_\tau(a,b)$ means that every such law satisfies
\begin{equation}\label{eq:ensemble_cyclic}
 M_\tau-2\tau(A\mid C)\leq ax+bs.
\end{equation}
\end{definition}

\begin{definition}[Simultaneous bounds]\label{def:row:simultaneous}
For $B,q\geq0$ let $\mathsf H_\tau(B,q)$ denote the bounds $\mathsf D^{\rm ens}_\tau(B)$ and
$\mathsf C_\tau(qa_i,qb_i)$ of Definitions~\ref{def:row:ensemble}
and~\ref{def:row:cyclic} for all vertices $(a_i,b_i)_{i=1}^m$
of Definition~\ref{def:cyclic_polygon}. Set
\begin{equation}\label{eq:constants}
 B_\star:=3.89509919551,\qquad c_\star:=3.89509782,\qquad q_\star:=0.999999825013.
\end{equation}
\end{definition}

\begin{lemma}[Admissibility of the observation penalty]\label{lem:row:sigma}
The penalty $\sigma$ of Definition~\ref{def:row:penalty} is two-sided-admissible.
\end{lemma}
\begin{proof}
By translation invariance of the distribution of $\phi$, both $F$
and $\sigma$ are translation invariant.
For every joint law of $Y,D$, the entropy formula gives
\[
 2\sigma(Y\mid D)-2\sigma(Y)
 =2\E_\phi[\mathrm{I}[\phi(Y):D]]-\mathrm{I}[Y:D].
\]
For each fixed function, data processing gives
$0\leq\mathrm{I}[\phi(Y):D]\leq\mathrm{I}[Y:D]$.
Thus $\sigma$ satisfies Eq.~\eqref{eq:core_two_sided}.
Lemma~\ref{lem:penalty_core} gives two-sided admissibility of $\sigma$.
\end{proof}

\begin{lemma}[Admissibility of $\tau$]\label{lem:row:admissible}
The penalty $\tau$ of Definition~\ref{def:row:penalty} is two-sided-admissible.
\end{lemma}
\begin{proof}
By hypothesis for $\alpha$ and Lemma~\ref{lem:row:sigma} for $\sigma$,
both summands are two-sided-admissible.
Continuity, translation invariance and the inequalities in
Definitions~\ref{def:penalty} and~\ref{def:penalty_two_sided} pass to
their convex combination $\tau$.
\end{proof}

\begin{definition}[Conditional copies]\label{def:row:copies}
For $A+B+C=0$ take $Z_1,Z_2,\ldots$ conditionally independent
with common law $A\mid C$. Set $t:=\mathrm{H}[A\mid C]$ and take
$x,s$ from Eq.~\eqref{eq:cyclic_information}.
\end{definition}

\begin{lemma}[Initial cyclic distance]\label{lem:cyclic_initial}
The copies in Definition~\ref{def:row:copies} satisfy
\begin{equation}\label{eq:initial_cyclic_distance}
 0\leq \mathrm{H}[Z_1+Z_2\mid C]-t\leq x+s.
\end{equation}
\end{lemma}
\begin{proof}
Conditioning further on $Z_2$ gives the lower bound.
Set $P:=(Z_1,Z_2)$ and $Q:=(C+Z_1,C+Z_2)$.
The sum $Z_1+Z_2$ is a function of each of $P,Q$.
Hence $\mathrm{I}[P:Q]\geq\mathrm{H}[Z_1+Z_2]$ by data processing.
Also $(P,Q)$ determines and is determined by $(C,Z_1,Z_2)$.
We have
\begin{align*}
 \mathrm{H}[Z_1+Z_2\mid C]-t
 &\leq\mathrm{H}[Z_1+Z_2]-t\\
 &\leq\mathrm{H}[P]+\mathrm{H}[Q]-\mathrm{H}[P,Q]-t\\
 &\leq2\mathrm{H}[A]+2\mathrm{H}[B]-\mathrm{H}[C]-3t\\
 &=x+s.
\end{align*}
The first step follows because conditioning decreases entropy.
The second step follows from the common function of $P$ and $Q$.
The third step follows from subadditivity and
$\mathrm{H}[P,Q]=\mathrm{H}[C]+2t$ by conditional independence.
The last step follows from
$\mathrm{H}[A,B]=\mathrm{H}[A,C]=\mathrm{H}[B,C]=\mathrm{H}[C]+t$ and
Eq.~\eqref{eq:cyclic_information}.
This proves Eq.~\eqref{eq:initial_cyclic_distance}.
\end{proof}

\begin{lemma}[Initial pair bound]\label{lem:row:initial_pair}
For two-sided-admissible $\tau$ and laws $X,Y$ on $G$,
\begin{equation}\label{eq:initial_general}
 M_\tau\leq\tau(X)+\tau(Y)+8\mathrm{d}[X;Y].
\end{equation}
\end{lemma}
\begin{proof}
Liao~\cite[Lemma~7]{l24}, with both penalties equal to $\tau$, gives
a subspace $V$ with $2\tau(\mathrm{U}_V)\leq\tau(X)+\tau(Y)+8\mathrm{d}[X;Y]$.
Since $M_\tau\leq 2\tau(\mathrm{U}_V)$ by Definition~\ref{def:subgroup_minimum},
we obtain Eq.~\eqref{eq:initial_general}.
\end{proof}

\begin{lemma}[Initial ensemble bound]\label{lem:ensemble_initial}
Every two-sided-admissible penalty $\tau$ on $G$ satisfies $\mathsf D^{\rm ens}_\tau(8)$.
\end{lemma}
\begin{proof}
For $\mathcal F=(p_i,P_i)_{i=1}^r$, apply Lemma~\ref{lem:row:initial_pair}
to $P_i,P_j$, multiply by $p_ip_j$ and sum over $i,j$.
By Definition~\ref{def:ensemble_weighted} the result is
$M_\tau\leq2T_\tau(\mathcal F)+8D(\mathcal F,\mathcal F)$,
which is $\mathsf D^{\rm ens}_\tau(8)$.
\end{proof}

\begin{lemma}[Initial cyclic bound]\label{lem:row:initial_cyclic}
Every two-sided-admissible penalty $\tau$ on $G$ satisfies $\mathsf C_\tau(8,8)$.
\end{lemma}
\begin{proof}
Fix a cyclic law $A+B+C=0$ and take $Z_1,Z_2,t$ as in
Definition~\ref{def:row:copies}.
We have
\[
 M_\tau-2\tau(A\mid C)
 \leq 8(\mathrm{H}[Z_1+Z_2\mid C]-t)\leq8(x+s).
\]
The first step follows by applying Lemma~\ref{lem:row:initial_pair}
to two copies of the conditional law at each value of $C$ and averaging.
The last step follows from Lemma~\ref{lem:cyclic_initial}.
This proves $\mathsf C_\tau(8,8)$.
\end{proof}

\subsection{Coordinates and the retained variable}
\label{sec:coordinates}

\begin{definition}[Diagonal diagram]\label{def:row:diagonal}
Sample independent labels from an ensemble $P$. Given the labels,
sample independent $Z_j$, one from each labelled law.
Condition on the labels before averaging. Set $t:=\E_{p\sim P}\mathrm{H}[p]$,
$T_0:=2T_\tau(P)$, $L:=M_\tau-T_0$ and $d(P):=D(P,P)$.
\end{definition}

\begin{definition}[Cyclic diagram]\label{def:row:diagram}
For the copies of Definition~\ref{def:row:copies}, condition on $C$ before averaging.
Set $T_0:=2\tau(A\mid C)$ and $L:=M_\tau-T_0$.
\end{definition}

\begin{definition}[Flag coordinates]\label{def:row:flag}
In Definitions~\ref{def:row:diagonal} and~\ref{def:row:diagram},
set $Z_v:=\sum_j v_jZ_j$ for binary $v$ and take $Z_W$ over a basis of $W$.
For a flag $f=(W,v)$ with $v\notin W$ and $U:=W+\langle v\rangle$ set
\[
 \mathcal E(W):=\mathrm{H}[Z_W]-\dim(W)t,\qquad
 h_f:=\mathcal E(U)-\mathcal E(W),\qquad R_f:=2\tau(Z_v\mid Z_W)-T_0+h_f.
\]
\end{definition}

\begin{definition}[Component penalties]\label{def:row:components}
For $\eta\in\{\alpha,\sigma\}$ in Definition~\ref{def:row:penalty}, define
$T_0^\eta,R_f^\eta$ by substituting $\eta$ for $\tau$ in both terms of the
penalty difference in Definition~\ref{def:row:flag}.
\end{definition}

\begin{lemma}[Flag entropy]\label{lem:row:identities}
For $f=(W,v)$ of Definition~\ref{def:row:flag}, $h_f=\mathrm{H}[Z_v\mid Z_W]-t$.
\end{lemma}
\begin{proof}
Since $v\notin W$, a basis of $W$ together with $v$ is a basis of $U$.
The chain rule gives $\mathrm{H}[Z_U]-\mathrm{H}[Z_W]=\mathrm{H}[Z_v\mid Z_W]$.
Subtracting $(\dim U-\dim W)t=t$ gives $h_f=\mathrm{H}[Z_v\mid Z_W]-t$.
\end{proof}

\begin{lemma}[Penalty decomposition]\label{lem:row:decomposition}
For every flag in Definition~\ref{def:row:components}, $R_f=(1-\rho)R_f^\alpha+\rho R_f^\sigma$.
\end{lemma}
\begin{proof}
By Definition~\ref{def:row:penalty}, both $2\tau(Z_v\mid Z_W)$ and $T_0$
are weighted averages of their $\alpha$ and $\sigma$ terms.
The weights sum to one, so adding $h_f$ to the difference gives
$R_f=(1-\rho)R_f^\alpha+\rho R_f^\sigma$.
\end{proof}

\begin{lemma}[One input]\label{lem:row:zero}
In either diagram, $\mathcal E(\langle e_j\rangle)=0$.
\end{lemma}
\begin{proof}
The averaged input entropy is $t$ in Definitions~\ref{def:row:diagonal}
and~\ref{def:row:diagram}, so $\mathcal E(\langle e_j\rangle)=t-t=0$.
\end{proof}

\begin{lemma}[Single-input penalty]\label{lem:row:singleton}
In either diagram, $R_{(0,e_j)}=0$ for each penalty of Definition~\ref{def:row:penalty}.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:row:zero} and $\mathcal E(0)=0$, $h_{(0,e_j)}=0$.
For $\eta\in\{\alpha,\sigma\}$ the averaged input penalty satisfies
$2\eta(Z_j)=T_0^\eta$, so $R^\eta_{(0,e_j)}=0$.
Lemma~\ref{lem:row:decomposition} gives $R_{(0,e_j)}=0$ for $\tau$.
\end{proof}

\begin{lemma}[Diagonal distance]\label{lem:row:diagonal}
In Definition~\ref{def:row:diagonal}, $\mathcal E(\langle e_1+e_2\rangle)=d(P)$.
\end{lemma}
\begin{proof}
For fixed labels the entropy of $Z_1+Z_2$ minus half the sum of the two
input entropies is the distance in Definition~\ref{def:ruzsa}.
The labels are independent and each input entropy averages to $t$.
Thus $\mathcal E(\langle e_1+e_2\rangle)=D(P,P)=d(P)$.
\end{proof}

\begin{definition}[Flag operations]\label{def:row:operations}
Permute the inputs, add a row of $W$ to $v$, or discard a direct summand
of $W$ supported away from the remaining summands and the chosen representative of $v$.
\end{definition}

\begin{lemma}[Symmetry of entropy]\label{lem:row:symmetric}
In either diagram, $\mathcal E$ is invariant under permutations of the inputs.
\end{lemma}
\begin{proof}
Permuting inputs preserves the averaged joint law, including the
relabelling of inputs in the diagonal diagram.
A change of basis acts invertibly on the tuple.
Thus for every permutation $\pi$ we have $\mathrm{H}[Z_{\pi W}]=\mathrm{H}[Z_W]$
and hence $\mathcal E(\pi W)=\mathcal E(W)$.
\end{proof}

\begin{lemma}[Disjoint supports]\label{lem:row:additive}
For spaces $W,W'$ on disjoint inputs in either diagram,
$\mathcal E(W+W')=\mathcal E(W)+\mathcal E(W')$.
\end{lemma}
\begin{proof}
The tuples $Z_W,Z_{W'}$ are independent at fixed conditioning.
Their concatenation represents $W+W'$ in the combined basis.
Adding their entropies and subtracting $(\dim W+\dim W')t$ gives
$\mathcal E(W+W')=\mathcal E(W)+\mathcal E(W')$.
\end{proof}

\begin{lemma}[Conditional laws]\label{lem:row:laws}
The operations in Definition~\ref{def:row:operations} preserve the ensemble of conditional laws up to known translations.
\end{lemma}
\begin{proof}
Permute the inputs together with their labels in the diagonal diagram.
In either diagram the resulting joint law agrees with the original one.
Changing basis is invertible, and adding a row of $W$ to $v$ adds a
translate known from $Z_W$.
The discarded coordinates are independent of the remaining variables at
fixed conditioning, so deleting them leaves the conditional law unchanged.
Thus the conditional laws agree up to known translations after averaging.
\end{proof}

\begin{lemma}[Invariance of flag entropy]\label{lem:row:invariance}
The operations in Definition~\ref{def:row:operations} preserve $h_f$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:row:symmetric}, permutations preserve the two entropy
terms defining $h_f$. Changing the representative preserves the two spaces.
Deleting a disjoint summand subtracts its normalized entropy from both terms
by Lemma~\ref{lem:row:additive}, leaving $h_f$ unchanged.
\end{proof}

\begin{lemma}[Invariance of flag penalties]\label{lem:coordinates}
The operations in Definition~\ref{def:row:operations} preserve $R_f$ for each penalty of Definition~\ref{def:row:penalty}.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:row:laws} and translation invariance preserve the
conditional penalty. The constant $T_0$ is unchanged and
Lemma~\ref{lem:row:invariance} preserves $h_f$.
Thus each $R_f$ in Definitions~\ref{def:row:flag} and~\ref{def:row:components} is unchanged.
\end{proof}

\begin{definition}[Oriented copies]\label{def:row:orient}
In the cyclic diagram of Definition~\ref{def:row:diagram}, let $e_0$ index $C$.
For any number $n$ of copies and uniform $\epsilon\in\mathbb{F}_2^n$ put $Y:=(C,Z_1+\epsilon_1 C,\ldots,Z_n+\epsilon_n C)$ and
$\mathcal U(V):=\E_\epsilon\mathrm{H}[Y_V]-\dim(V)t$, taking unconditional entropy at fixed $\epsilon$.
Let $P$ be the projection of $V$ off position zero, lifted back by zeros.
\end{definition}

\begin{lemma}[Symmetry of oriented entropy]\label{lem:lift:symmetric}
The function $\mathcal U$ of Definition~\ref{def:row:orient} is symmetric in the copy positions.
\end{lemma}
\begin{proof}
The copies are independent with a common law given $C$.
Permuting them and their orientation bits preserves the joint law
and permutes the uniformly weighted orientations. Thus
$\mathcal U(\pi V)=\mathcal U(V)$ for any permutation $\pi$ fixing position zero.
\end{proof}

\begin{lemma}[One oriented copy]\label{lem:lift:singleton}
In Definition~\ref{def:row:orient}, $\mathcal U(\langle e_i\rangle)=s/2$ for $i>0$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:lift:symmetric} take $i=1$.
The first copy has law $A$ or $B$ with equal weight over the orientations.
As $A+B+C=0$, $\mathrm{H}[B\mid C]=\mathrm{H}[A\mid C]=t$.
Hence $\mathcal U(\langle e_1\rangle)=(\mathrm{H}[A]+\mathrm{H}[B])/2-t=s/2$
by Eq.~\eqref{eq:cyclic_information}.
\end{proof}

\begin{lemma}[Projection with the retained variable]\label{lem:lift:retained}
If $e_0\in V$ in Definition~\ref{def:row:orient}, then $\mathcal U(V)=s-x+\mathcal E(P)$.
\end{lemma}
\begin{proof}
At fixed orientation the tuple is equivalent to $C,Z_P$.
The chain rule and $\dim V=1+\dim P$ give
$\mathcal U(V)=\mathrm{H}[C]-t+\mathcal E(P)$.
Any two of $A,B,C$ determine the third, so
$\mathrm{H}[A,B]=\mathrm{H}[C]+t$ and $s-x=\mathrm{H}[C]-t$ by Eq.~\eqref{eq:cyclic_information}.
Thus $\mathcal U(V)=s-x+\mathcal E(P)$.
\end{proof}

\begin{lemma}[Change of lift]\label{lem:lift}
If $e_0\notin V$ in Definition~\ref{def:row:orient}, then $\mathcal U(V)=\mathcal U(P)$.
\end{lemma}
\begin{proof}
The space $V$ is the graph of a linear functional on $P$.
Extend it to the ambient copy space. Adding the vector of its coefficients
to the uniformly sampled orientation permutes the orientations.
The averaged entropy is therefore unchanged, and $\dim V=\dim P$
gives $\mathcal U(V)=\mathcal U(P)$.
\end{proof}

\begin{lemma}[Conditioning on the retained variable]\label{lem:lift:bound}
For every space $P$ on the copy positions in Definition~\ref{def:row:orient}, $\mathcal U(P)\geq\mathcal E(P)$.
\end{lemma}
\begin{proof}
At fixed orientation, conditioning on $C$ removes the known translations.
Thus $\mathrm{H}[Y_P]\geq\mathrm{H}[Z_P\mid C]$ with the entropy on the right taken
under the original joint law. Averaging and subtracting $\dim(P)t$
gives $\mathcal U(P)\geq\mathcal E(P)$.
\end{proof}

\subsection{Entropy and penalty inequalities}
\label{sec:rows}

\begin{definition}[Entropy rows]\label{def:row:entropy}
Use $\mathcal E(W)$ and $F(P)+F(Q)-F(P\cap Q)-F(P+Q)$
for $F=\mathcal E$ in either diagram. In the cyclic diagram include the same difference
for $F=\mathcal U$, the rows $x,s$ and $\mathcal U(P)-\mathcal E(P)$ on the copy positions.
\end{definition}

\begin{definition}[Penalty rows]\label{def:row:penalty_rows}
For $R,R^\alpha$ or $R^\sigma$, the conditioning rows are $R_g-R_f$ and
$2(h_g-h_f)-(R_g-R_f)$ when $f$ further conditions $g$ up to translation.
The addition rows interchange $f,g$ in these formulas when $f$ adds a disjoint flag to $g$,
retaining both conditioning tuples. The sum row is $2h_f-R_f$ for $f=(0,v)$, $v\ne0$.
\end{definition}

\begin{lemma}[Nonnegative entropy]\label{lem:row:positive}
In either diagram, $\mathcal E(W)\geq0$ for every input space $W$.
\end{lemma}
\begin{proof}
Condition on the nonpivot inputs of a reduced basis for $W$.
The remaining tuple is an invertible image up to translation of the
independent pivot inputs, whose entropies average to $t$ each.
Conditioning decreases entropy, so $\mathrm{H}[Z_W]\geq\dim(W)t$.
By Definition~\ref{def:row:flag}, $\mathcal E(W)\geq0$.
\end{proof}

\begin{lemma}[Entropy submodularity]\label{lem:basic_rows}
For each $F$ in Definition~\ref{def:row:entropy},
$F(P)+F(Q)\geq F(P\cap Q)+F(P+Q)$.
\end{lemma}
\begin{proof}
The intersection tuple is a common function of the two tuples.
Their mutual information is therefore at least the entropy of this common function.
Together they determine the tuple for the sum space and conversely.
The dimension terms cancel by the dimension formula, giving
$\mathcal E(P)+\mathcal E(Q)\geq\mathcal E(P\cap Q)+\mathcal E(P+Q)$.
Applying the same argument for each orientation and averaging gives
$\mathcal U(P)+\mathcal U(Q)\geq\mathcal U(P\cap Q)+\mathcal U(P+Q)$.
\end{proof}

\begin{lemma}[Conditioning rows]\label{lem:row:conditioning}
If $f$ further conditions $g$ as in Definition~\ref{def:row:penalty_rows},
then $0\leq R_g-R_f\leq2(h_g-h_f)$ for each penalty.
\end{lemma}
\begin{proof}
The earlier conditioning space lies in the later one, and the outputs
differ by a member of the later space. Thus the difference is a known translate.
Lemma~\ref{lem:class:conditioning} applies to $\alpha$ by hypothesis
and to $\sigma,\tau$ by Lemmas~\ref{lem:row:sigma} and~\ref{lem:row:admissible}.
By Lemma~\ref{lem:row:identities}, the difference of the two values of
$\Phi_+$ for the chosen penalty is $R_g-R_f$, since the constant offsets cancel.
The entropy difference is $h_g-h_f$, giving $0\leq R_g-R_f\leq2(h_g-h_f)$.
\end{proof}

\begin{lemma}[Addition rows]\label{lem:row:addition}
If $f$ adds a disjoint flag to $g$ as in Definition~\ref{def:row:penalty_rows},
then $0\leq R_f-R_g\leq2(h_f-h_g)$ for each penalty.
\end{lemma}
\begin{proof}
At fixed initial conditioning the inputs are disjoint and independent.
Retaining both conditioning tuples gives the convolution of the two conditional laws.
Apply Lemma~\ref{lem:class:convolution} and average.
The offsets in $R_f-R_g$ cancel as in Lemma~\ref{lem:row:conditioning},
so $0\leq R_f-R_g\leq2(h_f-h_g)$.
\end{proof}

\begin{lemma}[Sum rows]\label{lem:row:sum}
For each penalty in Definition~\ref{def:row:penalty_rows} and $f=(0,v)$ with $v\ne0$, $2h_f-R_f\geq0$.
\end{lemma}
\begin{proof}
Reveal all but one participating input. Up to a known translation
the output is now a single independent input.
Its averaged $h$ and $R$ vanish by Lemmas~\ref{lem:row:zero} and~\ref{lem:row:singleton}.
The upper bound in Lemma~\ref{lem:row:conditioning} gives
$R_f\leq2h_f$, or $2h_f-R_f\geq0$.
\end{proof}

\begin{definition}[Pair cost]\label{def:row:cost}
For disjoint flags $f=(W,v)$ and $g=(W',v')$ let
$U:=W+\langle v\rangle$, $U':=W'+\langle v'\rangle$ and set
\begin{align*}
 D(f,g)&:=\mathcal E(W+W'+\langle v+v'\rangle)
 -\tfrac12(\mathcal E(W)+\mathcal E(U)+\mathcal E(W')+\mathcal E(U')),\\
 Q(f,g)&:=B_\star D(f,g)+\tfrac12(R_f+R_g-h_f-h_g)-L.
\end{align*}
\end{definition}

\begin{definition}[Mixture row]\label{def:row:mixture}
For any flags $f,g$ take replicas $f',g'$ on fresh positions.
With $Q$ from Definition~\ref{def:row:cost} and $0<p<1$, the mixture row is
\begin{equation}\label{eq:mixture}
 p^2 Q(f,f')+2p(1-p)Q(f,g')+(1-p)^2Q(g,g').
\end{equation}
\end{definition}

\begin{definition}[Ensembles of flags]\label{def:row:families}
For $f=(W,v)$ take the posterior ensemble $\mathcal F_f$ of $Z_v$ given $Z_W$
as in Definition~\ref{def:posterior_ensemble}. In the diagonal diagram include
the labels on the support of $f$ in the conditioning tuple.
In the cyclic diagram form $\mathcal F_f$ at fixed $C$ and average over $C$ in $\E$ below.
\end{definition}

\begin{lemma}[Pair cost]\label{lem:row:pair}
For disjoint $f,g$ of Definition~\ref{def:row:cost},
$Q(f,g)=\E[B_\star D(\mathcal F_f,\mathcal F_g)+T_\tau(\mathcal F_f)+T_\tau(\mathcal F_g)]-M_\tau$.
\end{lemma}
\begin{proof}
The two ensembles in Definition~\ref{def:row:families} are sampled independently,
at fixed $C$ in the cyclic diagram. In the diagonal diagram $\E$ denotes
the identity on the already averaged quantities.
By the chain rule the conditional sum entropy equals
$\mathrm{H}[Z_{W+W'+\langle v+v'\rangle}]-\mathrm{H}[Z_W]-\mathrm{H}[Z_{W'}]$
after averaging, using independence on the disjoint supports.
The two conditional input entropies are $\mathrm{H}[Z_U]-\mathrm{H}[Z_W]$ and
$\mathrm{H}[Z_{U'}]-\mathrm{H}[Z_{W'}]$.
Subtracting half of each from the sum entropy gives
$\E D(\mathcal F_f,\mathcal F_g)=D(f,g)$ by Definition~\ref{def:ruzsa},
since the rank terms cancel.

By Definition~\ref{def:row:flag},
$\tfrac12(R_f-h_f)=\E T_\tau(\mathcal F_f)-T_0/2$ and likewise for $g$.
Substitution in Definition~\ref{def:row:cost} with $L=M_\tau-T_0$ gives
\[
 Q(f,g)=\E[B_\star D(\mathcal F_f,\mathcal F_g)+T_\tau(\mathcal F_f)+T_\tau(\mathcal F_g)]-M_\tau.
\]
\end{proof}

\begin{lemma}[Matching flags]\label{lem:inverse_rows}
Under $\mathsf D^{\rm ens}_\tau(B_\star)$, $Q(f,g)\geq0$ for disjoint flags matching
under the operations of Definition~\ref{def:row:operations}.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:row:laws}, the two ensembles agree up to known translations.
These preserve the penalty and the distance, including at fixed $C$
in the cyclic diagram. Lemma~\ref{lem:row:pair} thus gives
\[
 Q(f,g)=\E[B_\star D(\mathcal F_f,\mathcal F_f)+2T_\tau(\mathcal F_f)]-M_\tau\geq0.
\]
The last step follows by applying $\mathsf D^{\rm ens}_\tau(B_\star)$
to $\mathcal F_f$ before averaging.
\end{proof}

\begin{lemma}[Mixtures of flags]\label{lem:row:mixture}
Under $\mathsf D^{\rm ens}_\tau(B_\star)$, every mixture row of Definition~\ref{def:row:mixture} is nonnegative.
\end{lemma}
\begin{proof}
Form the weighted union $\mathcal F_p$ of $\mathcal F_f,\mathcal F_g$ with
probabilities $p,1-p$ as in Definition~\ref{def:ensemble_weighted}.
For two independent draws the two cross terms agree by symmetry.
Take the replicas on fresh positions.
We have
\begin{align*}
 &p^2 Q(f,f')+2p(1-p)Q(f,g')+(1-p)^2Q(g,g')\\
 &=\E[B_\star D(\mathcal F_p,\mathcal F_p)+2T_\tau(\mathcal F_p)]-M_\tau\geq0.
\end{align*}
The first step follows by expanding the weighted union with Lemma~\ref{lem:row:pair}.
The last step follows by applying $\mathsf D^{\rm ens}_\tau(B_\star)$
to that union and averaging over $C$ where applicable.
This gives the nonnegativity of Eq.~\eqref{eq:mixture}.
\end{proof}

\begin{definition}[Quotient coordinates]\label{def:row:quotient}
For $K\subset T$ of codimension two with intermediate spaces $I,J,H$
and a function $F$ of spaces, set
\[
 x':=F(J)+F(H)-F(T)-F(K),\qquad s':=2F(I)+F(J)+F(H)-2F(T)-2F(K).
\]
\end{definition}

\begin{definition}[Quotient flags]\label{def:row:quotientflags}
In Definition~\ref{def:row:quotient}, take $f=(W_f,v)$ and $U_f:=W_f+\langle v\rangle$.
Use (1) $F:=\mathcal E$, $I:=W_f$, $T:=U_f$, or (2) in the cyclic diagram,
$F:=\mathcal U$, $e_0\notin K$, $I:=\langle e_0\rangle+W_f$ and
$T:=\langle e_0\rangle+U_f$, lifting copy rows by zeros.
\end{definition}

\begin{lemma}[Cyclic quotient]\label{lem:quotient_rows}
Under $\mathsf C_\tau(a_i,b_i)$, both cases of Definition~\ref{def:row:quotientflags}
satisfy $a_i x'+b_i s'+R_f-h_f-L\geq0$.
\end{lemma}
\begin{proof}
Choose representatives of the two nonzero classes in $J/K$ and $H/K$.
Their sum represents $I/K$.
Given the tuple for $K$, these two outputs and their sum form a cyclic triple.
In the first case retain the conditioning of the diagram.
In the second use each fixed orientation without prior conditioning on $C$.
The two information quantities are $x',s'$ after averaging, by the chain rule.
For example the first is the sum of the two intermediate entropies minus the joint and base entropies.
Every rank contribution cancels.

The first output conditioned also on the sum has the law of the selected flag up to a translate known from $I$.
In the second case $I$ reveals $C$, so all orientation shifts are known at that point.
Consequently its averaged penalty is $\tau(Z_v\mid Z_{W_f})$.
Apply the cyclic hypothesis at each base value and average.
Since $R_f-h_f-L=2\tau(Z_v\mid Z_{W_f})-M_\tau$, this gives the row.
\end{proof}

\begin{definition}[Observation coordinate]\label{def:row:observe}
In either diagram, for $y\notin W$ set
$D_y(W):=\mathcal E(W+\langle y\rangle)-\tfrac12 R^\sigma_{(W,y)}$.
\end{definition}

\begin{lemma}[Submodularity]\label{lem:projected}
Let $T:=P+Q$, $K:=P\cap Q$ and $y\notin T$. Then $D_y$ of Definition~\ref{def:row:observe}
satisfies $D_y(P)+D_y(Q)-D_y(K)-D_y(T)\geq0$.
\end{lemma}
\begin{proof}
Let $t_\phi$ denote the average entropy of the image of one input, averaging also over the choice of function after taking entropy with the function fixed.
Keep the initial conditioning of the diagram.
By the formula for $\sigma$ and the chain rule,
\begin{align*}
 \tfrac12 R^\sigma_{(W,y)}
 &=h_{(W,y)}-\E_\phi\mathrm{H}[\phi(Z_y)\mid Z_W]+t_\phi,\\
 D_y(W)&=\E_\phi\mathrm{H}[Z_W,\phi(Z_y)]-\dim(W)t-t_\phi.
\end{align*}
Use the original output $y$ in all four expressions.
For a fixed function, the tuples for $P$ and $Q$ have the tuple for $K$ as a common function and together determine exactly the tuple for $T$ up to a change of basis.
The same observation $\phi(Z_y)$ occurs in all four tuples.
Apply entropy submodularity and then average.
The ranks and the four occurrences of $t_\phi$ cancel.
Reducing the output separately in a flag preserves its averaged penalty by translation invariance, even when the translation depends on the conditioning tuple.
\end{proof}

\begin{definition}[Observed quotient]\label{def:row:observed}
In Definition~\ref{def:row:quotient} take $J:=P$, $H:=Q$ and
$F:=D_y$ from Definition~\ref{def:row:observe} for $y\notin T$.
Set $x_*:=x'$, $s_*:=s'$ and $h_*:=D_y(T)-D_y(I)$.
For $p\in P\setminus K$ set $f:=(I,p)$ and $g:=(I+\langle y\rangle,p)$.
\end{definition}

\begin{definition}[Observed penalties]\label{def:row:bounds}
In Definition~\ref{def:row:observed}, independently for each $\eta\in\{\alpha,\sigma\}$
choose $B_\eta$ from $R_f^\eta$ and $R_g^\eta+2(h_*-h_g)$.
\end{definition}

\begin{lemma}[Observed quotient]\label{lem:observed}
Under $\mathsf C_\tau(a_i,b_i)$, each choice in Definition~\ref{def:row:bounds} gives
$a_i x_*+b_i s_*+(1-\rho)B_\alpha+\rho B_\sigma-h_*-L\geq0$.
\end{lemma}
\begin{proof}
Draw a random function $\phi$ as in Definition~\ref{def:row:penalty} independently of the sample.
Set $O:=(\phi,\phi(Z_y))$.
All variables retain the initial conditioning of the diagram.
The proof of Lemma~\ref{lem:projected} gives
\[
 D_y(W)=\mathrm{H}[Z_W\mid O]-\dim(W)t+c_y,
\]
where $c_y:=\E_\phi\mathrm{H}[\phi(Z_y)]-t_\phi$ is independent of $W$.
For each fixed function this follows by the chain rule, and averaging includes the function in $O$.

Pick $q\in Q\setminus K$.
Then $p+q$ represents $I/K$.
Condition on $Z_K,O$ and apply $\mathsf C_\tau(a_i,b_i)$ to $Z_p,Z_q,Z_{p+q}$.
After averaging, the two information quantities are $x_*,s_*$ by the chain rule, just as in Lemma~\ref{lem:quotient_rows}.
The constants $c_y$ cancel.
Conditioning also on the sum gives the law of $Z_p$ given $Z_I,O$.
Its entropy minus $t$ is $h_*$.

Take $T_0^\eta$ from Definition~\ref{def:row:components}.
Put $R_*^\eta:=2\eta(Z_p\mid Z_I,O)-T_0^\eta+h_*$.
Revealing $O$ after $Z_I$ gives $R_*^\eta\leq R_f^\eta$ by Eq.~\eqref{eq:core_two_sided}.
Revealing $Z_y$ next gives the same conditional entropy and averaged penalty as for $g$, since the function is independent and its observed value is then determined.
By the other side of Eq.~\eqref{eq:core_two_sided},
\[
 R_*^\eta-R_g^\eta\leq2(h_*-h_g).
\]
Thus $R_*^\eta\leq B_\eta$ for either choice.
For $\eta=\sigma$, the average defining the penalty uses a fresh independent function on each conditional law.
The $\mathsf C_\tau(a_i,b_i)$ inequality just obtained gives
\[
 L\leq a_i x_*+b_i s_*+(1-\rho)R_*^\alpha+\rho R_*^\sigma-h_*.
\]
Substituting the two upper bounds proves the assertion.
\end{proof}

\subsection{Auxiliary cyclic estimates}
\label{sec:auxiliary}

\begin{definition}[Auxiliary penalties]\label{def:row:aux}
For $A+B+C=0$ put
\begin{align*}
 \Gamma&:=\tau(A)+\tau(B)-2\tau(A\mid C)+s/2,\\
 \Omega&:=\tau(C\mid A)+\tau(C\mid B)-2\tau(A\mid C),\\
 \Xi&:=2\tau(C)-2\tau(A\mid C).
\end{align*}
\end{definition}

\begin{definition}[Auxiliary tuples]\label{def:row:tuples}
Read $(a,b,g,h,j)$ down the first column and then the second.
\begin{equation}\label{eq:moment_aux_pairs}
\begin{aligned}[b]
 &(3.294436,3.197167,0,0.27066,0),&
 &(3.335325,3.094235,0.15253,0.25431,0),\\
 &(3.076136,3.246805,0.638,0,0),&
 &(2.924562,3.317749,0.491137,0.185985,0.001224),\\
 &(3.368898,3.056950,0.26731,0.23528,0),&
 &(3.650191,2.978218,0.321886,0,0.160175).
\end{aligned}
\end{equation}
\end{definition}

\begin{definition}[Auxiliary quotient]\label{def:row:auxquot}
In case 1 of Definition~\ref{def:row:quotientflags}, take $p\in J\setminus K$,
$r\in H\setminus K$, $y:=p+r$ and $f:=(I,p)$. Set
$\Gamma':=\tfrac12(R_{(K,p)}+R_{(K,r)})-R_f$,
$\Omega':=\tfrac12(R_{(J,y)}+R_{(H,y)})-R_f+x'-s'/2$ and
$\Xi':=R_{(K,y)}-R_f+x'-s'$. The quotient row is
\[
 a x'+b s'+g\Gamma'+h\Omega'+j\Xi'+R_f-h_f-L.
\]
\end{definition}

\begin{lemma}[Auxiliary cyclic bound]\label{lem:tilted}
Under $\mathsf H_\tau(B_\star,1)$, each tuple of Definition~\ref{def:row:tuples}
gives $M_\tau-2\tau(A\mid C)\leq ax+bs+g\Gamma+h\Omega+j\Xi$ for $A+B+C=0$.
\end{lemma}
\begin{proof}
Take $\Gamma,\Omega,\Xi$ from Definition~\ref{def:row:aux}.
Use only the six auxiliary identities in Lemma~\ref{lem:arithmetic:aux}.
Their ordinary rows are nonnegative by
Lemmas~\ref{lem:row:positive}--\ref{lem:row:sum},
\ref{lem:inverse_rows},~\ref{lem:row:mixture},~\ref{lem:quotient_rows},
\ref{lem:projected} and~\ref{lem:observed}.
For the oriented rows use Lemmas~\ref{lem:lift:bound},~\ref{lem:basic_rows},
\ref{lem:oriented:conditioning} and~\ref{lem:oriented:quotient}.
The coordinates of $\Gamma,\Omega,\Xi$ follow from
Lemmas~\ref{lem:oriented},~\ref{lem:oriented:omega} and~\ref{lem:oriented:xi}, respectively.
None of the six identities uses the auxiliary quotient row or a row of Lemma~\ref{lem:observed_omega}.
We have
\[
 M_\tau-2\tau(A\mid C)-g\Gamma-h\Omega-j\Xi\leq q_\star(ax+bs)\leq ax+bs.
\]
The first step follows from Eq.~\eqref{eq:inner} and the auxiliary coefficient bounds.
The last step uses $x,s\geq0$ and $q_\star<1$.
Adding back the three terms gives the asserted bound without a sign condition on $\Omega$ or $\Xi$.
\end{proof}

\begin{lemma}[Auxiliary quotient]\label{lem:row:auxquot}
Under $\mathsf H_\tau(B_\star,1)$, the row of Definition~\ref{def:row:auxquot}
is nonnegative for every tuple of Definition~\ref{def:row:tuples}.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:tilted} to $Z_p,Z_r,Z_y$ after conditioning on $Z_K$, retaining the initial conditioning of the diagram.
Revealing $Z_y$ gives the conditioning tuple for $I$, up to a change of basis.
Thus the posterior penalty is $\tau(Z_p\mid Z_I)$.
Revealing $Z_p$ or $Z_r$ instead gives the conditioning tuple for $J$ or $H$, respectively.

To compute the average of $\Gamma$, the entropy correction in $\tfrac12(R_{(K,p)}+R_{(K,r)})-R_f$ is
\[
 \tfrac12(h_{(K,p)}+h_{(K,r)})-h_f
 =\tfrac12(\mathcal E(J)+\mathcal E(H))-\mathcal E(K)-\mathcal E(T)+\mathcal E(I)=s'/2.
\]
For $\Omega$ the corresponding correction is
\[
 \tfrac12(h_{(J,y)}+h_{(H,y)})-h_f
 =\mathcal E(I)-\tfrac12(\mathcal E(J)+\mathcal E(H))=s'/2-x'.
\]
For $\Xi$ we have
\[
 h_{(K,y)}-h_f=2\mathcal E(I)-\mathcal E(K)-\mathcal E(T)=s'-x'.
\]
In each calculation the first step follows by expanding the flag entropies
in Definition~\ref{def:row:flag}. The last step follows from the two
information quantities of Definition~\ref{def:row:quotient}.
Substitution of the penalties now gives $\Gamma'$, $\Omega'$ and $\Xi'$ as the averages of $\Gamma$, $\Omega$ and $\Xi$, respectively.
Since $R_f-h_f-L=2\tau(Z_p\mid Z_I)-M_\tau$, averaging the cyclic estimate gives the claimed row.
\end{proof}

\begin{definition}[Oriented penalties]\label{def:row:oriented}
For $Y$ in Definition~\ref{def:row:orient}, take $f=(W,v)$, $v\notin W$, $T:=W+\langle v\rangle$.
Evaluate penalties at fixed orientation before averaging. Subscripts denote evaluation at $f$. Set
\[
 \widetilde h(W,v):=\mathcal U(T)-\mathcal U(W),\qquad
 \widetilde R(W,v):=2\E_\epsilon\tau(Y_v\mid Y_W)-T_0+\widetilde h(W,v).
\]
\end{definition}

\begin{definition}[Oriented rows]\label{def:row:orientedrows}
Use the conditioning rows of Definition~\ref{def:row:penalty_rows}
and the quotient row of Lemma~\ref{lem:quotient_rows} with $F:=\mathcal U$ and
$\widetilde R,\widetilde h$ from Definition~\ref{def:row:oriented}.
Allow any $K\subset T$ of codimension two, intermediate $I$ and $f=(I,v)$ with $v\in T\setminus I$.
\end{definition}

\begin{definition}[Oriented coordinates]\label{def:row:orientedcoordinates}
Define the oriented values of $\Gamma,\Omega,\Xi$ in Definition~\ref{def:row:aux}
to be, respectively,
\[
 \widetilde R(0,e_1),\qquad \widetilde R(\langle e_1\rangle,e_0)+x-s/2,\qquad \widetilde R(0,e_0)+x-s.
\]
\end{definition}

\begin{lemma}[Oriented marginal penalty]\label{lem:oriented}
In Definition~\ref{def:row:orientedcoordinates}, $\widetilde R(0,e_1)=\Gamma$.
\end{lemma}
\begin{proof}
The first oriented copy has law $A$ or $B$ with equal weight.
By Lemma~\ref{lem:lift:singleton}, $\widetilde h(0,e_1)=s/2$.
With $T_0=2\tau(A\mid C)$, Definition~\ref{def:row:oriented} gives
$\widetilde R(0,e_1)=\tau(A)+\tau(B)-2\tau(A\mid C)+s/2=\Gamma$.
\end{proof}

\begin{lemma}[Oriented conditional penalty]\label{lem:oriented:omega}
In Definition~\ref{def:row:orientedcoordinates},
$\widetilde R(\langle e_1\rangle,e_0)+x-s/2=\Omega$.
\end{lemma}
\begin{proof}
Jointly with $C$ the first copy has law $A$ or $B$ with equal weight.
By Lemmas~\ref{lem:lift:retained} and~\ref{lem:row:zero},
$\mathcal U(\langle e_0,e_1\rangle)=s-x$.
Subtracting $\mathcal U(\langle e_1\rangle)=s/2$ from Lemma~\ref{lem:lift:singleton}
gives $\widetilde h(\langle e_1\rangle,e_0)=s/2-x$.
Thus $\widetilde R(\langle e_1\rangle,e_0)+x-s/2
=\tau(C\mid A)+\tau(C\mid B)-2\tau(A\mid C)=\Omega$.
\end{proof}

\begin{lemma}[Retained penalty]\label{lem:oriented:xi}
In Definition~\ref{def:row:orientedcoordinates}, $\widetilde R(0,e_0)+x-s=\Xi$.
\end{lemma}
\begin{proof}
The output is $C$ at every orientation.
Lemma~\ref{lem:lift:retained} with $P=0$ gives
$\widetilde h(0,e_0)=\mathrm{H}[C]-t=s-x$.
Hence $\widetilde R(0,e_0)+x-s=2\tau(C)-2\tau(A\mid C)=\Xi$.
\end{proof}

\begin{lemma}[Oriented conditioning]\label{lem:oriented:conditioning}
If $f$ further conditions $g$ as in Definition~\ref{def:row:orientedrows}, then
$0\leq\widetilde R_g-\widetilde R_f\leq2(\widetilde h_g-\widetilde h_f)$.
\end{lemma}
\begin{proof}
At each orientation apply Eq.~\eqref{eq:core_two_sided} to the two
nested conditioning tuples with the same output.
Adding a known translate preserves the penalty.
The normalized entropy difference is the mutual information gained.
Adding this difference to the bounds on twice the penalty difference
and averaging gives
$0\leq\widetilde R_g-\widetilde R_f\leq2(\widetilde h_g-\widetilde h_f)$.
\end{proof}

\begin{lemma}[Oriented quotient]\label{lem:oriented:quotient}
Under $\mathsf C_\tau(a_i,b_i)$, the quotient of Definition~\ref{def:row:orientedrows}
satisfies $a_i x'+b_i s'+\widetilde R_f-\widetilde h_f-L\geq0$.
\end{lemma}
\begin{proof}
At each orientation, condition on $Y_K$ and use the triple formed by
representatives for the two intermediate spaces other than $I$ and their sum.
The sum represents $I/K$.
Conditioning on it gives the law of $Y_v$ given $Y_I$ up to a known translate.
As in Lemma~\ref{lem:quotient_rows}, the averaged information quantities
are $x',s'$. Applying the primary cyclic hypothesis at each conditioning
value and averaging over orientations gives
$M_\tau-2\E_\epsilon\tau(Y_v\mid Y_I)\leq a_i x'+b_i s'$.
By Definition~\ref{def:row:oriented}, this is
$a_i x'+b_i s'+\widetilde R_f-\widetilde h_f-L\geq0$.
\end{proof}

\begin{definition}[Five flags]\label{def:row:five}
In Definition~\ref{def:row:observed} take $q\in Q\setminus K$ and let
$(W_j,v_j)$ run through $(I,p),(P,q),(Q,p),(K,p),(K,q)$ in order.
Set $T_j:=W_j+\langle v_j\rangle$, $d_j:=(W_j+\langle y\rangle,v_j)$ and $t_j:=D_y(T_j)-D_y(W_j)$.
\end{definition}

\begin{definition}[Flag bounds]\label{def:row:flagbounds}
For each flag in Definition~\ref{def:row:five} and $\eta\in\{\alpha,\sigma\}$ choose $B_j^\eta$ from
\begin{equation}\label{eq:flag_bound}
 R_{(W_j,v_j)}^\eta,\qquad R_{d_j}^\eta+2(t_j-h_{d_j}).
\end{equation}
Set $B_j:=(1-\rho)B_j^\alpha+\rho B_j^\sigma$.
\end{definition}

\begin{definition}[Two choices of bounds]\label{def:row:choices}
Use $(a,b,g,h,0)$ from Eq.~\eqref{eq:moment_aux_pairs}.
In case 1 take the first tuple ($g=0$) and choose the bounds in Definition~\ref{def:row:flagbounds}
independently for both penalties at flags 1 to 3. In case 2 take the fourth tuple and use the
first bound throughout except for $\alpha$ at flags 4 and 5, where the second applies.
\end{definition}

\begin{definition}[Observed auxiliary row]\label{def:row:observedaux}
For either case of Definition~\ref{def:row:choices} the row is
\[
 (a+h)x_*+(b-h/2)s_*+(1-g-h)B_1+\tfrac h2(B_2+B_3)+\tfrac g2(B_4+B_5)-t_1-L.
\]
\end{definition}

\begin{lemma}[Observed auxiliary bounds]\label{lem:observed_omega}
Assume $\mathsf H_\tau(B_\star,1)$ of Definition~\ref{def:row:simultaneous}. The row in Definition~\ref{def:row:observedaux}
is nonnegative in both cases of Definition~\ref{def:row:choices}.
\end{lemma}
\begin{proof}
Use the common observation $O$ from Lemma~\ref{lem:observed}.
Define
\[
 R_j^*:=2\tau(Z_{v_j}\mid Z_{W_j},O)-T_0+t_j.
\]
For each flag $t_j=\mathrm{H}[Z_{v_j}\mid Z_{W_j},O]-t$.
The two conditioning estimates in the proof of Lemma~\ref{lem:observed} give $R_j^*\leq B_j$.

Apply Lemma~\ref{lem:tilted} to $Z_p,Z_q,Z_{p+q}$ conditioned on $Z_K,O$.
Their information quantities average to $x_*,s_*$.
Flags four and five give the marginal penalties for $Z_p$ and $Z_q$ under this conditioning.
After revealing $Z_p$, the sum is a known translate of $Z_q$, and after revealing $Z_q$, it is a known translate of $Z_p$.
Thus flags two and three give the two conditional penalties in $\Omega$.
We have
\begin{align*}
 \tfrac12(t_2+t_3)-t_1&=D_y(I)-\tfrac12(D_y(P)+D_y(Q))=s_*/2-x_*,\\
 \tfrac12(t_4+t_5)-t_1&=\tfrac12(D_y(P)+D_y(Q))-D_y(K)-D_y(T)+D_y(I)=s_*/2.
\end{align*}
Consequently the average of $\Omega$ equals $\tfrac12(R_2^*+R_3^*)-R_1^*+x_*-s_*/2$ and the average of $\Gamma$ equals $\tfrac12(R_4^*+R_5^*)-R_1^*$.
The posterior penalty gives $R_1^*-t_1-L$ as in Lemma~\ref{lem:observed}.
Substitution gives
\[
 L\leq (a+h)x_*+(b-h/2)s_*+(1-g-h)R_1^*+\tfrac h2(R_2^*+R_3^*)+\tfrac g2(R_4^*+R_5^*)-t_1.
\]
Since $g,h\geq0$ and $g+h\leq1$, every penalty coordinate can be replaced by its upper bound.
\end{proof}

\subsection{Sums and unequal blocks of copies}
\label{sec:recurrence}\label{sec:blocks}

\begin{definition}[Sums of copies]\label{def:row:sums}
In the cyclic diagram set $v_k:=e_1+\cdots+e_k$,
$p_k:=\mathcal E(\langle v_k\rangle)$ and $z_k:=\mathcal U(\langle v_k\rangle)-p_k$ for $k\geq1$.
\end{definition}

\begin{lemma}[Initial information]\label{lem:row:initial_information}
In Definition~\ref{def:row:sums}, $z_1=s/2$.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:row:zero} gives $p_1=0$.
Thus Lemma~\ref{lem:lift:singleton} gives $z_1=\mathcal U(\langle e_1\rangle)=s/2$.
\end{proof}

\begin{lemma}[Information in a sum]\label{lem:row:information}
In Definition~\ref{def:row:sums}, $z_k\geq0$ for every $k\geq1$.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:lift:bound} on $P=\langle v_k\rangle$ gives
$z_k=\mathcal U(P)-\mathcal E(P)\geq0$.
\end{proof}

\begin{lemma}[Recurrence]\label{lem:recurrence}
If $\mathsf C_\tau(a,b)$ holds with $a,b\geq1$, then
$L\leq ax+bs-(a-1)(p_k-p_{k-1})+2(a+b)z_{k-1}-(a+2b)z_k$ for $k\geq2$.
\end{lemma}
\begin{proof}
Use the second case of Lemma~\ref{lem:quotient_rows} with $(a,b)$ in place of $(a_i,b_i)$ and
$K:=\langle v_k\rangle$, $I:=K+\langle e_0\rangle$ and $T:=I+\langle e_1\rangle$.
For the other two intermediate spaces the projection is spanned by $e_1,v_k+e_1$.
By Lemmas~\ref{lem:lift} and~\ref{lem:lift:singleton}, subadditivity gives
$\mathcal U(J)=\mathcal U(H)\leq s/2+p_{k-1}+z_{k-1}$.
By Definition~\ref{def:row:sums} and Lemma~\ref{lem:lift:retained}, the other three values are
\[
 \mathcal U(K)=p_k+z_k,\quad
 \mathcal U(I)=s-x+p_k,\quad
 \mathcal U(T)=s-x+p_{k-1},
\]
where the last step uses conditional independence of disjoint sums.
Consequently
\[
 x'\leq x-(p_k-p_{k-1})+2z_{k-1}-z_k,\qquad
 s'\leq s+2z_{k-1}-2z_k.
\]
The flag conditions $Z_1$ on $Z_{v_k}$, so $h_f=p_{k-1}-p_k$ and $R_f\leq0$ by Lemmas~\ref{lem:row:conditioning} and~\ref{lem:row:singleton}.
Substituting these inequalities gives
\begin{equation}\label{eq:recurrence}
 L\leq ax+bs-(a-1)(p_k-p_{k-1})+2(a+b)z_{k-1}-(a+2b)z_k.
\end{equation}

Successive instances of Eq.~\eqref{eq:recurrence} with weights $1,r,\ldots,r^{m-2}$ for $k=2,\ldots,m$, where $r:=(a+2b)/(2(a+b))$, cancel the intermediate $z_k$ exactly.
The initial term is $2(a+b)z_1=(a+b)s$ by Lemma~\ref{lem:row:initial_information}.
The remaining term involving $z_m$ is nonpositive by Lemma~\ref{lem:row:information}.
The finite identities below permit different pairs at different steps and use the constituent rows of the recurrence separately.
\end{proof}

\begin{definition}[Unequal blocks]\label{def:row:blocks}
In either diagram, sum the inputs on disjoint blocks of positive sizes
$\mathbf r:=(r_1,\ldots,r_\ell)$ to obtain $Y_1,\ldots,Y_\ell$. Let $f$ output $Y_1$
given the differences $Y_1+Y_j$ for $2\leq j\leq\ell$.
Denote the concatenation of two copies of $\mathbf r$ by $(\mathbf r,\mathbf r)$.
\end{definition}

\begin{definition}[Block entropies]\label{def:row:blockentropy}
For the sums in Definition~\ref{def:row:blocks} set
\[
 F(\mathbf r):=\mathrm{H}[Y_1+Y_2,\ldots,Y_1+Y_\ell]-(\ell-1)t,
 \qquad P(\mathbf r):=\sum_{j=1}^{\ell}(\mathrm{H}[Y_j]-t).
\]
\end{definition}

\begin{lemma}[Unequal blocks]\label{lem:blocks}
Under $\mathsf D^{\rm ens}_\tau(B_\star)$, the entropies in Definition~\ref{def:row:blockentropy} satisfy
$L\leq B_\star(F(\mathbf r,\mathbf r)-F(\mathbf r)-P(\mathbf r))+R_f+F(\mathbf r)-P(\mathbf r)$.
\end{lemma}
\begin{proof}
The conditioning space has normalized entropy $F(\mathbf r)$.
Adjoining the output gives all the block sums and hence normalized entropy $P(\mathbf r)$ by independence at fixed conditioning.
For an independent replica, knowing both lists of differences and the sum of the two outputs is equivalent to knowing all differences relative to the first output in the combined list.
Thus Lemma~\ref{lem:inverse_rows} gives the claimed bound.

For instance, with block sizes $(3,2,1)$ and six positions the three sums have binary masks $7,24,32$.
The conditioning rows have masks $31,39$.
The corresponding comparison uses a space on twelve inputs.
This construction allows new comparisons by replacing any one of the inputs by a sum on fresh positions, with its entropy contribution accounted for by $P(\mathbf r)$.
\end{proof}

\subsection{Binary row spaces for the finite comparisons}
\label{sec:catalogue}

\begin{definition}[Compositions of flags]\label{def:binary_row_lists}
\normalfont
Start with $o:=(0,e_1)$ on one input. For $f=(W,v)$ and $g=(V,w)$
on disjoint inputs put
\[
 f\oplus g:=(W+V,v+w),\qquad
 f\parallel g:=(W+V+\langle v+w\rangle,v).
\]
\end{definition}

\begin{definition}[Composition trees]\label{def:binary:trees}
A composition is a tree with leaves $o$ and the operations of Definition~\ref{def:binary_row_lists} at
the internal vertices. Merge consecutive operations of the same
kind into one vertex. The weight of a tree is the product of the
arities of its internal vertices, with empty product one.
\end{definition}

\begin{definition}[Binary spaces]\label{def:binary:spaces}
Take $d=2$ for $\mathrm C,\mathrm E,\mathrm Q,\mathrm G$ and $d=3$ for $\mathrm P,\mathrm O,\mathrm{O3},\mathrm{O5}$.
Choose $K_0\leq\mathbb{F}_2^b$ and $z_1,\ldots,z_d$ independent modulo $K_0$.
Set $V:=(K_0\times\{0\})+\langle(z_i,e_i):1\leq i\leq d\rangle\leq\mathbb{F}_2^{b+d}$.
For both $V$ and $V^\perp$ require the first $b$ columns of a basis matrix to be nonzero and pairwise distinct.
\end{definition}

\begin{definition}[Substitution of flags]\label{def:matrix_substitution}
In Definition~\ref{def:binary:spaces}, choose $b$ compositions $f_j=(W_j,v_j)$ on disjoint inputs.
Define $\phi$ linearly by $\phi(e_j):=v_j$. Use the tuple $(K,x_1,\ldots,x_d)$ with
$K:=\phi(K_0)+\sum_{j=1}^b W_j$ and $x_i:=\phi(z_i)$.
In $\mathrm C$, $x_1$ gives the additional conditioning row and $x_2$ the output.
\end{definition}

\begin{definition}[Forest weights]\label{def:binary:forest}
For the $b$ trees in Definition~\ref{def:matrix_substitution}, let
$w_1,\ldots,w_b$ be their weights as in Definition~\ref{def:binary:trees}. Put
$P:=\prod_{j=1}^b w_j$ and $M:=\max_{1\leq j\leq b}w_j$.
\end{definition}

\begin{definition}[Allowed forests]\label{def:binary:allowed}
With $P,M$ as in Definition~\ref{def:binary:forest}, put $u:=2^{11-b-d}$ and $v:=8^{3-d}$.
Up to permutation of inputs, take all substitutions in Definition~\ref{def:matrix_substitution} satisfying
\[
 P\leq\min\{2u^d,150v\},\qquad M\leq\min\{3u,24v\}.
\]
\end{definition}

\begin{lemma}[Finiteness and independence after substitution]\label{lem:tree_reduction}
The family in Definition~\ref{def:binary:allowed} is finite.
Each such forest has $d\leq b\leq11-d$ and at most $b+P-1$ leaves.
The vectors $x_1,\ldots,x_d$ in Definition~\ref{def:matrix_substitution} are independent modulo $K$.
\end{lemma}
\begin{proof}
The independence of $z_1,\ldots,z_d$ modulo $K_0$ gives $d\leq b$. If $b+d\geq12$, then
$1\leq P\leq2u^d\leq2^{1-d}<1$, a contradiction.
Let $N$ and $H$ count the leaves and internal vertices, respectively.
Write $a_x$ for the arity of an internal vertex $x$. The forest has $b$ roots,
so counting edges gives $\sum_x a_x=N+H-b$. Expanding the product gives
\[
 N-b=\sum_x(a_x-1)\leq\prod_x(1+(a_x-1))-1=P-1.
\]
Since $a_x\geq2$, we have $2^H\leq P\leq150v\leq1200$, so $H\leq10$.
Thus $N+H$ is bounded, and there are only finitely many forests up to
permutation of inputs since each internal vertex has two possible operations.
For each $b$ there are also only finitely many choices of $K_0$ and $z_1,\ldots,z_d$.

For $\oplus$ the output is the sum of the constituent outputs.
For $\parallel$ the conditioning space contains all pairwise sums
of the outputs, so any one output represents the same coset.
Both operations are thus associative and commutative up to output
reduction and permutation of inputs. Inductively the child outputs are independent modulo the sum
of their conditioning spaces by disjointness. Their sum is nonzero
in this quotient, and the pairwise sums span precisely the even sums.
Thus either operation gives a nonzero output modulo the new conditioning
space. By disjointness the $v_j$ are independent modulo $\sum_j W_j$.
Hence $\sum_i c_i x_i\in K$ implies $\sum_i c_i z_i\in K_0$, so every
$c_i$ vanishes.
\end{proof}

\begin{lemma}[Successive conditioning]\label{lem:tree:conditioning}
A comparison in Lemma~\ref{lem:row:conditioning} conditioning on several additional rows is the sum of the successive single-row comparisons.
\end{lemma}
\begin{proof}
In a chain of conditioning
spaces with fixed output outside the largest space, the terms at each
intermediate flag cancel in both differences of
the conditioning inequalities of Lemma~\ref{lem:row:conditioning}.
\end{proof}

\begin{lemma}[Average of the conditioning rows]\label{lem:tree:average}
For a single step in Lemma~\ref{lem:tree:conditioning}, the mean of the two nonnegative differences equals the row of type $\mathrm E$.
\end{lemma}
\begin{proof}
The penalty terms in Lemma~\ref{lem:row:conditioning} cancel on addition.
By Definition~\ref{def:row:flag}, the average is
\[
 h_{(K,v)}-h_{(K+\langle u\rangle,v)}
 =\mathcal E(K+\langle v\rangle)+\mathcal E(K+\langle u\rangle)
 -\mathcal E(K)-\mathcal E(K+\langle u,v\rangle).
\]
\end{proof}

\begin{lemma}[Repeated columns]\label{lem:tree:columns}
Duplicating a copy column in $V$ of Definition~\ref{def:binary:spaces} corresponds to $\oplus$.
\end{lemma}
\begin{proof}
Duplicating column $j$ replaces $e_j$ by the sum of two fresh unit rows. This is the output of $\oplus$ in Definition~\ref{def:binary_row_lists}.
\end{proof}

\begin{lemma}[Repeated dual columns]\label{lem:tree:dual}
Duplicating a copy column in $V^\perp$ of Definition~\ref{def:binary:spaces} corresponds to $\parallel$.
\end{lemma}
\begin{proof}
In the primal space this operation takes the inverse image of $V$ under addition of the two new coordinates.
The kernel adds their sum to the conditioning space, and either coordinate represents the old output. This is $\parallel$ by Definition~\ref{def:binary_row_lists}.
\end{proof}

\begin{lemma}[Zero columns]\label{lem:tree:zero}
Removing a zero copy column of $V$ or $V^\perp$ leaves the entropy differences and flag penalties unchanged.
\end{lemma}
\begin{proof}
A zero column of $V$ is unused. A zero column of $V^\perp$ gives an independent unit summand of the conditioning space in $V$.
This summand cancels in entropy differences by Lemma~\ref{lem:row:additive} and drops out of each flag by Lemma~\ref{lem:coordinates}.
\end{proof}

\begin{lemma}[Enumeration of spaces]\label{lem:tree:enumerate}
In Definition~\ref{def:binary:allowed}, $V$ or $V^\perp$ has a basis matrix with at most five rows and a column basis among the first $b$ columns.
\end{lemma}
\begin{proof}
Choose the space of smaller dimension among $V,V^\perp$.
By Lemma~\ref{lem:tree_reduction} its dimension is at most $\lfloor(b+d)/2\rfloor\leq5$.
If $(0,t)\in V$, then $\sum_i t_i z_i\in K_0$, so $t=0$.
If $(0,t)\in V^\perp$, taking the inner product with $(z_i,e_i)$ gives $t_i=0$ for each $i$.
Thus restriction to the first $b$ positions is injective on either space,
so the first $b$ columns of a basis matrix span. Thus one can put a basis of these columns first,
sort the other copy columns and retain one representative under
permutation. The last $d$ columns remain ordered. Recover $K_0$
from the vectors of $V$ ending in zero and take $z_i$ from any vector
ending in $e_i$.

For example, using Lemma~\ref{lem:tree:columns}, take $K_0=\langle e_1+e_2+e_3\rangle$, $z_1=e_1$,
$z_2=e_2$. Substitute two single inputs and the sum of the remaining
$n-2$ inputs, with $3\leq n\leq190$. The first three columns of a basis
matrix of $V$ are independent. In $V^\perp$ the first three entries of
a vector are $(a,b',a+b')$ with $a,b'\in\mathbb{F}_2$ arbitrary, so the three
columns are nonzero and distinct. Here $d=2$ and $b=3$, so $u=64$ and $v=8$.
The tree weights are $1,1,n-2$, with a single leaf when $n=3$.
Hence $P=M=n-2\leq188$, which satisfies both bounds in Definition~\ref{def:binary:allowed}.
Then $K=\langle e_1+\cdots+e_n\rangle$.
Put $E_j:=\mathcal E(\langle e_1+\cdots+e_j\rangle)$. The row of type
$\mathrm E$ becomes $2E_{n-1}-E_n-E_{n-2}$ by additivity on disjoint
inputs.
\end{proof}

\begin{definition}[Flag families]\label{def:ordinary_flag_sets}
Use positive indices. Let $s_n,p_n$ be the $\oplus,\parallel$ sums of $n$ copies of $o$, respectively.
Set $q_n:=o\oplus p_n$ and $t_{a,b}:=s_a\parallel s_b$.
Let $\mathcal F(n,r)$ consist of expressions on at most $n$ copies of $o$ with at most $r$ binary operations $\parallel$.
\end{definition}

\begin{definition}[Addition pairs]\label{def:flags:add}
For $\mathrm A$ take ordered pairs on disjoint inputs from Definition~\ref{def:ordinary_flag_sets}.
Use $(s_i,s_j)$ for $i+j\leq26$, $j\leq7$, and $(s_i,t_{a,b}),(s_j\oplus t_{a,b},o)$ for $a\leq b$, $a+b\leq16$, $i\leq6$, $j\leq4$.
Also use $(o,p_j)$ for $2\leq j\leq62$, $(s_7,p_4)$ and $(o,s_a\parallel p_b)$ for $a=2,3$, $5\leq b\leq7$.
\end{definition}

\begin{definition}[Additional mixture flags]\label{def:flags:extra}
Let $\mathcal H$ consist of $q_2,q_3$, the $t_{1,j}$ for $3\leq j\leq7$, the $o\oplus t_{j,j}$ for $2\leq j\leq4$ and
\[
\begin{gathered}
 o\oplus t_{1,2},\quad o\oplus(p_2\parallel s_2),\quad
 o\parallel(s_2\oplus p_2),\quad o\oplus(o\parallel t_{2,2}),\\
 o\parallel(o\oplus p_2\oplus p_2),\quad
 o\oplus(o\parallel t_{2,3}),\quad
 o\oplus(p_4\parallel s_2),\quad o\parallel t_{3,5}.
\end{gathered}
\]
\end{definition}

\begin{definition}[Mixture pairs]\label{def:flags:mix}
For $\mathrm M$ take distinct flags from any one of
$\{s_j:7\leq j\leq35\}$, $\{p_j:32\leq j\leq35\}$, $\{q_j:2\leq j\leq30\}$ and $\mathcal H$ of Definition~\ref{def:flags:extra}.
Use probability $1/2$ for the first two sets and all $j/14400$ with $1\leq j<14400$ for the last two.
\end{definition}

\begin{definition}[Single flags]\label{def:flags:single}
For $\mathrm B$ use $\mathcal F(7,4)\cup\mathcal F(9,2)$, all flags in Definition~\ref{def:flags:mix},
$s_n$ for $n\leq95$, $p_n$ for $n\leq39$ and $q_n$ for $2\leq n\leq30$.
\end{definition}

\begin{definition}[Covering flags]\label{def:flags:cover}
For $\mathrm Z$ use $(W,v)\in\mathcal F(7,4)$ with $W\ne0$ and $t_{a,b}$ with up to three extra copies of $o$ added by $\oplus$, using at most fourteen inputs in total.
Include $t_{a,b}\oplus t_{c,d}$ for $a+b,c+d\leq8$, $a+b+c+d\leq14$.
If $a+b+c+d\leq8$, one may also add $o$ by $\oplus$.
\end{definition}

\begin{definition}[Further covering flags]\label{def:flags:more}
In addition to Definition~\ref{def:flags:cover}, include in $\mathrm Z$ the flags $e\oplus(p_j\parallel(s_2\oplus f))$ for $j=1,3$ and
\[
 e\in\{o,s_2,p_2,t_{1,3},t_{2,2}\},\qquad
 f\in\{p_2,p_3,p_2\parallel s_3,o\parallel t_{2,3},o\parallel t_{2,2}\}.
\]
\end{definition}

\begin{definition}[Retained variable]\label{def:retained_families}
Let $e_0$ represent the retained variable and set $z_n:=e_1+\cdots+e_n$.
In all retained families identify lifts under $(c,x)\mapsto(c+\ell(x),x)$ for any linear functional $\ell$ on the copy positions.
Take $\langle z_n\rangle$ for $\mathrm D$ with $1\leq n\leq124$ and output $z_n$ for $\mathrm S$ with $1\leq n\leq95$.
\end{definition}

\begin{definition}[Retained quotients]\label{def:retained:quotient}
For $\mathrm{QU}$ take $(K,u,v):=(\langle z_n\rangle,e_0,e_1)$ for $2\leq n\leq124$.
Also use $(K,e_0,z_2)$ with $K=\langle e_1+e_3\rangle$ or $K=\langle z_4\rangle$.
\end{definition}

\begin{definition}[Small retained spaces]\label{def:retained:small}
For $\mathrm U,\mathrm R,\mathrm{R1}$ and $1\leq n\leq6$, take $K$ on $n$ copy positions and
$(u,v)\in\{(a,b),(e_0,a),(a,e_0),(a,a+e_0)\}$.
Require the copy rows in each choice to be independent modulo $K$ and $T:=K+\langle u,v\rangle$ to use all $n$ copy positions.
\end{definition}

\begin{definition}[Larger retained spaces]\label{def:retained:extra}
For $\mathrm U$ also take $(0,e_1,z_n+e_1)$ for $7\leq n\leq124$ and $(\langle z_n\rangle,e_1,e_1+e_0)$ for $7\leq n\leq12$.
\end{definition}

\subsection{The polygon construction}
\label{sec:arithmetic}

We construct the primary pairs by intersecting polygons. Throughout
the construction the rows are formal linear expressions. We use
the cyclic rows of Lemma~\ref{lem:finite_records} in the coordinates
of Lemma~\ref{lem:normalize}, with the constants in Eq.~\eqref{eq:constants}
and the auxiliary tuples in Eq.~\eqref{eq:moment_aux_pairs}.

\begin{definition}[Feasible pairs]\label{def:polygon:feasible}
For a rational polygon $P\subseteq R:=[1,6]\times[2,21]$, use its vertices as primary inputs in $J$.
Let $\mathcal A(P)$ consist of the pairs $y$ admitting real weights with
\[
 \sum_J w_JJ=ux+vs-L,\qquad w_J\geq0,\qquad
 1\leq u\leq y_1,\qquad 1\leq v\leq y_2.
\]
\end{definition}

\begin{definition}[Cyclic polygon]\label{def:cyclic_polygon}
Set $P_0:=R$ and $r:=0.99999975$. With $\mathcal A$ from Definition~\ref{def:polygon:feasible},
stop if $q_\star P_n\subseteq\mathcal A(P_n)$ and let $(a_i,b_i)_{i=1}^m$ be the vertices of $P_\star:=P_n$.
Otherwise set $P_{n+1}:=P_n\cap r^{-1}\mathcal A(P_n)$. An empty intersection means failure.
\end{definition}

The polygon iteration preserves inclusion of feasible polygons.

\begin{lemma}[Monotonicity]\label{lem:polygon:monotone}
For rational polygons $S\subseteq P\subseteq R$, we have $\mathcal A(S)\subseteq\mathcal A(P)$.
\end{lemma}
\begin{proof}
Express each vertex of $S$ as a rational convex combination of vertices of $P$.
With all other choices fixed, the affected row has the form $F+aX+bY$ by Lemma~\ref{lem:row_combination}.
The same convex combination reproduces this row. Substitution into Definition~\ref{def:polygon:feasible} gives the inclusion.
\end{proof}

\begin{lemma}[Termination of the polygon construction]\label{lem:cyclic_coefficients}
Suppose a nonempty rational polygon $S\subseteq R$ satisfies
$rS\subseteq\mathcal A(S)$. Then the construction terminates with $S\subseteq P_\star$.
\end{lemma}
\begin{proof}
By Definition~\ref{def:polygon:feasible} and linear projection, $\mathcal A(P)$ is an upward closed rational polyhedron.
If $S\subseteq P_n$, then $rS\subseteq\mathcal A(S)\subseteq\mathcal A(P_n)$ by the hypothesis and Lemma~\ref{lem:polygon:monotone}.
Definition~\ref{def:cyclic_polygon} thus gives $S\subseteq P_n$ at every stage by induction from $P_0=R$.

If the test fails at $P_n$, convexity gives a vertex $p$ with
$q_\star p\notin\mathcal A(P_n)$. For $z\in P_{n+1}$ we have
$rz\in\mathcal A(P_n)$, so $rz_j>q_\star p_j$ for some $j$.
Since $p_j\geq1$, we have $\|z-p\|_\infty>q_\star/r-1>0$.
The polygons are nested, so all the chosen vertices are pairwise
separated by this fixed distance in the bounded rectangle $R$.
There can be only finitely many of them.
\end{proof}

We next verify the hypothesis of Lemma~\ref{lem:cyclic_coefficients}
together with the auxiliary and diagonal comparisons.

\begin{definition}[Comparison targets]\label{def:polygon:targets}
Take the $m$ pairs of Definition~\ref{def:cyclic_polygon} followed by the $\ell:=6$ tuples
$(a_i,b_i,g_i,h_i,j_i)$ in Eq.~\eqref{eq:moment_aux_pairs}, in order.
Set $L_i:=L$ for $0\leq i\leq m$ and $L_i:=L-g_i\Gamma-h_i\Omega-j_i\Xi$ for $m<i\leq m+\ell$.
Index the diagonal diagram by $0$ and the cyclic diagrams by $i>0$.
\end{definition}

\begin{definition}[Comparison rows]\label{def:polygon:rows}
For each $i$ in Definition~\ref{def:polygon:targets}, let $J_{ij}$ range over the rows of Lemma~\ref{lem:finite_records} with primary inputs $1,\ldots,m$.
For $i>m$ omit the rows of Lemmas~\ref{lem:row:auxquot} and~\ref{lem:observed_omega}.
\end{definition}

\begin{definition}[Finite identities]\label{def:polygon:identities}
For the rows of Definition~\ref{def:polygon:rows}, the finite identities with $w_{ij}\in\mathbb Q_{\geq0}$ are
\begin{align}
 \gamma d(P)-L&=\sum_j w_{0j}J_{0j},\label{eq:outer}\\
 u_i x+v_i s-L_i&=\sum_j w_{ij}J_{ij}
 \qquad(1\leq i\leq m+\ell).\label{eq:inner}
\end{align}
\end{definition}

\begin{definition}[Rational grid]\label{def:arithmetic:grid}
Put $h:=10^{-7}$, $t_i:=39.862877(0.980518723)^{i-1}$ and $\delta_i:=(t_i-7.29/t_i)/2$ for $1\leq i\leq185$.
Let $G$ consist of the points $p\in R\cap(h\mathbb Z)^2$ with $|p_2-p_1-\delta_i|\leq2h$ for some $i$.
\end{definition}

\begin{definition}[Grid comparisons]\label{def:arithmetic:bounds}
For nonempty $E\subseteq G$, use $E$ in place of the primary pairs in Definition~\ref{def:polygon:identities}.
Require $1\leq u_i,v_i$ and $\max\{u_i/a_i,v_i/b_i\}<0.999999721$ for primary pairs,
$0<\min\{u_i,v_i\}$ and $\max\{u_i/a_i,v_i/b_i\}<0.999958$ for auxiliary tuples, and $0<\gamma<3.894952606$.
\end{definition}

\subsection{Verification of the finite identities}
\label{sec:verification}

\begin{definition}[Binary coordinates]\label{def:normalize:basis}
Number positions from zero. For $\mathcal U$, reserve position zero for $C$, then delete it and shift down by one on projection.
Encode $v$ by $\sum_{j\geq0}2^jv_j$. Reduce bases over $\mathbb{F}_2$ in decreasing pivot order, clearing each pivot in every other row.
\end{definition}

\begin{definition}[Comparison tuples]\label{def:verify:tuples}
Use the ordinary tuples of Definitions~\ref{def:matrix_substitution} and~\ref{def:binary:allowed},
the flags of Definitions~\ref{def:ordinary_flag_sets}--\ref{def:flags:more}
and the retained tuples of Definitions~\ref{def:retained_families}--\ref{def:retained:extra}.
In $(K,u,v)$ set $I:=K+\langle u\rangle$ and $T:=I+\langle v\rangle$.
\end{definition}

\begin{lemma}[Diamonds]\label{lem:verify:diamond}
If $K$ has codimension one in both $P,Q$ and $\dim(P+Q)=\dim K+2$, then $P\cap Q=K$.
\end{lemma}
\begin{proof}
The dimension formula gives $\dim(P\cap Q)=\dim K$.
Since $K\subseteq P\cap Q$, equality follows.
For $\mathrm E,\mathrm U$ in Definition~\ref{def:verify:tuples} take $P:=K+\langle u\rangle$, $Q:=K+\langle v\rangle$.
Check these dimensions and $P+Q=T$ before using Lemma~\ref{lem:basic_rows} for $\mathcal E,\mathcal U$, respectively.
\end{proof}

\begin{lemma}[Quotient spaces]\label{lem:verify:quotient}
Let $K\subset I\subset T$ have both steps of codimension one.
For $y\in I\setminus K$ and $z\in T\setminus I$, the other intermediate spaces are $K+\langle z\rangle$ and $K+\langle z+y\rangle$.
\end{lemma}
\begin{proof}
The three nonzero classes of $T/K$ are represented by $y,z,y+z$.
Each generates a distinct line, which proves the assertion.
Use the two spaces in the stated order with $p=z$ when required and check the selected flag.
For $\mathrm Q,\mathrm{QU}$ use the two cases of Lemma~\ref{lem:quotient_rows}.
In the second case check the retained position of Definition~\ref{def:retained:quotient}
and project $(I,z)$ off this position.
\end{proof}

\begin{lemma}[Observed diamonds]\label{lem:verify:observed}
In Lemma~\ref{lem:verify:diamond}, take $p\in P\setminus K$, $q\in Q\setminus K$ and $y\notin T:=P+Q$.
Then $K+\langle p+q\rangle$ is the third intermediate space for the observed quotient.
\end{lemma}
\begin{proof}
The classes of $p,q$ are independent in $T/K$, so their sum spans its remaining line by Lemma~\ref{lem:verify:quotient}.
For $(K,u,v,y)$ in Definition~\ref{def:verify:tuples} take the same $P,Q$ as for $\mathrm E$.
Check $y\notin T$ before applying Lemma~\ref{lem:projected} for $\mathrm P$.
For $\mathrm O$ retain all four choices in Lemma~\ref{lem:observed} and average the two chosen component bounds.
For $\mathrm{O3},\mathrm{O5}$ check the same projected quotient and use the respective cases of Lemma~\ref{lem:observed_omega}.
In the first, use six bits in flag order, first for $\alpha$ and then for $\sigma$ at each flag, to select the expressions in Eq.~\eqref{eq:flag_bound}.
In the second, use the prescribed choices on all five flags.
\end{proof}

\begin{lemma}[Flag tests]\label{lem:verify:flags}
For flags $(W,v),(W',v')$ with $W\subseteq W'$ and $v-v'\in W'$, the second conditions the first further up to translation.
\end{lemma}
\begin{proof}
The larger tuple determines the smaller tuple and the output difference $Z_{v-v'}$.
Check that each output lies outside its own conditioning space.
For $\mathrm C$, apply Lemma~\ref{lem:row:conditioning} from $(K,v)$ to $(K+\langle u\rangle,v)$.
For $\mathrm A$, check that the two flags in Definition~\ref{def:flags:add} have disjoint supports.
Lemma~\ref{lem:row:addition} then compares their sum with the first flag.
For $\mathrm S$ use Lemma~\ref{lem:row:sum} on $(0,y)$ for the given output $y$.
Use each penalty separately. For $\mathrm C$ the two rows average to $\mathrm E$ by Lemma~\ref{lem:tree:average}.
\end{proof}

\begin{lemma}[Diagonal replicas]\label{lem:verify:costs}
Under $\mathsf D_\tau^{\rm ens}(B_\star)$ every $\mathrm B$ row on matching disjoint replicas is nonnegative.
\end{lemma}
\begin{proof}
For $\mathrm B$ take $f$ from Definition~\ref{def:flags:single} and its copy $f'$ on fresh positions.
Check that their reduced flags match. Lemma~\ref{lem:inverse_rows} gives $Q(f,f')\geq0$.
\end{proof}

\begin{lemma}[Mixture replicas]\label{lem:verify:mix}
Under $\mathsf D_\tau^{\rm ens}(B_\star)$ the $\mathrm M$ row on fresh replicas is nonnegative for either order of the flags.
\end{lemma}
\begin{proof}
For $\mathrm M$ use $(f,g)$ from Definition~\ref{def:flags:mix} and the specified probability on $f$.
Take the second flag of each cost on fresh positions.
The three prescribed terms of Eq.~\eqref{eq:mixture} give the nonnegative row of Lemma~\ref{lem:row:mixture}.
Exchanging the flags replaces $p$ by $1-p$, so one order suffices.
Lemmas~\ref{lem:grid:moments} and~\ref{lem:grid:halving} treat the full grid.
\end{proof}

\begin{lemma}[Retained flags]\label{lem:verify:retained}
For the retained triples in Definition~\ref{def:verify:tuples}, the quotient and conditioning rows are independent of the chosen lift after orientation averaging.
\end{lemma}
\begin{proof}
The change of lift in Definition~\ref{def:retained_families} permutes the orientations.
Use Definition~\ref{def:retained:small} on at most six copies for $\mathrm U,\mathrm R,\mathrm{R1}$.
For $\mathrm D$ take $\mathcal U(K)$ minus $\mathcal E$ of its projection by Lemma~\ref{lem:lift:bound}.
For $\mathrm R,\mathrm{R1}$ keep the retained bit in all spaces.
Check both codimensions as in Lemma~\ref{lem:verify:quotient} and require $v\in T\setminus I$.
Use Lemma~\ref{lem:oriented:quotient} for $\mathrm R$ and both inequalities of Lemma~\ref{lem:oriented:conditioning} from $K$ to $I$ with output $v$ for $\mathrm{R1}$.
Averaging over the permuted orientations leaves each row unchanged.
\end{proof}

\begin{lemma}[Finite row families]\label{lem:finite_records}
For any finite set of rational primary pairs, the admissible tuples of Definition~\ref{def:verify:tuples} yield a finite family of rational rows in each diagram.
\end{lemma}
\begin{proof}
Generate $\mathcal F(n,r)$ by splitting at the final operation in increasing order of size.
Enumerate the spaces by Lemma~\ref{lem:tree:enumerate}, omitting zero columns by Lemma~\ref{lem:tree:zero}.
Iterate the substitutions of Lemmas~\ref{lem:tree:columns} and~\ref{lem:tree:dual} and apply Lemmas~\ref{lem:tree_reduction} and~\ref{lem:tree:conditioning}.
Discard every tuple that fails a required test. Require $v\notin W$ for each flag $(W,v)$.
For the entropy and observation rows use Lemmas~\ref{lem:verify:diamond} and~\ref{lem:verify:observed}.
Use Lemmas~\ref{lem:verify:flags} and~\ref{lem:verify:retained} for ordinary and retained flags.
For the two costs use Lemmas~\ref{lem:verify:costs} and~\ref{lem:verify:mix}.
For $\mathrm G$ use an ordinary quotient from Lemma~\ref{lem:verify:quotient} with all six tuples of Eq.~\eqref{eq:moment_aux_pairs} in Lemma~\ref{lem:row:auxquot}.
Use every primary pair for $\mathrm Q,\mathrm{QU},\mathrm O,\mathrm R$.
Reserve $\mathrm Z$ for Lemma~\ref{lem:cover_records}.

Use the designated penalty for individual conditioning and addition rows.
For the other inverse and cyclic costs take $R=(R^\alpha+R^\sigma)/2$.
Omit retained coordinates and the rows $x,s$ in the diagonal diagram.
All choices are finite by the bounds in Section~\ref{sec:catalogue}, and each formal coefficient is rational.
\end{proof}

\begin{definition}[Rows with common inputs]\label{def:common:input}
Fix the spaces and flags of a comparison and a nonempty finite family of rational pairs $(a_j,b_j)_{j\in J}$.
The rows are $F+a_j X+b_j Y+\sum_{i=1}^h e_i U_i$ for $j\in J$ and $e\in\{0,1\}^h$.
\end{definition}

\begin{lemma}[Row cone]\label{lem:row_combination}
The rational cone of the rows in Definition~\ref{def:common:input} consists of $wF+AX+BY+\sum_i t_iU_i$ with
$0\leq t_i\leq w$, $w\geq0$ and $(A,B)\in w\operatorname{conv}\{(a_j,b_j):j\in J\}$ over $\mathbb Q$.
\end{lemma}
\begin{proof}
Summing the coefficients gives the stated constraints.
If $w=0$ all coefficients vanish. Otherwise express $(A/w,B/w)$
as a convex combination of at most three affinely independent pairs.
Eliminating affine dependences gives such a representation, and
linear independence of the augmented vectors $(1,a_j,b_j)$ gives
rational weights. Draw $j$ with these weights and independently take
the bits with means $t_i/w$. Multiplying the expected row by $w$
proves the converse.

This applies to $\mathrm Q,\mathrm{QU},\mathrm R,\mathrm O$ and to
$\mathrm{F3},\mathrm{L4},\mathrm{L7}$ in Lemma~\ref{lem:cover_records}.
Each $U_i$ is the change from the first to the second bound in the
corresponding term. For $\mathrm{O3}$ omit $X,Y$ and use the six
independent choices in Eq.~\eqref{eq:flag_bound}. The same weights
work in both expansions of the local rows in Lemma~\ref{lem:cover_identity}
since both expansions are linear.
\end{proof}

\begin{definition}[Grid moments]\label{def:grid:moments}
For an integer $d\geq0$ set $\mathcal M_d:=\{\sum_{j=0}^d w_j(1,j,j^2):w_j\in\mathbb Q_{\geq0}\}$.
\end{definition}

\begin{lemma}[Mixture weights]\label{lem:grid:moments}
At $p=j/14400$, the moments in Definition~\ref{def:grid:moments} determine the sum in Eq.~\eqref{eq:mixture}.

\end{lemma}
\begin{proof}
For $d=14400$ a vector $(a,b,c)\in\mathcal M_d$ gives the coefficients
\[
 \frac{c}{d^2},\qquad \frac{2b}{d}-\frac{2c}{d^2},\qquad
 a-\frac{2b}{d}+\frac{c}{d^2}
\]
of the three costs in Eq.~\eqref{eq:mixture} after summing with weights $w_j$.
The two endpoints give single-flag rows of type $\mathrm B$.

\end{proof}

\begin{lemma}[Halving the grid]\label{lem:grid:halving}
Fourteen halvings reduce membership in $\mathcal M_{14400}$ of Definition~\ref{def:grid:moments} to rational linear constraints.
\end{lemma}
\begin{proof}
For $d>0$ we have
\[
 (a,b,c)\in\mathcal M_d
 \quad\Longleftrightarrow\quad
 \exists t\in\mathbb Q,\quad t\leq b\leq da-t,\quad
 (a,t,c+d(t-b))\in\mathcal M_{\lfloor d/2\rfloor}.
\]
Indeed, replacing $j$ by $k:=\min\{j,d-j\}$ preserves $j(d-j)$
and gives the stated conditions with $t:=\sum_j w_j k$.
Conversely, split each weight at $k$ between $k$ and $d-k$
in the same proportions. The first moment ranges from $t$ to $da-t$,
so rational proportions give the required $b$. Preservation of
$j(d-j)$ then gives the required $c$. Since
$\mathcal M_0=\{(a,0,0):a\in\mathbb Q_{\geq0}\}$, fourteen reductions
suffice.
\end{proof}

\begin{lemma}[Entropy components]\label{lem:normalize:entropy}
For a reduced basis in Definition~\ref{def:normalize:basis}, join rows with intersecting supports.
Then $\mathcal E$ is the sum over the nonsingleton input components.
\end{lemma}
\begin{proof}
Elimination preserves the row space. Distinct components use disjoint inputs.
Lemma~\ref{lem:row:additive} gives additivity on these supports, and
Lemma~\ref{lem:row:zero} gives zero for a single input.
\end{proof}

\begin{lemma}[Output reduction]\label{lem:normalize:flag}
For $R^\alpha$ or $R^\sigma$, reduce the output by the conditioning basis.
Only the components of Lemma~\ref{lem:normalize:entropy} meeting this output need be retained.
\end{lemma}
\begin{proof}
Output reduction adds a known translate.
The other components are independent of the reduced flag, so Lemma~\ref{lem:coordinates} allows their removal.
This holds also for independent draws from matching families.
After permuting the occupied positions reduce the new basis and output again.
The flag $(0,e_j)$ contributes zero by Lemma~\ref{lem:row:singleton}.
Compute $h_f$ by the entropy difference in Definition~\ref{def:row:flag}.
\end{proof}

\begin{lemma}[Retained penalties]\label{lem:normalize:retained}
Let $P$ delete the retained bit.
For $\widetilde R(W,v)$ the projected flag and the membership of $e_0$ in $W$ and $W+\langle v\rangle$ determine the coordinate.
\end{lemma}
\begin{proof}
If $e_0\in W$, conditioning reveals $C$, so every shift by $C$ is known.
This gives the ordinary flag on the projected rows.
If only $W+\langle v\rangle$ reveals $C$, the output differs from $C$ by a known translate.
Use output $e_0$ and the full space $P(W)$.
Otherwise use $(P(W),P(v))$ with the output reduced.
In the last two cases two lifts differ by a linear functional on the projected conditioning space or on the projected top, respectively.
Extend this functional to the copy space as in Lemma~\ref{lem:lift}. The resulting change permutes the orientations, preserving each averaged penalty.
Keep the two families distinct and retain all projected components.
Apply this rule to each penalty before averaging with weights $1-\rho,\rho$.
\end{proof}

\begin{lemma}[Permutation classes]\label{lem:normalize}
Within each reduced family, spaces and flags admit a complete permutation invariant, also when the permutations must preserve two specified parts.
\end{lemma}
\begin{proof}
For $\mathcal E,R^\alpha,R^\sigma$ and $\widetilde R$ use Lemmas~\ref{lem:normalize:entropy},~\ref{lem:normalize:flag} and~\ref{lem:normalize:retained}.
For $\mathcal U$, if $e_0$ belongs to the row space use Lemma~\ref{lem:lift:retained}.
Otherwise keep the projection as one coordinate by Lemma~\ref{lem:lift}, using zero for the empty space and Lemma~\ref{lem:lift:singleton} for a singleton.
This requires no additivity for unconditional coordinates.

For each remaining space or flag identify the occupied positions up to
permutation, keeping the coordinate families distinct. For a space take
$v=0$. Let $k$ be the number of occupied positions, $r=\dim W$ and
$f=\mathbf 1_{\{v\ne0\}}$ after reduction. Use the first of the following
pairs $(V,\lambda)$ if $r+f<k-r$ or if equality holds and $f=0$.
Otherwise use the second pair.
\[
 (W+\langle v\rangle,\lambda),\quad
 \lambda|_W=0,\quad\lambda(v)=f,\qquad
 (W^\perp,x\mapsto x\cdot v).
\]
Let $A$ have as rows a basis of $V$ and let $c$ be the column of
values of the functional on those rows. Index the coordinate by
\[
  (k,r,f),\qquad
  \min_B (B^{-1}c,\operatorname{sort}(B^{-1}A)),
\]
where $B$ runs over the ordered bases selected from the distinct
columns of $A$. Sort the columns with multiplicity and take the
lexicographic minimum, allowing the empty basis in dimension zero.
For permutations preserving two parts, record both part sizes and
sort within each part.

Changing the row basis by $S$ replaces $(A,c,B)$ by $(SA,Sc,SB)$,
so the pair being minimized is unchanged. A permitted permutation
only reorders the columns. Conversely, equal minima give a bijection
of columns preserving the row space and its functional.
In the first representation the kernel recovers $W$ and, for $f=1$,
the other coset is $v+W$. In the second, taking the orthogonal
complement recovers $W$, and two outputs induce the same functional
exactly when their difference belongs to $W$. Thus the indices
identify precisely the required permutation classes.
\end{proof}

\begin{lemma}[Auxiliary targets]\label{lem:verify:aux}
For $i>m$, replacing $-L$ in each cost by $-L_i-g_i\Gamma-h_i\Omega-j_i\Xi$ preserves its value and gives coefficient $-1$ at $L_i$.
\end{lemma}
\begin{proof}
Exclude the auxiliary quotient and observed auxiliary rows as in Definition~\ref{def:polygon:rows}.
By Definition~\ref{def:polygon:targets}, $L=L_i+g_i\Gamma+h_i\Omega+j_i\Xi$.
Use Lemmas~\ref{lem:oriented},~\ref{lem:oriented:omega} and~\ref{lem:oriented:xi} to express the last three quantities in retained coordinates.
None contains $L_i$, so each cost has coefficient $-1$ there and all other rows have coefficient zero.
\end{proof}

\begin{definition}[Row coefficients]\label{def:verify:coeff}
For identity $i$ in Definition~\ref{def:polygon:identities} let $w_j\geq0$ be rational and set $F_z:=\sum_j w_j[J_{ij}]_z$, where $[J]_z$ is the coefficient at $z$.
The target coordinates are $d$ for $i=0$ and $x,s$ otherwise.
\end{definition}

\begin{lemma}[Positive coefficients]\label{lem:verify:positive}
In Definition~\ref{def:verify:coeff}, feasibility with positive targets and rational upper bounds reduces to a linear system with one positive slack.
\end{lemma}
\begin{proof}
Expand the rows by Lemmas~\ref{lem:finite_records} and~\ref{lem:normalize}, using Lemma~\ref{lem:verify:aux} for $i>m$.
Set $F_{L_i}=-1$ and $F_z=0$ outside $L_i$ and the targets.
For instance, for Eqs.~\eqref{eq:outer} and~\eqref{eq:inner} one may impose, with $0\leq\zeta\leq1$,
\[
 \begin{array}{ll}
 i=0:&\zeta\leq F_d\leq 3.894952606,\\
 i>0:&\zeta\leq F_x\leq q_\star a_i,\qquad \zeta\leq F_s\leq q_\star b_i.
 \end{array}
\]
A solution with $\zeta>0$ gives the required positivity.
Conversely, take the minimum of one and the positive target coefficients.
The displayed diagonal bound implies $F_d\leq c_\star$ by Eq.~\eqref{eq:constants}. For Definition~\ref{def:arithmetic:bounds} replace $q_\star$ by $0.999958$ for the six auxiliary targets.
For the normalized primary targets in the grid test impose $F_x,F_s\geq1$ and the stated grid bounds.
A strict upper bound can likewise be imposed by subtracting $\zeta$ from it.
\end{proof}

\begin{lemma}[Independent columns]\label{lem:verify:support}
Let $Az=b$, $z\geq0$ be a feasible rational system. For any linear objective bounded above, some feasible point on independent columns attains the maximum.
\end{lemma}
\begin{proof}
Given a feasible point with dependent support, choose a nonzero kernel vector supported on its positive entries.
Choose the sign so that the objective does not decrease.
If the objective increases, boundedness forces a negative entry in the direction.
If it is constant, choose the sign to obtain a negative entry.
Move until the first positive entry vanishes.
Iteration gives independent support without decreasing the objective.
Each independent column set yields at most one solution supported there, and that solution is rational.
The best of these finitely many points therefore attains the maximum.
\end{proof}

\begin{lemma}[Zero extension]\label{lem:verify:extend}
A feasible comparison on a subset of the rows remains feasible on adjoining rows, provided all coordinates of the original rows were included in the test.
\end{lemma}
\begin{proof}
Fix the primary inputs and set every new row weight to zero.
The old coefficients are unchanged. Since the test includes every
coordinate of the original rows, these rows vanish at each new coordinate.
In the covering comparisons of Lemma~\ref{lem:cover_identity}, use the same
weights in both expansions. Set both parts of each new signed coefficient
to zero, set $f_{UV}=0$ on new edges and set $g_W=h_W=0$ at new vertices
in Definition~\ref{def:cover:flow}. Each new balance is $0=0$, and the
old balances and the quantities $A_i$ are unchanged.

In particular, for a fixed rational polygon $P\subseteq R$, adjoining
admissible rows can only enlarge $\mathcal A(P)$ in Definition~\ref{def:polygon:feasible}.
If a nonempty rational polygon $S\subseteq R$ satisfies $rS\subseteq\mathcal A(S)$
using a subset of the rows, the same inclusion holds for the full family.
Lemma~\ref{lem:cyclic_coefficients} then gives $S\subseteq P_\star$.
\end{proof}

\begin{lemma}[Selecting a row]\label{lem:verify:price}
For a linear functional $\lambda$, its minimum on the rows of Definition~\ref{def:common:input} is attained by choosing the input pair and the bits independently.
\end{lemma}
\begin{proof}
By linearity the minimum equals
\[
 \lambda(F)+\min_{j\in J}\{a_j\lambda(X)+b_j\lambda(Y)\}
 +\sum_{i=1}^h\min\{0,\lambda(U_i)\}.
\]
Choose a minimizing index and set $e_i=1$ exactly when $\lambda(U_i)<0$.
These choices attain the displayed value.
\end{proof}

\begin{lemma}[Integer verification]\label{lem:sum}
For fixed rational input pairs, feasibility of the bounds in Lemma~\ref{lem:verify:positive} can be decided by finitely many integer combinations of the expanded rows.
\end{lemma}
\begin{proof}
Split free variables into differences of nonnegative variables and add slack variables.
Check consistency before dropping dependent equations.
Apply Lemma~\ref{lem:verify:support} with objective $\zeta$ and reject if there is no feasible support or the maximum is zero.
For each feasible support clear the denominators of the weights to obtain integers $n_{ij}\geq0$.
Starting at zero, add the original expanded rows with these multiplicities and set
\[
 A_{iz}:=\sum_j n_{ij}[J_{ij}]_z,\qquad N_i:=-A_{iL_i}.
\]
By Lemma~\ref{lem:verify:aux} and the coefficient of $-L$ in the ordinary costs, $N_i$ is the total multiplicity of the costs.
Test $N_i>0$ and cancellation outside $L_i$ and the targets.
Compare $A_{iz}/N_i$ with each target bound by cross multiplication.
Division by $N_i$ recovers the normalized identity, and clearing denominators of any feasible independent solution passes these tests.

One may select columns by the simplex method and solve again over the rationals.
Lemma~\ref{lem:verify:price} selects a row without listing all joint choices.
For instance, minimize $F_d$ in the diagonal diagram or minimize $r$ subject to $F_x\leq r a_i$ and $F_s\leq r b_i$ in the cyclic diagram.
By Lemma~\ref{lem:verify:extend}, the first successful integer check suffices.
\end{proof}

\subsection{Feasibility of the comparisons}
\label{sec:comparison_feasibility}

\begin{lemma}[Grid feasibility]\label{lem:arithmetic:grid}
The grid $G$ of Definition~\ref{def:arithmetic:grid} contains a set $E$ of $185$ points satisfying Definition~\ref{def:arithmetic:bounds}.
\end{lemma}
\begin{proof}
Allow all points of $G$ as primary inputs. For each $p\in G$ introduce $\lambda_p\geq0$ and
nonnegative weights $w_{pJ}$. With $\theta:=0.999999721$ impose
\begin{equation}\label{eq:polygon_test}
 \sum_J w_{pJ}J=u_px+v_ps-\lambda_p L,\qquad
 \lambda_p\leq u_p\leq\theta p_1\lambda_p,\qquad
 \lambda_p\leq v_p\leq\theta p_2\lambda_p.
\end{equation}
Require $\sum_p\lambda_p\geq1$. Include the six auxiliary and the
diagonal tests of Lemma~\ref{lem:verify:positive} with their original normalizations.
To use the same points for the cover in Section~\ref{sec:proofs}, impose also the fourteen formal systems described in the proof of Lemma~\ref{lem:cover_identity}.
The inverse bounds use only the primary, auxiliary and diagonal identities.
These are simultaneous constraints on formal coefficients. In every
system bound each individual weight using the primary input $z$ by
$\lambda_z$.

Take $E:=\{p:\lambda_p>0\}$. Only these points occur with positive weight as inputs.
Divide Eq.~\eqref{eq:polygon_test} by $\lambda_p$ on $E$ and check the strict bounds after normalization.
Conversely, to test a subset of $G$, assign a common value $D\geq1$
to its scales and zero elsewhere. Multiply the normalized primary
identities by $D$. Each primary row using a pair has coefficient
$-1$ at $L$, so its normalized weight is at most one. Taking $D$ at
least as large as every weight in the other systems suffices.
Thus a solution on a subset extends by zero.

One way to locate the points is to start at $R$ and take six rounds
of supporting cuts for $r^{-1}\mathcal A(P)$. Use both coordinate
directions and the normals $(s,1)$ for $21$ values of $s$ in geometric
progression from $300$ to $0.012$. Refine the lower boundary along
lines $b-a=\delta$, first on $19$ and $53$ lines and finally on $185$.
For the last refinement use $\sigma:=0.99999968$ and
\[
 \delta=2.7\sinh((1-z)\operatorname{arsinh}(19.84/2.7)
                 +z\operatorname{arsinh}(-2.88/2.7)),\qquad
 z=0,1/184,\ldots,1.
\]
For the hull $P$ of the trial points $(a,a+\delta)$ minimize $t$ on each
line subject to $(t,t+\sigma\delta)\in\mathcal A(P)$. Use Newton
steps to match the minima to $\sigma a$, then round both coordinates
to the grid. This search only proposes points. The finite test above
uses rational arithmetic and is independent of convergence.

For the exact calculation use Lemmas~\ref{lem:finite_records}
and~\ref{lem:normalize}. In the six auxiliary tests omit the rows of
Lemmas~\ref{lem:row:auxquot} and~\ref{lem:observed_omega} and substitute
$L=L_i+g_i\Gamma+h_i\Omega+j_i\Xi$. After normalization and clearing
denominators as in Lemma~\ref{lem:sum}, form
\[
 A_{iz}:=\sum_j n_{ij}[J_{ij}]_z,\qquad N_i:=-A_{iL_i},
\]
where $[J]_z$ denotes the coefficient at $z$. Index the active points
by increasing first coordinate, followed by the six auxiliary pairs,
and write $(a'_i,b'_i)$ for these pairs. The solution we obtain has $185$ active
points with decreasing second coordinates and strictly increasing
successive slopes. For every identity $N_i>0$ and all coefficients
outside $L_i$ and the targets vanish. For $u_i:=A_{ix}/N_i$,
$v_i:=A_{is}/N_i$ and $\gamma:=A_{0d}/N_0$, integer comparison gives
\[
 \begin{aligned}
 1\leq u_i,\quad 1\leq v_i,\quad
 \max\{u_i/a'_i,v_i/b'_i\}&<0.999999721 &&(1\leq i\leq185),\\
 0<\min\{u_i,v_i\},\quad
 \max\{u_i/a'_i,v_i/b'_i\}&<0.999958 &&(186\leq i\leq191),\\
 0<\gamma&<3.894952606.
 \end{aligned}
\]
After splitting the conditioning steps as in Lemma~\ref{lem:tree:conditioning},
each of these combinations uses at most $2250$ rows of positive weight before convex substitution.
The covering tests on the same points are detailed in the proof of
Lemma~\ref{lem:cover_identity}.
\end{proof}

\begin{lemma}[Containment of the grid points]\label{lem:arithmetic:contain}
For $E$ in Lemma~\ref{lem:arithmetic:grid}, the construction of Definition~\ref{def:cyclic_polygon} terminates with $\operatorname{conv}(E)\subseteq P_\star$.
\end{lemma}
\begin{proof}
Set $S:=\operatorname{conv}(E)$. Replace each input in $E$ by a rational convex combination of vertices of $S$ using Lemma~\ref{lem:row_combination}.
For each $p\in E$ the primary bounds in Definition~\ref{def:arithmetic:bounds} give $rp\in\mathcal A(S)$ since $0.999999721<r$.
Convexity gives $rS\subseteq\mathcal A(S)$, so Lemma~\ref{lem:cyclic_coefficients} applies.
\end{proof}

\begin{lemma}[Primary comparisons]\label{lem:arithmetic:primary}
For $1\leq i\leq m$, Eq.~\eqref{eq:inner} holds with $1\leq u_i\leq q_\star a_i$ and $1\leq v_i\leq q_\star b_i$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:arithmetic:contain} the stopping test holds at every vertex of $P_\star$.
Definition~\ref{def:polygon:feasible} gives the required coefficients with $L_i=L$.
The system is rational, so we may choose rational weights by Lemma~\ref{lem:verify:support} with constant objective.
\end{proof}

\begin{lemma}[Auxiliary comparisons]\label{lem:arithmetic:aux}
For $m<i\leq m+\ell$, Eq.~\eqref{eq:inner} holds with $0<u_i\leq q_\star a_i$ and $0<v_i\leq q_\star b_i$.
\end{lemma}
\begin{proof}
In each auxiliary identity of Lemma~\ref{lem:arithmetic:grid}, express every primary input as a convex combination of vertices of $P_\star$ by Lemma~\ref{lem:arithmetic:contain}.
Lemma~\ref{lem:row_combination} preserves all coefficients.
The auxiliary bounds of Definition~\ref{def:arithmetic:bounds} suffice since $0.999958<q_\star$ by Eq.~\eqref{eq:constants}.
\end{proof}

\begin{lemma}[Diagonal comparison]\label{lem:arithmetic}
Equation~\eqref{eq:outer} holds with $0<\gamma\leq c_\star\leq q_\star B_\star$.
\end{lemma}
\begin{proof}
Replace the inputs in the diagonal identity of Lemma~\ref{lem:arithmetic:grid} as in Lemma~\ref{lem:arithmetic:aux}.
This leaves $\gamma$ unchanged.
The claim follows from $0<\gamma<3.894952606<c_\star\leq q_\star B_\star$ by Definition~\ref{def:arithmetic:bounds} and Eq.~\eqref{eq:constants}.
\end{proof}

\subsection{The inverse bounds}
\label{sec:comparison}\label{sec:inverse}

\begin{lemma}[Diagonal improvement]\label{lem:step}
For $\tau$ of Definition~\ref{def:row:penalty},
$\mathsf H_\tau(B_\star,1)$ implies $\mathsf D^{\rm ens}_\tau(c_\star)$.
\end{lemma}
\begin{proof}
Fix an ensemble $P$ and take $L:=M_\tau-2T_\tau(P)$ and $d(P):=D(P,P)$.
Use Lemma~\ref{lem:arithmetic} with the pairs in Definition~\ref{def:row:simultaneous}.
The entropy and penalty coordinates reduce by
Lemmas~\ref{lem:row:identities}--\ref{lem:row:singleton} and
Lemmas~\ref{lem:row:symmetric}--\ref{lem:coordinates}.
Lemma~\ref{lem:row:diagonal} gives the coordinate $d(P)$.

The ordinary rows follow from
Lemmas~\ref{lem:row:positive}--\ref{lem:row:sum},
\ref{lem:inverse_rows},~\ref{lem:row:mixture},~\ref{lem:quotient_rows},
\ref{lem:projected} and~\ref{lem:observed}.
At each step, Lemma~\ref{lem:tilted} derives all six auxiliary estimates
from the current hypotheses. Thus Lemmas~\ref{lem:row:auxquot}
and~\ref{lem:observed_omega} give the remaining diagonal rows.
We have
\[
 L\leq\gamma d(P)\leq c_\star d(P).
\]
The first step follows from the nonnegative combination in Eq.~\eqref{eq:outer}.
The last step follows from Lemma~\ref{lem:arithmetic} and $d(P)\geq0$.
This proves $\mathsf D^{\rm ens}_\tau(c_\star)$.
\end{proof}

\begin{lemma}[Cyclic improvement]\label{lem:step:cyclic}
For $\tau$ of Definition~\ref{def:row:penalty},
$\mathsf H_\tau(B_\star,1)$ implies $\mathsf C_\tau(q_\star a_i,q_\star b_i)$ for $1\leq i\leq m$.
\end{lemma}
\begin{proof}
Fix a law $A+B+C=0$ and set $L:=M_\tau-2\tau(A\mid C)$ with
$x,s$ as in Eq.~\eqref{eq:cyclic_information}.
Use the primary comparisons of Lemma~\ref{lem:arithmetic:primary}.
The ordinary and auxiliary rows apply as in the proof of Lemma~\ref{lem:step}.
For the retained variable, Lemmas~\ref{lem:lift:symmetric}--\ref{lem:lift}
give the coordinate identities. Lemmas~\ref{lem:lift:bound},~\ref{lem:basic_rows},
\ref{lem:oriented:conditioning} and~\ref{lem:oriented:quotient} give the additional rows.
For $1\leq i\leq m$ the comparison gives
\[
 L\leq u_i x+v_i s\leq q_\star(a_ix+b_is).
\]
The first step follows from the nonnegative combination in Eq.~\eqref{eq:inner} with $L_i=L$.
The last step follows from Lemma~\ref{lem:arithmetic:primary} and $x,s\geq0$.
This proves $\mathsf C_\tau(q_\star a_i,q_\star b_i)$.
\end{proof}

\begin{lemma}[Scaling]\label{lem:inverse:scale}
For $\tau$ of Definition~\ref{def:row:penalty}, the least $\lambda\geq1$
satisfying $\mathsf H_{\tau/\lambda}(B_\star,1)$ is $1$.
\end{lemma}
\begin{proof}
Consider the ensemble bound of Definition~\ref{def:row:ensemble} and the cyclic bound
in Eq.~\eqref{eq:ensemble_cyclic}.
We may apply either assertion at each value of an additional
conditioning variable and then average. The minimum $M_\tau$ is
the same at every conditioning value.

For $\lambda\geq1$ set $\tau_\lambda:=\tau/\lambda$.
By Definition~\ref{def:row:simultaneous}, the condition on $\lambda$ is
\begin{equation}\label{eq:scaled_hypotheses}
 \mathsf D^{\rm ens}_{\tau_\lambda}(B_\star)
 \quad\text{and}\quad
 \mathsf C_{\tau_\lambda}(a_i,b_i)\quad(1\leq i\leq m).
\end{equation}
Lemma~\ref{lem:row:admissible} allows us to apply
Lemmas~\ref{lem:ensemble_initial} and~\ref{lem:row:initial_cyclic} to $\tau$.
Dividing their inequalities by $8$ gives Eq.~\eqref{eq:scaled_hypotheses}
at $\lambda=8$, since the minimum and the penalty terms scale by
$1/8$ and $B_\star,a_i,b_i\geq1$ by Eq.~\eqref{eq:constants} and Definition~\ref{def:cyclic_polygon}.

To iterate the comparison, we need the same coefficient
of $\sigma$ after scaling.
We have
\[
 \tau_\lambda=\tfrac12(\alpha_\lambda+\sigma),\qquad
 \alpha_\lambda:=\frac{\alpha}{\lambda}-(1-1/\lambda)\sigma.
\]
Since $\lambda\geq1$, the absolute values of the coefficients in
$\alpha_\lambda$ sum to one.
Thus, by Lemma~\ref{lem:row:sigma}, $\alpha_\lambda$ satisfies Eq.~\eqref{eq:core_two_sided}
and is translation invariant.
Lemma~\ref{lem:penalty_core} gives two-sided admissibility.

Suppose Eq.~\eqref{eq:scaled_hypotheses} holds.
Lemmas~\ref{lem:step} and~\ref{lem:step:cyclic}, applied to
$\alpha_\lambda$ and the same $\sigma$, give
$\mathsf D^{\rm ens}_{\tau_\lambda}(c_\star)$ and
$\mathsf C_{\tau_\lambda}(q_\star a_i,q_\star b_i)$ for every $i$.
Set $\lambda':=\max\{1,q_\star\lambda\}$.
We have
\[
 \frac{\lambda}{\lambda'}c_\star\leq
 \frac{\lambda}{\lambda'}q_\star B_\star\leq B_\star,\qquad
 \frac{\lambda}{\lambda'}q_\star\leq1,
\]
where the first step uses Lemma~\ref{lem:arithmetic} and the remaining
inequalities use $\lambda'\geq q_\star\lambda$.
Multiplying the improved inequalities by $\lambda/\lambda'$ gives
Eq.~\eqref{eq:scaled_hypotheses} at $\lambda'$.
After $j$ steps the scale is $\max\{1,8q_\star^j\}$.
Since $0<q_\star<1$, finitely many steps give $\lambda=1$.
This is the least allowed scale.
\end{proof}

\begin{lemma}[Cyclic inverse bound]\label{lem:inverse:cyclic}
For $\tau$ of Definition~\ref{def:row:penalty}, $\mathsf C_\tau(a_i,b_i)$
holds at each vertex of Definition~\ref{def:cyclic_polygon}.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:inverse:scale} gives $\mathsf H_\tau(B_\star,1)$.
By Definition~\ref{def:row:simultaneous}, this includes
$\mathsf C_\tau(a_i,b_i)$ for $1\leq i\leq m$.
\end{proof}

\begin{lemma}[Ensemble inverse bound]\label{lem:inverse}
For $\tau$ of Definition~\ref{def:row:penalty} and any finite ensemble $\mathcal F$,
\begin{equation}\label{eq:finite_ensemble_inverse}
 M_\tau\leq2T_\tau(\mathcal F)+c_\star D(\mathcal F,\mathcal F).
\end{equation}
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:inverse:scale} we have $\mathsf H_\tau(B_\star,1)$.
One further application of Lemma~\ref{lem:step} gives
$\mathsf D^{\rm ens}_\tau(c_\star)$, which is Eq.~\eqref{eq:finite_ensemble_inverse}
by Definition~\ref{def:row:ensemble}.
\end{proof}

\section{Entropy Estimates for Uniform Sets}
\label{sec:uniform_estimates}

We apply the inverse bounds to the uniform law on a set with small doubling.
Resampling controls the information lost when one input is deleted.
We then estimate the loss under a random observation and condition on three classes of quadruples.

\subsection{The uniform law and the observation cost}
\label{sec:observation_cost}

\begin{definition}[Uniform set]\label{def:uniform:set}
Let $A\subseteq G=\mathbb{F}_2^n$ be nonempty with $|A+A|\leq K|A|$ and $K>1$.
Set
\[
 M:=|A|,\qquad s:=\log M,\qquad k:=\log K,\qquad
 N:=2^{\lfloor s\rfloor},\qquad \eta:=\log 3.
\]
\end{definition}

\begin{definition}[Random observation]\label{def:uniform:map}
For $N$ in Definition~\ref{def:uniform:set}, choose $\phi:G\to\{1,\ldots,N\}$ with independent uniform values, independently of all inputs.
For a law $P$, let $\phi P$ be the image law at fixed $\phi$.
Set $F(P):=\E_\phi[\mathrm{H}[\phi P]]$ and $e:=s-F(\mathrm{U}_A)$.
\end{definition}

\begin{definition}[Penalty for a uniform set]\label{def:uniform:penalty}
For $\alpha:=\tau_A$ from Definition~\ref{def:kl_covering} and $F$ from Definition~\ref{def:uniform:map}, put
\[
 2\sigma(P):=\mathrm{H}[P]-2F(P)+s,\qquad \tau:=\tfrac12(\alpha+\sigma).
\]
\end{definition}

\begin{definition}[Entropy increments]\label{def:uniform:increments}
For $\tau$ in Definition~\ref{def:uniform:penalty} and $M_\tau$ in Definition~\ref{def:subgroup_minimum}, set
\[
 L:=M_\tau-2\tau(\mathrm{U}_A),\qquad d:=\mathrm{H}[\mathrm{U}_A*\mathrm{U}_A]-s,\qquad \Delta:=k-d.
\]
\end{definition}

\begin{lemma}[Penalty of the uniform law]\label{lem:uniform:penalty}
In Definition~\ref{def:uniform:increments}, $L=M_\tau-e$.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:kl:uniform} gives $\alpha(\mathrm{U}_A)=0$.
Since $\mathrm{H}[\mathrm{U}_A]=s$, Definitions~\ref{def:uniform:map} and~\ref{def:uniform:penalty} give
$\sigma(\mathrm{U}_A)=s-F(\mathrm{U}_A)=e$.
Thus $2\tau(\mathrm{U}_A)=e$.
\end{proof}

\begin{lemma}[Entropy of a sum]\label{lem:uniform:sum}
In Definition~\ref{def:uniform:increments}, $0\leq d\leq k$.
\end{lemma}
\begin{proof}
For independent $X,Y$ with law $\mathrm{U}_A$, conditioning on $Y$ gives $\mathrm{H}[X+Y]\geq s$.
The support bound gives $\mathrm{H}[X+Y]\leq\log|A+A|\leq s+k$ by Definition~\ref{def:uniform:set}.
\end{proof}

\begin{lemma}[Dyadic ratio]\label{lem:dyadic:ratio}
For $M,N$ in Definition~\ref{def:uniform:set} and $\xi:=2-M/N$, $N/M\leq(1+\xi)/2$.
\end{lemma}
\begin{proof}
Since $1\leq M/N<2$, we have $0<\xi\leq1$ and $M/N=\xi\cdot1+(1-\xi)\cdot2$.
Convexity of $1/t$ yields $N/M\leq\xi+(1-\xi)/2=(1+\xi)/2$.
\end{proof}

\begin{lemma}[Dyadic entropy]\label{lem:dyadic:entropy}
For $s,M,N$ in Definition~\ref{def:uniform:set} and $\xi:=2-M/N$, $s-\log N\geq1-\xi$.
\end{lemma}
\begin{proof}
Since $1\leq M/N<2$, concavity of $\log t$ between $1$ and $2$ gives $s-\log N=\log(M/N)\geq M/N-1=1-\xi$.
\end{proof}

\begin{lemma}[Observation cost]\label{lem:dyadic_loss}
For $e,M,N$ in Definition~\ref{def:uniform:map} and $\xi:=2-M/N$, $e<1.412-0.4\xi$.
\end{lemma}
\begin{proof}
At each function the entropy loss at $\mathrm{U}_A$ is the mean logarithm of the size of the fibre at a uniform point.
Set $f(j):=j\log j$ for $j>0$ and $f(0):=0$.
Summing by fibres gives
\[
 e=(N/M)\E f(Z),\qquad Z\sim\operatorname{Bin}(M,1/N).
\]
Replace each of the $M$ independent Bernoulli variables by an independent Poisson variable with the same mean.
At every step the expectation of $f$ cannot decrease.
Indeed, if the other summands total $b$, convexity gives $f(b+j)\geq f(b)+j(f(b+1)-f(b))$ for integers $j\geq0$, with equality for $j=0,1$.

For $Y_t$ Poisson of mean $t>0$ let $g(t):=\E\log(1+Y_t)$.
Shifting the index in the series gives $\E f(Y_t)=t g(t)$, so $e\leq g(M/N)$.
We have
\[
 g'(t)=\E\log(1+1/(1+Y_t))\geq \log(1+1/(1+t))>0.4\qquad(1\leq t\leq2),
\]
where the equality follows by differentiating the absolutely convergent exponential series, the first inequality uses convexity of $\log(1+1/(1+y))$ for $y\geq0$, and the last uses $(4/3)^5>4$.
It remains to prove $g(2)<1.412$.

Set
\[
 (\ell_0,\ldots,\ell_9):=(0,1000,1585,2000,2322,2585,2808,3000,3170,3322).
\]
For $0\leq j\leq9$, direct integer comparison gives $(1+j)^{1000}\leq2^{\ell_j}$.
For $j\geq10$, use $\log(1+j)\leq j$ and note that the successive ratios of $2^j/(j-1)!$ are at most $1/5$.
We have
\[
 g(2)=\E\log(1+Y_2)
 \leq \frac{\displaystyle\sum_{j=0}^9\frac{2^j\ell_j}{1000j!}+\frac{5\cdot2^{10}}{4\cdot9!}}
 {\displaystyle\sum_{j=0}^{11}\frac{2^j}{j!}}
 <\frac{1412}{1000},
\]
where the second step uses the geometric series bound in the numerator and truncates the series for $\exp(2)$ in the denominator.
The last comparison follows by clearing denominators.
Integrating the derivative bound gives $e\leq g(2-\xi)\leq g(2)-0.4\xi<1.412-0.4\xi$.
\end{proof}

\subsection{Resampling at fixed differences}
\label{sec:resampling}

\begin{definition}[Entropy of the differences]\label{def:resample:profile}
Take independent $X_1,X_2,\ldots$ of law $P$ on $G$ and set $s_P:=\mathrm{H}[P]$.
For $m\geq1$ put $W_m:=(X_1+X_i)_{2\leq i\leq m}$ and
$R_m:=\mathrm{H}[W_m]-(m-1)s_P$, so $R_1=0$.
For $m\geq2$ put $u_m:=R_m-R_{m-1}$.
\end{definition}

\begin{definition}[Common shift]\label{def:resample:shift}
For $m\geq2$ in Definition~\ref{def:resample:profile}, set $X:=(X_1,\ldots,X_m)$.
Given $W_m$, let $Y$ be an independent copy of $X$ under its conditional law.
Put $V:=X_1+Y_1$ and $I_m:=\mathrm{I}[V:X]$.
Take $\tau$ as in Lemma~\ref{lem:row:admissible} with $\rho=1/2$ and
$(a,b)$ any vertex in Definition~\ref{def:cyclic_polygon}.
\end{definition}

\begin{lemma}[Entropy of the shift]\label{lem:resample:entropy}
In Definition~\ref{def:resample:shift}, $\mathrm{H}[V\mid X]=s_P-R_m$.
\end{lemma}
\begin{proof}
Since $X$ and $Y$ have identical differences, $V=X_i+Y_i$ for all $i$.
Given $X$, knowledge of $V$ is equivalent to knowledge of $Y$.
We have
\[
 \mathrm{H}[V\mid X]=\mathrm{H}[Y\mid W_m]=m s_P-\mathrm{H}[W_m]=s_P-R_m.
\]
The first step uses conditional independence given $W_m$.
The second uses the product law of $Y$ and the fact that $Y$ determines $W_m$.
The last step follows from Definition~\ref{def:resample:profile}.
\end{proof}

\begin{lemma}[Conditional inverse bound]\label{lem:resample:posterior}
In Definition~\ref{def:resample:shift},
\begin{equation}\label{eq:posterior_point}
 M_\tau-2\tau(P)\leq R_m+B_\star I_m.
\end{equation}
\end{lemma}
\begin{proof}
Apply the inverse inequality of Lemma~\ref{lem:inverse} to the law of $X_1$ conditional on each value of $W_m$ and average.
Since $X_1,W_m$ determine $X$, we have $\mathrm{H}[X_1\mid W_m]=s_P-R_m$.
The distance term is
\[
 \mathrm{H}[V\mid W_m]-\mathrm{H}[X_1\mid W_m]
 \leq\mathrm{H}[V]-s_P+R_m=I_m.
\]
The inequality uses conditioning, and the equality follows from Lemma~\ref{lem:resample:entropy}.
Also $2\tau(X_1\mid W_m)-2\tau(P)\leq\mathrm{I}[X_1:W_m]=R_m$ by Eq.~\eqref{eq:core_two_sided}.
Since $c_\star\leq B_\star$ by Eq.~\eqref{eq:constants} and the distance is nonnegative, this gives
Eq.~\eqref{eq:posterior_point}.
\end{proof}

\begin{lemma}[Profile increments]\label{lem:resample:increment}
For $m\geq2$ in Definition~\ref{def:resample:profile},
$u_{m+1}=\mathrm{I}[X_1:X_1+X_{m+1}\mid W_m]\geq0$.
\end{lemma}
\begin{proof}
The chain rule gives $u_{m+1}=\mathrm{H}[X_1+X_{m+1}\mid W_m]-s_P$.
Independence gives $\mathrm{H}[X_1+X_{m+1}\mid W_m,X_1]=s_P$.
Subtracting gives the claimed conditional mutual information, which is nonnegative.
\end{proof}

\begin{lemma}[Concavity of the profile]\label{lem:resample:concavity}
For $m\geq2$ in Definition~\ref{def:resample:profile},
\begin{equation}\label{eq:profile}
 2R_m\geq R_{m-1}+R_{m+1}.
\end{equation}
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:resample:increment} and independence of $X_{m+1}$ from $(X_1,W_m)$,
$u_{m+1}=\mathrm{H}[X_1+X_{m+1}\mid W_m]-s_P$.
Removing the last observation from $W_m$ and exchanging $X_{m+1}$ with $X_m$
gives $u_{m+1}\leq u_m$, proving Eq.~\eqref{eq:profile}.
\end{proof}

\begin{lemma}[Information in a subsample]\label{lem:resample:subsample}
For $1\leq j\leq m$ in Definition~\ref{def:resample:shift},
\begin{equation}\label{eq:deletion}
 \mathrm{I}[V:X_1,\ldots,X_j]\leq(j/m)I_m.
\end{equation}
\end{lemma}
\begin{proof}
Set $p_j:=\mathrm{I}[V:X_1,\ldots,X_j]$ and $p_0:=0$.
The increments $p_j-p_{j-1}$ are nondecreasing.
Indeed each equals $s_P-\mathrm{H}[X_j\mid V,X_1,\ldots,X_{j-1}]$.
The joint law of $V$ and the inputs is invariant under permutations of the inputs, since $W_m$ records all differences and $V$ is the common shift.
Thus each additional input in the conditioning can only decrease the conditional entropy.
Since $p_m=I_m$ and $p_0=0$, convexity gives $p_j\leq(j/m)I_m$, proving Eq.~\eqref{eq:deletion}.
\end{proof}

\begin{lemma}[Deletion of one input]\label{lem:resample:deletion}
In Definition~\ref{def:resample:shift}, $I_m\leq m u_m$.
\end{lemma}
\begin{proof}
Let $X_{-i}$ denote $X$ with its $i$th entry deleted.
Fix $h\neq i$ and put $W_{-i}:=(X_h+X_k)_{k\neq i,h}$, with $1\leq k\leq m$.
This tuple is also given by the same differences of the entries of $Y$.
We have
\[
 \mathrm{H}[V\mid X_{-i}]=\mathrm{H}[Y_h\mid X_{-i}]
 \leq\mathrm{H}[Y_h\mid W_{-i}]=s_P-R_{m-1}.
\]
The first step uses $V=X_h+Y_h$.
The second uses that $X_{-i}$ determines $W_{-i}$.
The last step uses the product law of $Y$ and the fact that $Y_h,W_{-i}$ determine its surviving entries.
Subtracting $\mathrm{H}[V\mid X]=s_P-R_m$ from Lemma~\ref{lem:resample:entropy} gives
$\mathrm{I}[V:X_i\mid X_{-i}]\leq R_m-R_{m-1}=u_m$.

Set $p_j:=\mathrm{I}[V:X_1,\ldots,X_j]$.
By Lemma~\ref{lem:resample:subsample} with $j=m-1$, $p_{m-1}\leq(1-1/m)I_m$.
Since $p_m=I_m$, we have $I_m\leq m(p_m-p_{m-1})\leq m u_m$.
The last step uses the chain rule and the deletion estimate for $i=m$.
\end{proof}

\begin{lemma}[Resampling]\label{lem:resample}
For $1\leq j\leq m$ in Definition~\ref{def:resample:shift},
\begin{equation}\label{eq:resample}
 M_\tau-2\tau(P)\leq (1-a)R_j+aR_m+((a+2b+1)j/m-a)I_m.
\end{equation}
\end{lemma}
\begin{proof}
Set $p_j:=\mathrm{I}[V:X_1,\ldots,X_j]$.
Put $g_j:=\mathrm{I}[V:W_j]$ and $t_j:=\mathrm{I}[V:X_1\mid W_j]$.
Then $p_j=g_j+t_j$.
Exchanging $X$ and $Y$ gives $\mathrm{I}[V:Y_1\mid W_j]=t_j$.
We have
\begin{align*}
 \mathrm{I}[X_1:Y_1\mid W_j]
 &=s_P-R_j-\mathrm{H}[V\mid W_j]+t_j\\
 &=R_m-R_j-I_m+g_j+t_j,
\end{align*}
where the first step uses $\mathrm{H}[Y_1\mid W_j]=s_P-R_j$ and $Y_1=X_1+V$, and the second uses $\mathrm{H}[V]=s_P-R_m+I_m$ from Lemma~\ref{lem:resample:entropy}.

Apply the cyclic comparison of Lemma~\ref{lem:inverse:cyclic} to $X_1,Y_1,V$ at each value of $W_j$ and average.
By Eq.~\eqref{eq:core_two_sided} for $\tau$,
\[
 2\tau(X_1\mid W_j,V)-2\tau(P)
 \leq\mathrm{I}[X_1:W_j,V]=R_j+t_j.
\]
We obtain
\begin{align*}
 M_\tau-2\tau(P)
 &\leq R_j+a(R_m-R_j-I_m)+a g_j+(a+2b+1)t_j\\
 &\leq R_j+a(R_m-R_j-I_m)+(a+2b+1)(j/m)I_m,
\end{align*}
where the last step uses $g_j\geq0$ and the bound on $p_j$ in Lemma~\ref{lem:resample:subsample}.
This proves Eq.~\eqref{eq:resample}.
\end{proof}

\subsection{Replacing one input}
\label{sec:replacement}

\begin{definition}[Uniform sample]\label{def:replacement:sample}
Use Definitions~\ref{def:uniform:set}--\ref{def:uniform:increments}.
Take $n\geq4$ inputs of law $\mathrm{U}_A$ in Definition~\ref{def:resample:profile}.
Here $n$ is the sample size and may differ from the dimension of $G$.
Set $B:=X_{n-1}$, $C:=X_n$, $S:=B+C$, $W:=(W_{n-2},S)$ and $Y:=X_1+B$.
\end{definition}

\begin{definition}[Conditional costs]\label{def:replacement:costs}
Let $P$ be the law of $Y$ given $W$ in Definition~\ref{def:replacement:sample}.
For $\mathcal C_A$ in Definition~\ref{def:kl_covering}, set
\[
 A_n:=\E_W\min_{Q\in\mathcal C_A}\E_{y\sim P}[-\log(MQ(y))],\qquad
 Z_n:=\mathrm{H}[Y\mid W]-\E_W F(P)-e.
\]
\end{definition}

\begin{definition}[Information of a sample]\label{def:replacement:information}
For $j\geq2$ and $x_1,\ldots,x_j\in A$ in Definition~\ref{def:replacement:sample}, set
\[
 \mathcal R_j(x_1,\ldots,x_j):=-\log\Pr[W_j=(x_1+x_i)_{2\leq i\leq j}]-(j-1)s.
\]
Denote its value at the sample by $\mathcal R_j$.
\end{definition}

\begin{definition}[Replacement increments]\label{def:replacement:increments}
For $m:=n-1$ let $U,U'$ be the increments from $\mathcal R_{m-1}$ to $\mathcal R_m$ in
Definition~\ref{def:replacement:information} on appending $B,C$, respectively, to the first $m-1$ inputs.
Put $D(x):=\log((2^x+2^{-x})/2)$ and $g_m:=u_m-A_{m+1}$ with $A_{m+1}$ from Definition~\ref{def:replacement:costs}.
For $1\leq r\leq m$ let $w$ be any $[0,1]$-valued function of the first $r$ inputs.
\end{definition}

\begin{lemma}[Common reference]\label{lem:replacement:common}
For the increments in Definition~\ref{def:replacement:increments},
\begin{equation}\label{eq:common_reference}
 u_m-A_{m+1}\geq \E D((U-U')/2)\geq0.
\end{equation}
\end{lemma}
\begin{proof}
The differences to the first input determine all differences.
Thus $\mathcal R_j$ is symmetric in the inputs and has mean $R_j$.
Let $g$ be the law of $Y$ given $W_{m-1}$.
By the conditional probability formula,
\[
 U=-\log(Mg(Y)),\qquad U'=-\log(Mg(Y+S)).
\]
Both have mean $u_m$ and are nonnegative since $g$ is a convolution with $\mathrm{U}_A$.
The law assigning mass $(g(y)+g(y+S))/2$ at $y$ thus belongs to $\mathcal C_A$ at each $W$.
Its cost at the sampled point is
\[
 -\log((2^{-U}+2^{-U'})/2)=(U+U')/2-D((U-U')/2).
\]
Taking expectations and using $D(x)\geq0$ gives Eq.~\eqref{eq:common_reference}.
\end{proof}

\begin{lemma}[Binary variation]\label{lem:replacement:binary}
For $D$ in Definition~\ref{def:replacement:increments}, $x\in\mathbb R$ and $|t|\leq1$,
\begin{equation}\label{eq:binary_variation}
 tx\leq D(x)+t^2.
\end{equation}
\end{lemma}
\begin{proof}
Concavity of the logarithm with weights $(1+t)/2,(1-t)/2$ gives
\[
 tx-D(x)\leq\frac{(1+t)\log(1+t)+(1-t)\log(1-t)}2
 =\frac1{\ln 2}\sum_{j=1}^\infty\frac{t^{2j}}{2j(2j-1)}\leq t^2.
\]
The expansion follows by integrating the logarithmic series and extends to the endpoints by continuity.
The coefficients are nonnegative and sum to one by setting $t=1$.
This gives Eq.~\eqref{eq:binary_variation}.
\end{proof}

\begin{lemma}[One replacement]\label{lem:replacement}
For $w$ in Definition~\ref{def:replacement:increments},
\begin{equation}\label{eq:replace}
 |\E[w(\mathcal R_m-R_m)]|\leq r(u_m-A_{m+1})+2\mathrm{Var}(w).
\end{equation}
\end{lemma}
\begin{proof}
Let $w_j:=\E[w\mid X_1,\ldots,X_j]$ for $0\leq j\leq r$, with $w_0:=\E w$.
Take independent copies of the first $r$ inputs, independent also of all the original inputs.
Let $H_j$ be $\mathcal R_m$ with positions $j+1,\ldots,r$ replaced by the copies, and let $w'_j$ denote $w_j$ with position $j$ replaced.
Since $H_0$ is independent of $w$, we have
\begin{align*}
 \E[w(\mathcal R_m-R_m)]
 &=\sum_{j=1}^r \E[w_j(H_j-H_{j-1})]\\
 &=\tfrac12\sum_{j=1}^r\E[(w_j-w'_j)(H_j-H_{j-1})].
\end{align*}
The first step uses conditional independence of $w$ and $(H_j,H_{j-1})$ given $X_1,\ldots,X_j$, since both scores replace the subsequent inputs on which $w$ depends.
The second step exchanges $X_j$ and its copy.
By symmetry, each $H_j-H_{j-1}$ has the law of $U-U'$, since the two scores share $m-1$ inputs.
Also
\[
 \E(w_j-w'_j)^2=2(\E w_j^2-\E w_{j-1}^2)
\]
by conditional independence given the first $j-1$ inputs.
Apply Lemma~\ref{lem:replacement:binary} with $x=(H_j-H_{j-1})/2$ and $t=\pm(w_j-w'_j)$.
Lemma~\ref{lem:replacement:common} bounds each expected $D$-term by $g_m$.
The remaining sum telescopes to $2\mathrm{Var}(w)$, proving Eq.~\eqref{eq:replace}.
\end{proof}

\subsection{Two pairs of independent inputs}
\label{sec:variation}

\begin{definition}[Truncated pair sum]\label{def:scalar:pair}
For independent copies $T_1,T_2$ in $[0,1]$, set
$v:=\E T_1$, $g:=\E(T_1-v)_+$ and $Y:=(T_1+T_2-1)_+$,
where $x_+:=\max\{x,0\}$.
\end{definition}

\begin{lemma}[Mass at the upper endpoint]\label{lem:scalar:mass}
In Definition~\ref{def:scalar:pair}, if $v\leq1/2$ and $b:=g/(1-v)$, then
$0\leq b\leq v$.
\end{lemma}
\begin{proof}
Since $0\leq T_1\leq1$, we have $0\leq(T_1-v)_+\leq(1-v)T_1$.
Taking expectations gives $0\leq g\leq(1-v)v$, so $0\leq b\leq v$.
\end{proof}

\begin{lemma}[Endpoint replacement]\label{lem:scalar:endpoints}
In Definition~\ref{def:scalar:pair}, if $v\leq1/2$ and $b:=g/(1-v)$, then
$\E Y\leq b(2v-b)$.
\end{lemma}
\begin{proof}
For $v=0$ both $b$ and $Y$ vanish.
For $v>0$, independently replace each input below $v$ by a random endpoint of $[0,v]$ with the same conditional mean.
Use $[v,1]$ above $v$.
Each new variable takes values $0,v,1$ with respective probabilities
$g/v,1-g/(v(1-v)),g/(1-v)$, since $\E(v-T_1)_+=g$.
The mass at $1$ is $b$.
By convexity in each input separately, the replacement can only increase $\E Y$.
Since $v\leq1/2$, only pairs with a $1$ can contribute.
Thus $\E Y\leq b^2+2b(v-b)=b(2v-b)$.
\end{proof}

\begin{definition}[Covering intervals]\label{def:cutpoints}
Use the closed intervals in $[0,1]$ with cutpoints
\begin{equation}\label{eq:cutpoints}
 \begin{gathered}[b]
 0.048,\quad 0.0505,\quad 0.05225,\quad 0.05375,\quad 0.05525,\quad 0.057,\quad 0.059,\\
 0.06175,\quad 0.066,\quad 0.073,\quad 0.088,\quad 0.11,\quad 0.157.
\end{gathered}
\end{equation}
\end{definition}

\begin{definition}[Exchange of pairs]\label{def:scalar:exchange}
Take an independent copy $(T_3,T_4)$ of the pair in Definition~\ref{def:scalar:pair}.
Let $W\geq0$ be such that exchanging the pairs while fixing $W$ preserves the joint law.
For $z$ in Eq.~\eqref{eq:cutpoints}, set
$c(z):=2z/(1+z)$ and $\kappa(z):=\max\{0.12,(1-z)c(z)\}$.
\end{definition}

\begin{definition}[Two truncated sums]\label{def:scalar:two}
In Definition~\ref{def:scalar:exchange} suppose $\E W\leq z$ and set
$Y':=(T_3+T_4-1)_+$, $l:=\E Y$, $H:=\E\min\{W,Y\}$, $c:=c(z)$, $\kappa:=\kappa(z)$ and $D:=cv+\kappa g$.
\end{definition}

\begin{lemma}[Exchange bound]\label{lem:scalar:exchange}
In Definition~\ref{def:scalar:two},
\begin{equation}\label{eq:disjoint_pairs}
 H\leq\min\{z,l,(z+\E\min\{Y,Y'\})/2\}.
\end{equation}
\end{lemma}
\begin{proof}
The first two bounds follow from $\min\{W,Y\}\leq W,Y$.
By symmetry, $2H$ is the expected sum of $\min\{W,Y\}$ and $\min\{W,Y'\}$.
The larger term is at most $W$ and the smaller is at most $\min\{Y,Y'\}$, proving Eq.~\eqref{eq:disjoint_pairs}.
\end{proof}

\begin{lemma}[Large mean]\label{lem:scalar:large}
In Definition~\ref{def:scalar:two}, if $v\geq1/2$, then $H\leq D$.
\end{lemma}
\begin{proof}
For $v=1$ we have $H\leq z\leq c$ by Lemma~\ref{lem:scalar:exchange}. Suppose $1/2\leq v<1$.
Apply Lemma~\ref{lem:scalar:endpoints} to $1-T_1,1-T_2$, using $t:=g/v$.
Then
\[
 H\leq\min\{z,2v-1+2(1-v)t-t^2\}.
\]
We show that this is at most $cv(1+(1-z)t)$.
If $t\geq z/(1-z)$, use $v\geq1/2$ and the first entry.
Otherwise $t<1/4$ since $z\leq1/5$.
As a function of $v$, the second entry has slope $2(1-t)>c(1+(1-z)t)$.
It therefore suffices to compare at the point where the two entries agree, namely $v_*:=(1+z-2t+t^2)/(2(1-t))$.
We have
\[
 2(1-t)(v_*(1+(1-z)t)-(1+z)/2)
 =t(z(1-z)-(1-2z)t+(1-z)t^2)\geq0,
\]
where $z(1-z)-(1-2z)t\geq z^3/(1-z)$.
Since $vt=g$ and $\kappa\geq c(1-z)$, the comparison gives $H\leq D$.
\end{proof}

\begin{definition}[Small means]\label{def:scalar:small}
In Definition~\ref{def:scalar:two}, suppose $0<v<1/2$.
Set $b:=g/(1-v)$, $p_0:=\Pr[Y>0]$, $P:=b(2v-b)$, $Q:=g(1-b)$, $B_0:=(1-2v)(2D-z)$ and $U:=2Q-D-3(1-2v)P$.
\end{definition}

\begin{lemma}[Positive part]\label{lem:scalar:positive}
In Definition~\ref{def:scalar:small}, $(1-2v)p_0+l\leq2Q$.
\end{lemma}
\begin{proof}
On $Y>0$ we have $T_1+T_2-2v=1-2v+Y$, so
$(1-2v)p_0+l\leq\E(T_1+T_2-2v)_+$.
To evaluate this positive part, start with $(T_1-v)_++(T_2-v)_+$ and subtract the two minima of $(T_i-v)_+$ and $(v-T_j)_+$ for $(i,j)=(1,2),(2,1)$.
Each minimum is at least the product divided by $1-v$, since both arguments are at most $1-v$.
Thus the result has expectation at most $2g-2g^2/(1-v)$ by independence.
\end{proof}

\begin{lemma}[Product bound]\label{lem:scalar:prob}
In Definition~\ref{def:scalar:small}, $p_0l\leq P(2v-P)$.
\end{lemma}
\begin{proof}
On $Y>0$ we have $T_1+T_2=1+Y$, so $p_0+l\leq2v$.
Lemmas~\ref{lem:scalar:mass} and~\ref{lem:scalar:endpoints} give $0\leq b\leq v$ and $l\leq P\leq v$.
Therefore $p_0l\leq l(2v-l)\leq P(2v-P)$ by monotonicity on $[0,v]$.
\end{proof}

\begin{definition}[First six alternatives]\label{def:scalar:six}
With the notation of Definition~\ref{def:scalar:small}, consider the six conditions
\[
\begin{gathered}
 D\geq z,\quad D\geq P,\quad 2D-z\geq P(2v-P),\quad B_0\geq Q^2,\\
 P\leq Q\ \text{and}\ B_0\geq P(2Q-P),\qquad D\geq Q\ \text{and}\ B_0\geq D(2Q-D).
\end{gathered}
\]
\end{definition}

\begin{definition}[Seventh alternative]\label{def:scalar:seven}
In Definition~\ref{def:scalar:small}, the seventh condition is $3v\leq1$, $D\geq bv$, $U\geq0$ and
\[
 (B_0-(2Q-D)P)(v-b)^2+\tfrac23 U(D-bv)^2\geq0.
\]
\end{definition}

\begin{lemma}[Polynomial alternatives]\label{lem:scalar:bernstein}
For $0\leq b\leq v\leq1/2$, $g=b(1-v)$ and $z$ in Eq.~\eqref{eq:cutpoints}, at least one condition in Definitions~\ref{def:scalar:six} and~\ref{def:scalar:seven} holds.
\end{lemma}
\begin{proof}
Substitute $v=x/2$, $b=vy$, $g=b(1-v)$ for $0\leq x,y\leq1$.
For each required nonnegative difference $f=\sum f_{ij}x^iy^j$ of degrees at most $m,n$, form the array
\[
 C_{ab}:=\sum_{i\leq a,\ j\leq b} f_{ij}
 \frac{\binom ai\binom bj}{\binom mi\binom nj},
 \qquad 0\leq a\leq m,\quad 0\leq b\leq n .
\]
By the binomial theorem these are its coefficients in the product Bernstein basis of degrees $m,n$.
An array with nonnegative entries certifies the corresponding inequality, since the basis functions are nonnegative.
Start with the unit square.
Accept a rectangle if all the arrays of any one alternative are nonnegative.
Otherwise bisect in the first coordinate, then the second, alternating at successive depths.
On each half use the arrays for the polynomial rescaled to the unit square.
Equivalently, for each column replace adjacent entries by their averages repeatedly until one remains.
The first entries in order, including the original first entry, give the column for the left half.
The last entries in reverse order give the right half.
These identities follow by substituting $x/2$ and $(1+x)/2$ in the Bernstein basis.
Use rows for the second coordinate.
With the separate degrees of each displayed difference, all rectangles are accepted.
In the order of Eq.~\eqref{eq:cutpoints} the numbers of final rectangles and maximum depths are
\[
 \begin{gathered}
 (121,16),\quad (114,15),\quad (91,13),\quad (81,13),\quad (65,11),\quad (76,13),\quad (75,13),\\
 (82,15),\quad (107,17),\quad (136,19),\quad (86,17),\quad (36,13),\quad (4,3).
\end{gathered}
\]
Thus the seven alternatives exhaust the domain.
\end{proof}

\begin{lemma}[First six cases]\label{lem:scalar:basic}
In Definition~\ref{def:scalar:small}, any condition in Definition~\ref{def:scalar:six} implies $H\leq D$.
\end{lemma}
\begin{proof}
Suppose $H>D$. By Eq.~\eqref{eq:disjoint_pairs} and Lemma~\ref{lem:scalar:endpoints}, $D<z$ and $D<l\leq P$.
Independence gives $\E\min\{Y,Y'\}\leq p_0l$. Thus $2D-z<p_0l\leq P(2v-P)$ by Lemma~\ref{lem:scalar:prob}.
By Lemma~\ref{lem:scalar:positive},
\[
 B_0<(1-2v)p_0l\leq l(2Q-l)\leq Q^2.
\]
The last step follows from $(Q-l)^2\geq0$.
If $P\leq Q$, monotonicity gives $l(2Q-l)\leq P(2Q-P)$.
If $D\geq Q$, it gives $l(2Q-l)\leq D(2Q-D)$.
This excludes all six conditions.
\end{proof}

\begin{lemma}[Seventh case]\label{lem:scalar:last}
In Definition~\ref{def:scalar:small}, the condition of Definition~\ref{def:scalar:seven} implies $H\leq D$.
\end{lemma}
\begin{proof}
Suppose $H>D$. Lemma~\ref{lem:scalar:endpoints} gives $D<l\leq P$.
We have $b<v$ since $D\geq bv$ and $D<P$.
Put $q:=\Pr[T_1>1-v]$ and $s_0:=\E(T_1-(1-v))_+$.
Replacing only $T_2$ by the random endpoints as in Lemma~\ref{lem:scalar:endpoints} gives
\[
 D<l\leq bv+(1-b/v)s_0,\qquad s_0\leq vq.
\]
Hence $q\geq s_0/v>(D-bv)/(v-b)$.
On the event that both variables exceed $1-v$, we have $T_1+T_2-4/3\geq0$ since $v\leq1/3$.
Thus
\[
 \E(Y-1/3)_+\geq(2/3-2v)q^2+2qs_0
 \geq\tfrac23(s_0/v)^2\geq\frac{2(D-bv)^2}{3(v-b)^2}.
\]
Set $a:=(2Q-D)/(1-2v)$.
By Lemma~\ref{lem:scalar:positive}, $p_0\leq a$ and $\Pr[Y'>1/3]\leq3P\leq a$.
Splitting the minimum at $1/3$ and using independence gives
\begin{align*}
 \E\min\{Y,Y'\}
 &\leq a\E\min\{Y,1/3\}+3P\E(Y-1/3)_+\\
 &\leq aP-(a-3P)\frac{2(D-bv)^2}{3(v-b)^2}\leq 2D-z .
\end{align*}
The last step is the polynomial inequality in the seventh alternative.
This contradicts Eq.~\eqref{eq:disjoint_pairs}.
\end{proof}

\begin{lemma}[Truncated sum]\label{lem:scalar}
In Definition~\ref{def:scalar:exchange}, if $\E W\leq z$, then
$\E\min\{W,Y\}\leq c(z)v+\kappa(z)g$.
\end{lemma}
\begin{proof}
Use Definition~\ref{def:scalar:two}. For $v=0$ we have $H=0$, and for $v\geq1/2$ apply Lemma~\ref{lem:scalar:large}.
For $0<v<1/2$, Lemma~\ref{lem:scalar:mass} gives $0\leq b\leq v$ in Definition~\ref{def:scalar:small}.
Lemma~\ref{lem:scalar:bernstein} and Lemmas~\ref{lem:scalar:basic} and~\ref{lem:scalar:last} yield $H\leq D=c(z)v+\kappa(z)g$.
\end{proof}

\subsection{Information loss under a random observation}
\label{sec:loss}

\begin{definition}[Information loss]\label{def:loss:image}
For a law $Q$ on $G$, a point $y$ of positive $Q$-mass and $\phi$ in Definition~\ref{def:uniform:map}, set
$\ell(Q,y):=\log((\phi Q)(\phi(y))/Q(y))$ and $a:=k+6$.
\end{definition}

\begin{definition}[Four-input loss]\label{def:loss:score}
For the uniform sample in Definition~\ref{def:replacement:sample}, let $P_0$ be the law of $X_1+X_3$ given $(X_1+X_2,X_3+X_4)$.
With $\ell,a$ from Definition~\ref{def:loss:image}, set
\begin{equation}\label{eq:score}
 p:=\E\min\{1,\ell(P_0,X_1+X_3)/a\}.
\end{equation}
\end{definition}

\begin{lemma}[Loss difference]\label{lem:loss:log}
For real random variables $L_0,L_1$ with $\E 2^{L_1-L_0}\leq1$,
\begin{equation}\label{eq:loss_difference}
 \E(L_1-L_0)_+\leq0.531.
\end{equation}
\end{lemma}
\begin{proof}
Differentiation gives $(\log t)_+\leq t/(\exp(1)\ln 2)$ for $t>0$.
The series bounds $\exp(1)>2.718$ and $\ln 2>0.693$ give $1/(\exp(1)\ln 2)<0.531$.
Taking expectations at $t:=2^{L_1-L_0}$ proves Eq.~\eqref{eq:loss_difference}.
\end{proof}

\begin{lemma}[Four-input lower bound]\label{lem:loss:four}
For $p$ in Definition~\ref{def:loss:score}, $Z_4\geq ap-e$.
\end{lemma}
\begin{proof}
For $n=4$ the law $P$ in Definition~\ref{def:replacement:costs} is $P_0$ in Definition~\ref{def:loss:score}.
Taking the expectation of the logarithm in Definition~\ref{def:loss:image} gives
$Z_4+e=\E\ell(P_0,X_1+X_3)$.
Truncating the loss at $a$ gives $Z_4+e\geq ap$ by Eq.~\eqref{eq:score}, so $Z_4\geq ap-e$.
\end{proof}

\begin{lemma}[Loss comparison]\label{lem:product}
For $n\geq6$ and $z\geq p$ in Definition~\ref{def:scalar:exchange},
\begin{equation}\label{eq:product}
 Z_n\leq c(z)u_{n-3}+\kappa(z)(u_{n-3}-A_{n-2})+\Delta+0.701+\kappa(z)/2+6c(z)-e.
\end{equation}
\end{lemma}
\begin{proof}
Put $c:=c(z)$ and $\kappa:=\kappa(z)$.
Set $D_0:=(X_1,\ldots,X_{n-4})$, $E:=X_{n-3}$, $E':=X_{n-2}$, $R:=E+E'$ and $Y_0:=E+B$.
Use the four inputs $E,E',B,C$ in Eq.~\eqref{eq:score}, so $P_0$ is the law of $Y_0$ given $(R,S)$.
Let $P_1$ be its law given $W$.
Since $Y+Y_0=X_1+E$ is known from $W$, the latter is a translate of $P$.
Put
\[
 L_0:=\ell(P_0,Y_0),\qquad L_1:=\ell(P_1,Y_0),\qquad V:=\min\{1,L_0/a\}.
\]
We have $\E L_1=Z_n+e$ by translation invariance and $\E V=p$.
Use the same function in both losses.
Conditional on $W,\phi$, the laws $P_0,P_1$ are fixed and $\supp P_1\subseteq\supp P_0$.
We have
\[
 \E[2^{L_1-L_0}\mid W,\phi]
 =\sum_{y:P_1(y)>0}P_0(y)\frac{(\phi P_1)(\phi(y))}{(\phi P_0)(\phi(y))}\leq1
\]
by summing on each fibre.
Lemma~\ref{lem:loss:log} now gives $\E(L_1-L_0)_+\leq0.531$.

Let $g$ be the law of $Y$ given $W_{n-4}$.
Put
\begin{align*}
 U&:=-\log(Mg(Y)),& U'&:=-\log(Mg(Y+S)),\\
 T&:=\min\{1,(U+6)/a\},& T'&:=\min\{1,(U'+6)/a\}.
\end{align*}
Set $J:=(T+T'-1)_+$ and define $g_0(y):=\max\{g(y),1/(KM)\}$ on $A+A$ and zero elsewhere.
Thus $\sum_y g_0(y)\leq2$ and $2^{aT}=64/(Mg_0(Y))$, with the same identity at $Y+S$ for $T'$.
Let $q$ be the law of $S$, $J_S:=KMq(S)$ and $h$ the conditional mass of $(Y,Y+S)$ given $W_{n-2}$ at the sample.
Then $h=q(S)P(Y)$, since the two outputs determine $(Y,S)$ and conversely.
We have
\begin{align*}
 \E\frac{(2^{L_1}-1)2^{-aJ}}{J_S}
 &\leq\E\frac{2^{-a(T+T'-1)}}{NP(Y)J_S}\\
 &=\frac{M}{64N}\E\frac{g_0(Y)g_0(Y+S)}{h}\leq\frac18 .
\end{align*}
For the first step, at fixed inputs the expected image mass at $Y_0$ is at most $P_1(Y_0)+1/N=P(Y)+1/N$ by independent labels.
The second step substitutes the two identities for $T,T'$.
In the last step sum the products of $g_0$ over the conditional support of the two outputs and use $M/N<2$.

Since $\E\log J_S=\Delta$ and $\E(1/J_S)\leq1$, we obtain
\begin{align*}
 \E(L_1-aJ)_+
 &\leq\E\log(1+(2^{L_1}-1)2^{-aJ})\\
 &\leq\Delta+\log(9/8)<\Delta+0.170 ,
\end{align*}
where the first step uses $J,L_1\geq0$, the second divides the argument by $J_S$ and applies Jensen's inequality, and the last uses $9^{100}<8^{100}2^{17}$.
For $H:=\min\{V,J\}$ we have $aH=\min\{L_0,aJ\}$, since $J\leq1$.
By Eq.~\eqref{eq:loss_difference},
\[
 Z_n+e=\E L_1\leq a\E H+\E(L_1-L_0)_++\E(L_1-aJ)_+
 \leq a\E H+\Delta+0.701.
\]

Conditional on $D_0$, the variables $T,T'$ are the same function of $B,C$, respectively.
Use this function of $E,E'$ to give two further independent copies.
Exchanging the two pairs preserves $Y_0$ and exchanges $R,S$.
The law $P_0$ is symmetric in $R,S$ by the same exchange, so $V$ is preserved.
Also $\E[V\mid D_0]=p$.
Setting $v:=\E[T\mid D_0]$, we may therefore apply Lemma~\ref{lem:scalar} at fixed $D_0$ and average to get
\[
 a\E H\leq c(u_{n-3}+6)+\kappa a\E(T-v)_+,
\]
where $aT\leq U+6$ and $\E U=u_{n-3}$.

Let $I:=1_{\{T>v\}}$ and $I':=1_{\{T'>v\}}$.
We have
\begin{align*}
 a\E(T-v)_+
 &=\tfrac12\E[(I-I')a(T-T')]\\
 &\leq\tfrac12\E[(I-I')(U-U')]\\
 &\leq u_{n-3}-A_{n-2}+\tfrac12.
\end{align*}
The first step uses conditional independence and symmetry.
The second uses monotonicity and the fact that clipping cannot increase a difference in absolute value.
The last step uses Eqs.~\eqref{eq:binary_variation} and~\eqref{eq:common_reference} with $m=n-3$, since $U,U'$ use the common inputs $D_0$ and $\E[(I-I')^2\mid D_0]\leq1/2$.
This proves Eq.~\eqref{eq:product}.
\end{proof}

\subsection{Moment bounds for disjoint groups}
\label{sec:moments}

\begin{definition}[Moment coefficients]\label{def:moment:coefficients}
For an integer $r\geq2$, $0<x\leq1$ and $0<z\leq1/5$, set
\[
 c':=\frac{2(r-1)z}{rx+(r-1)z},\qquad b':=\frac{zx^r}{rx+(r-1)z},\qquad
 \mu:=b'/z^r.
\]
\end{definition}

\begin{definition}[Moment functions]\label{def:moment:polynomials}
For $c'\leq\theta\leq1$ in Definition~\ref{def:moment:coefficients}, put
\begin{align*}
 A(t)&:=1+\theta/2-c'/(2t),\qquad B(t):=t(c'+2\theta-\theta t)/2,\qquad t>0,\\
 Q(t)&:=r c'(c'+2\theta-\theta t)-(r-1)((2+\theta)t-c')(c'+2\theta-2\theta t).
\end{align*}
\end{definition}

\begin{definition}[Moment test]\label{def:moment:test}
Let $t_0$ maximize $A(t)^r/B(t)^{r-1}$ from Definition~\ref{def:moment:polynomials} on
$[c'/(2+\theta),1/2]$. The moment test is
\begin{equation}\label{eq:scalar_test}
 (r-1)^{r-1}A(t_0)^r\leq r^r\mu B(t_0)^{r-1}.
\end{equation}
\end{definition}

\begin{lemma}[Monotonicity of the quadratic]\label{lem:moment:decreasing}
The polynomial $Q$ in Definition~\ref{def:moment:polynomials} is strictly decreasing on $[c'/(2+\theta),1/2]$.
\end{lemma}
\begin{proof}
The coefficient of $t^2$ is $2(r-1)\theta(2+\theta)>0$.
Hence $Q'(t)\leq Q'(1/2)=-r c'\theta-(r-1)c'(2+3\theta)<0$ throughout the interval, so $Q$ is strictly decreasing.
\end{proof}

\begin{lemma}[Maximum at the endpoint]\label{lem:moment:maximum}
In Definition~\ref{def:moment:test}, if $Q(1/2)\geq0$, then $t_0=1/2$.
\end{lemma}
\begin{proof}
On the interior of the interval the sign of the derivative of $A^r/B^{r-1}$ is the sign of $r A' B-(r-1)A B'=Q(t)/(4t)$.
By Lemma~\ref{lem:moment:decreasing}, $Q(t)>Q(1/2)\geq0$ there.
Thus the ratio is strictly increasing and $t_0=1/2$.
\end{proof}

\begin{lemma}[Interior maximum]\label{lem:moment:interior}
In Definition~\ref{def:moment:test}, if $Q(1/2)<0$, then $t_0$ is the unique zero of $Q$ in $[c'/(2+\theta),1/2]$.
\end{lemma}
\begin{proof}
At $t=c'/(2+\theta)$ we have $Q(t)=r c'(c'+2\theta-\theta t)>0$.
Since $Q(1/2)<0$, Lemma~\ref{lem:moment:decreasing} gives a unique zero in the interior.
There $r A' B-(r-1)A B'=Q(t)/(4t)$ changes sign from positive to negative.
Since $A,B>0$ in the interior, the derivative of $A^r/B^{r-1}$ has the same sign change.
Thus the zero is $t_0$.
\end{proof}

\begin{lemma}[Scalar moment bound]\label{lem:moment_scalar}
Under Eq.~\eqref{eq:scalar_test}, for $0\leq h\leq\E Y$ in Definition~\ref{def:scalar:pair},
\begin{equation}\label{eq:moment_scalar}
 h\leq c'v+\theta g+\mu h^r.
\end{equation}
\end{lemma}
\begin{proof}
By Eq.~\eqref{eq:scalar_test} at the maximizer in Lemma~\ref{lem:moment:maximum} or~\ref{lem:moment:interior}, for all $0<t\leq1/2$ we have
\begin{equation}\label{eq:scalar_dual}
 A(t)h-\mu h^r\leq B(t).
\end{equation}
To see this, the claim is immediate if $A(t)\leq0$.
Otherwise the maximum over $h\geq0$ is $(1-1/r)A(t)(A(t)/(r\mu))^{1/(r-1)}$.
Raising to the power $r-1$ gives the required comparison.

The tangent to $\mu h^r$ at $z/x$ has slope $1-c'/2$ and intercept $-c'/2$.
Hence $h-\mu h^r\leq c'(1+h)/2$.
For $v\geq1/2$, apply Lemma~\ref{lem:scalar:endpoints} to $1-T_1,1-T_2$.
With $t:=g/v$ this gives
\[
 h\leq2v-1+t(2(1-v)-t)\leq2v-1+2g .
\]
Thus $c'v+\theta g\geq c'(1+h)/2$.

For $v<1/2$, put $t:=g/(1-v)$.
Lemma~\ref{lem:scalar:mass} gives $0\leq t\leq v$, and Lemma~\ref{lem:scalar:endpoints} gives $h\leq t(2v-t)$.
We may suppose $t>0$.
If $\theta t\geq c'$, then $c'v+\theta g\geq c'$ and the tangent bound applies since $h\leq1$.
Otherwise the expression $c'v+\theta t(1-v)$ is increasing in $v$.
Since $v\geq(h+t^2)/(2t)$ we have
\[
 c'v+\theta g\geq(c'-\theta t)(h+t^2)/(2t)+\theta t
 =(1-A(t))h+B(t)\geq h-\mu h^r ,
\]
where the last step uses Eq.~\eqref{eq:scalar_dual}.
This proves Eq.~\eqref{eq:moment_scalar}.
\end{proof}

\begin{definition}[Groups of inputs]\label{def:moment:groups}
For $n\geq6$ in Definition~\ref{def:replacement:sample}, take $m\in\{n-1,n-2\}$.
Set $r:=\lfloor(n-2)/2\rfloor$ if $m=n-1$ and $r:=n-3$ otherwise.
Put $\lambda_2:=1.062$ and $\lambda_r:=\lceil100\log r\rceil/100$ for $r\geq3$.
\end{definition}

\begin{definition}[Moment parameters]\label{def:moment:parameters}
For $n,m,r$ in Definition~\ref{def:moment:groups}, take $z$ in Eq.~\eqref{eq:cutpoints} and
$x,\theta$ as in Definitions~\ref{def:moment:coefficients} and~\ref{def:moment:polynomials}.
Use $g_m:=u_m-A_{m+1}$ from Definition~\ref{def:replacement:increments} and $p$ from Definition~\ref{def:loss:score}.
\end{definition}

\begin{lemma}[Disjoint groups]\label{lem:moment}
In Definition~\ref{def:moment:parameters}, if $p\leq z$ and Eq.~\eqref{eq:scalar_test} holds, then
\begin{equation}\label{eq:moment}
 Z_n\leq c'u_m+\theta g_m+b'd+(1+b')\Delta+0.170+\lambda_r+6(c'+b')+\theta/2-e.
\end{equation}
\end{lemma}
\begin{proof}
Set $\mathbf X:=(X_1,\ldots,X_{m-1})$.
If $m=n-1$, use the $r$ disjoint pairs $(X_{2j-1},X_{2j})$ of $\mathbf X$.
If $m=n-2$, use the $r$ pairs $(X_j,X_{n-2})$ with the same additional input.
Denote the pairs by $(E_j,E'_j)$.
Let $\mathbf X_j$ consist of the entries of pair $j$ belonging to $\mathbf X$.
These groups are independent.
Let $\mathbf Y$ consist of $B,C$ and, in the second case, the additional input.
This tuple is independent of $\mathbf X$.

Let $L_1:=\ell(P,Y)$.
For each $j$ put $R_j^*:=E_j+E'_j$, $Y_j:=E_j+B$ and let $P_{0,j}$ be the law of $Y_j$ given $(R_j^*,S)$.
Put $L_{0,j}:=\ell(P_{0,j},Y_j)$ using the function
\[
 \phi_j(y):=\phi(y+E_j+X_1),\qquad V_j:=\min\{1,L_{0,j}/a\}.
\]
The translation is known given $W$, and the law of $Y_j$ given $W$ is the corresponding translate of $P$.
Its loss under $\phi_j$ is exactly $L_1$.
Thus the fibre calculation in Lemma~\ref{lem:product} gives $\E 2^{L_1-L_{0,j}}\leq1$.
We obtain
\[
 \E\max_j(L_1-L_{0,j})_+\leq\lambda_r .
\]
For $r=2$ sum the two bounds in Eq.~\eqref{eq:loss_difference}.
For $r\geq3$ put $t:=\sum_j 2^{L_1-L_{0,j}}$.
The tangent to $\log t$ at $r$ is nonnegative for $t\geq0$, since $r\geq3>\exp(1)$.
It therefore bounds $(\log t)_+$ and the maximum.
Its expectation is at most $\log r$ since $\E t\leq r$.

Define $U,U',T,T',J$ as in Lemma~\ref{lem:product}, now using the law of $Y$ given $W_{m-1}$ in place of the law given $W_{n-4}$.
The calculation of $\E(L_1-aJ)_+$ there is unchanged, since this law is fixed given $W_{n-2}$ and the sum of the enlarged masses is still at most two.
Put $H:=\min\{J,V_1,\ldots,V_r\}$.
Since $J\leq1$,
\begin{align*}
 Z_n+e&=\E L_1
 \leq a\E H+\E(L_1-aJ)_++\E\max_j(L_1-L_{0,j})_+\\
 &\leq a\E H+\Delta+0.170+\lambda_r.
\end{align*}

Set $h:=\E[H\mid\mathbf X]$.
We claim $\|h\|_r\leq p$, where the norm is over $\mathbf X$.
Given all the inputs, $\phi_j$ has the same distribution as $\phi$.
Thus the conditional mean of $V_j$ over $\phi$ is a common function $V^*(\mathbf X_j,\mathbf Y)$ of the indicated inputs with mean $p$.
In particular,
\begin{align*}
 \|h\|_r
 &\leq\E_{\mathbf Y}\|\min_j V^*(\mathbf X_j,\mathbf Y)\|_r\\
 &\leq\E_{\mathbf Y}(\E_{\mathbf X}\prod_j V^*(\mathbf X_j,\mathbf Y))^{1/r}
 =\E_{\mathbf Y}\E_{\mathbf X_1} V^*(\mathbf X_1,\mathbf Y)=p .
\end{align*}
The first step uses the upper bound by each conditional mean and the triangle inequality.
The second uses the minimum raised to power $r$, and the last uses independence of the groups at fixed $\mathbf Y$.

Put $v:=\E[T\mid\mathbf X]$ and $G:=\E[(T-v)_+\mid\mathbf X]$.
Since $T,T'$ are independent copies given $\mathbf X$ and $H\leq J$, Lemma~\ref{lem:moment_scalar} gives
\[
 \E h\leq c'\E v+\theta\E G+\mu\E h^r
 \leq c'\E v+\theta\E G+b' ,
\]
where we used $\|h\|_r\leq p\leq z$ and $\mu z^r=b'$.
As in the last calculation of Lemma~\ref{lem:product}, $a\E v\leq u_m+6$ and $a\E G\leq g_m+1/2$, now using the $m-1$ common inputs $\mathbf X$.
Substituting these two inequalities and $a=d+\Delta+6$ proves Eq.~\eqref{eq:moment}.
\end{proof}

\subsection{Three classes of quadruples}
\label{sec:classes}

\begin{definition}[Input sums]\label{def:class:inputs}
In the setting of Definition~\ref{def:uniform:set}, let $X_j$ be independent with law $\mathrm{U}_A$.
For a binary row $v$, set $X_v:=\sum_jv_jX_j$.
Subscripts listing positions denote sums, as in $X_{12}:=X_1+X_2$.
For a row space $W$, let $X_W$ be the tuple for a basis and $p_W$ its law.
\end{definition}

\begin{definition}[Quadruple masses]\label{def:class:masses}
For the sums in Definition~\ref{def:class:inputs}, let $\nu,r$ be the masses of $(X_{12},X_{34},X_{13})$ and $X_{1234}$ at their sampled values, respectively.
Set $m:=(KM)^2$, $x:=Mm\nu$ and $y:=mr/M$.
\end{definition}

\begin{definition}[Class probabilities]\label{def:class:choice}
Given the inputs, choose $D\in\{0,1,2\}$ independently of $\phi$.
With $x,y$ from Definition~\ref{def:class:masses}, use probabilities
\begin{equation}\label{eq:classes}
 w_1:=\frac{2}{x+2},\qquad
 w_0:=(1-w_1)\frac{2y}{1+2y},\qquad
 w_2:=(1-w_1)\frac{1}{1+2y}.
\end{equation}
\end{definition}

\begin{definition}[Class averages]\label{def:class:averages}
For $i\in\{0,1,2\}$ and $D$ from Definition~\ref{def:class:choice}, set
$\pi_i:=\Pr[D=i]$, $q_i:=-\log\pi_i$, $\E_i Z:=\E[1_{\{D=i\}}Z]$,
$\ell_i:=\E_i[-\log w_i]$ and $b_i^*:=\pi_iq_i-\ell_i$.
\end{definition}

\begin{definition}[Flag laws]\label{def:class:laws}
For $f=(W,v)$ with $v\notin W$, put $U:=W+\langle v\rangle$ and $Y:=X_v$.
Let $P$ and $P_i$ be the laws of $Y$ given $X_W$ and given $(X_W,D=i)$, respectively.
At each $X_W$, choose $Q\in\mathcal C_A$ minimizing $\KL(P\Vert Q)$ for the family in Definition~\ref{def:kl_covering}.
\end{definition}

\begin{definition}[Class entropies]\label{def:class:entropy}
With the averages and flags of Definitions~\ref{def:class:averages} and~\ref{def:class:laws}, put
\[
 \mathcal E_i(W):=\E_i[-\log p_W(X_W)-s\dim W],\qquad
 h_{i,f}:=\mathcal E_i(U)-\mathcal E_i(W).
\]
\end{definition}

\begin{definition}[Class penalties]\label{def:class:penalty}
For the laws in Definition~\ref{def:class:laws}, set
$R^\alpha_{i,f}:=2\E_i[-\log(MQ(Y))]$,
$R^\sigma_{i,f}:=2\E_i[-\log P(Y)+\E_\phi\log((\phi P)(\phi(Y)))-e]$
and $R_{i,f}:=(R^\alpha_{i,f}+R^\sigma_{i,f})/2$.
\end{definition}

\begin{lemma}[Optimal reference]\label{lem:class:optimizer}
In Definition~\ref{def:class:laws}, the minimizing masses $(Q(y))_{y\in\supp P}$ are well defined.
\end{lemma}
\begin{proof}
The family $\mathcal C_A$ in Definition~\ref{def:kl_covering} is the image of a compact simplex under convolution with $\mathrm{U}_A$.
It contains $\mathrm{U}_G$, so the minimum is finite and attained by lower semicontinuity of relative entropy.
Two minimizers differing on $\supp P$ would have a feasible midpoint with smaller divergence by strict convexity of $-\log$.
Thus the minimizing masses on $\supp P$ are unique.
\end{proof}

\begin{lemma}[Class symmetry]\label{lem:local}
Permutations preserving $\{1,2,3,4\}$ as a set preserve the class coordinates in Definitions~\ref{def:class:entropy} and~\ref{def:class:penalty}.
\end{lemma}
\begin{proof}
The three sums defining $\nu$ in Definition~\ref{def:class:masses} form a basis of the even sums of the first four inputs.
Each permutation of these inputs preserves the product law and acts invertibly on this tuple, so it preserves the mass at the sampled tuple.
The sum of all four inputs is also preserved.
Thus the probabilities in Eq.~\eqref{eq:classes} are invariant under permutations within the first four positions and within the remaining positions.
Under such relabelling the conditional laws agree, and Lemma~\ref{lem:class:optimizer} gives the same fitted mass at the sampled output.
Hence every class coordinate is invariant.
\end{proof}

\begin{lemma}[Entropy decomposition]\label{lem:class:entropy_sum}
For the diagonal law $\mathrm{U}_A$, $\sum_i\mathcal E_i(W)=\mathcal E(W)$.
\end{lemma}
\begin{proof}
By Definition~\ref{def:class:averages}, $\sum_i\E_i=\E$.
The mean of $-\log p_W(X_W)$ in Definition~\ref{def:class:entropy} is $\mathrm{H}[X_W]$.
Thus $\sum_i\mathcal E_i(W)=\mathrm{H}[X_W]-s\dim W=\mathcal E(W)$ by Definition~\ref{def:row:flag}.
\end{proof}

\begin{lemma}[Entropy increments]\label{lem:class:h_sum}
For the diagonal law $\mathrm{U}_A$, $\sum_i h_{i,f}=h_f$.
\end{lemma}
\begin{proof}
Subtract Lemma~\ref{lem:class:entropy_sum} for $W$ from its instance for $U$.
By Definition~\ref{def:class:entropy}, $\sum_i h_{i,f}=\mathcal E(U)-\mathcal E(W)=h_f$.
\end{proof}

\begin{lemma}[Covering penalties]\label{lem:class:alpha_sum}
For the diagonal law $\mathrm{U}_A$, $\sum_iR^\alpha_{i,f}=R^\alpha_f$.
\end{lemma}
\begin{proof}
At fixed $X_W$, the mean of $-\log Q(Y)$ is $\mathrm{H}[P]+\KL(P\Vert Q)$.
Using $s=\log M$ in Definition~\ref{def:kl_covering}, its excess over $s$ is $\alpha(P)+(\mathrm{H}[P]-s)/2$.
By Lemma~\ref{lem:row:identities}, $\E\mathrm{H}[P]-s=h_f$.
Thus summing Definition~\ref{def:class:penalty} gives $\sum_iR^\alpha_{i,f}=2\alpha(Y\mid X_W)+h_f=R^\alpha_f$, since $\alpha(\mathrm{U}_A)=0$ by Lemma~\ref{lem:kl:uniform}.
\end{proof}

\begin{lemma}[Observation penalties]\label{lem:class:sigma_sum}
For the diagonal law $\mathrm{U}_A$, $\sum_iR^\sigma_{i,f}=R^\sigma_f$.
\end{lemma}
\begin{proof}
Summing Definition~\ref{def:class:penalty} gives $2\E[\mathrm{H}[P]-F(P)-e]$ by the entropy formula for each image law.
By Definition~\ref{def:uniform:penalty}, $2\sigma(\mathrm{U}_A)=2e$.
Hence $\sum_iR^\sigma_{i,f}=2\sigma(Y\mid X_W)-2e+h_f=R^\sigma_f$ by Definition~\ref{def:row:components}.
\end{proof}

\begin{lemma}[Averaged penalties]\label{lem:class:sum}
For the diagonal law $\mathrm{U}_A$, $\sum_iR_{i,f}=R_f$.
\end{lemma}
\begin{proof}
Average Lemmas~\ref{lem:class:alpha_sum} and~\ref{lem:class:sigma_sum}.
By Definition~\ref{def:class:penalty} and Lemma~\ref{lem:row:decomposition} with $\rho=1/2$, this gives $\sum_i R_{i,f}=(R^\alpha_f+R^\sigma_f)/2=R_f$.
\end{proof}

\begin{lemma}[Disjoint supports]\label{lem:class:additive}
If $W_1,W_2$ have disjoint supports, then $\mathcal E_i(W_1+W_2)=\mathcal E_i(W_1)+\mathcal E_i(W_2)$.
\end{lemma}
\begin{proof}
The unconditional masses factor pointwise by independence, and the dimensions add.
Taking logarithms before applying $\E_i$ in Definition~\ref{def:class:entropy} gives the stated sum.
\end{proof}

\begin{lemma}[Output representatives]\label{lem:class:translate}
Adding a row of $W$ to $v$ preserves the class coordinates of $f=(W,v)$.
\end{lemma}
\begin{proof}
The spaces $W,U$ do not change, so $h_{i,f}$ is unchanged.
The output and its law $P$ translate by a vector determined by $X_W$.
Since $\mathcal C_A$ is translation invariant, Lemma~\ref{lem:class:optimizer} makes the fitted mass invariant under this translation.
Precomposing $\phi$ with the translation preserves its law, so the image term in Definition~\ref{def:class:penalty} is unchanged after averaging.
Thus the class penalties are preserved as well.
\end{proof}

\begin{lemma}[Class reductions]\label{lem:class:reductions}
For $f=(W_1+W_2,v)$, if $W_2$ is supported away from $W_1$ and $v$, removing $W_2$ preserves the class flag coordinates.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:class:additive}, the term $\mathcal E_i(W_2)$ cancels in $h_{i,f}$.
Under the product law, $X_{W_2}$ is independent of $(X_{W_1},X_v)$, so removing it leaves $P$ unchanged.
Lemma~\ref{lem:class:optimizer} preserves the fitted mass.
The integrands in Definition~\ref{def:class:penalty} therefore agree pointwise, so their class averages agree without independence given $D=i$.
\end{proof}

\begin{lemma}[One input]\label{lem:class:zero}
For every unit row $e_j$, $\mathcal E_i(\langle e_j\rangle)=0$.
\end{lemma}
\begin{proof}
The unconditional probability of $X_j$ is $1/M$ at every sampled point.
Thus $\mathcal E_i(\langle e_j\rangle)=\pi_i(\log M-s)=0$.
\end{proof}

\begin{lemma}[Unconditioned input]\label{lem:class:singleton}
For every unit row $e_j$ and $\lambda\in\{\alpha,\sigma\}$, $R^\lambda_{i,(0,e_j)}=0$.
\end{lemma}
\begin{proof}
For $\alpha$, the law $\mathrm{U}_A$ is its own optimal reference, so $MQ(X_j)=1$.
For $\sigma$, the expected logarithm of the image mass is constant on $A$ by exchangeability of the random labels.
Its value is $-F(\mathrm{U}_A)=e-s$ by averaging over $A$.
Both integrands in Definition~\ref{def:class:penalty} vanish pointwise, giving $R^\lambda_{i,(0,e_j)}=0$.
\end{proof}

\begin{lemma}[Outside the quadruple]\label{lem:class:outside}
A class coordinate supported outside the first four positions equals $\pi_i$ times its ordinary diagonal value for $\mathrm{U}_A$.
\end{lemma}
\begin{proof}
The inputs used in such a coordinate are independent of $D$ by Eq.~\eqref{eq:classes}.
Thus $\E_i$ on its integrand is $\pi_i\E$.
The ordinary expectations are the sums over the three classes by Lemmas~\ref{lem:class:entropy_sum}, \ref{lem:class:h_sum}, \ref{lem:class:alpha_sum}, \ref{lem:class:sigma_sum} and~\ref{lem:class:sum}, giving the factor $\pi_i$.
\end{proof}

\begin{definition}[Conditional coordinates]\label{def:class:conditional}
Bars denote the coordinates of Definition~\ref{def:row:flag} evaluated under the law given $D=i$, with $t:=s$, $T_0^\alpha:=0$, $T_0^\sigma:=2e$ and $L$ unchanged.
For $\lambda\in\{\alpha,\sigma\}$ set
\[
 b_i(W):=\mathcal E_i(W)-\pi_i\overline{\mathcal E}_i(W),\qquad
 r^\lambda_{i,f}:=R^\lambda_{i,f}-\pi_i\overline R^\lambda_{i,f}.
\]
\end{definition}

\begin{lemma}[Class divergence]\label{lem:class:divergence}
For $b_i$ in Definition~\ref{def:class:conditional}, $b_i(W)=\pi_i\KL(\operatorname{Law}(X_W\mid D=i)\Vert p_W)$.
\end{lemma}
\begin{proof}
Let $p_{W,i}$ be the law of $X_W$ given $D=i$.
The dimension terms cancel in the difference of entropies, leaving $b_i(W)=\E_i\log(p_{W,i}(X_W)/p_W(X_W))=\pi_i\KL(p_{W,i}\Vert p_W)$.
\end{proof}

\begin{lemma}[Monotonicity]\label{lem:class:monotone}
If $W\subseteq U$, then $b_i(W)\leq b_i(U)$.
\end{lemma}
\begin{proof}
The tuple $X_W$ is a linear function of $X_U$.
Data processing in Lemma~\ref{lem:class:divergence} gives $b_i(W)\leq b_i(U)$.
\end{proof}

\begin{lemma}[Full class information]\label{lem:class:saturation}
If $X_W$ determines $w_i$, then $b_i(W)=b_i^*$.
\end{lemma}
\begin{proof}
The likelihood ratio of the input law in class $i$ to the product law is $w_i/\pi_i$.
For $X_W$ the ratio is its conditional expectation given $X_W$ under the product law, hence remains $w_i/\pi_i$.
By Lemma~\ref{lem:class:divergence}, $b_i(W)=\E_i\log(w_i/\pi_i)=\pi_i q_i-\ell_i=b_i^*$, using Definition~\ref{def:class:averages}.
\end{proof}

\begin{lemma}[Divergence bounds]\label{lem:class:range}
For every row space $W$, $0\leq b_i(W)\leq b_i^*$.
\end{lemma}
\begin{proof}
Enlarge $W$ to the full space on its support and the first four positions.
This tuple determines $w_i$ by Eq.~\eqref{eq:classes}, so its divergence is $b_i^*$ by Lemma~\ref{lem:class:saturation}.
The zero space has divergence zero.
Applying Lemma~\ref{lem:class:monotone} to both inclusions gives $0\leq b_i(W)\leq b_i^*$.
\end{proof}

\begin{lemma}[Penalty discrepancy]\label{lem:class:discrepancy}
For every flag in Definition~\ref{def:class:laws},
\begin{equation}\label{eq:discrepancy}
 0\leq r^\lambda_{i,f}\leq 2(b_i(U)-b_i(W))\qquad(\lambda\in\{\alpha,\sigma\}).
\end{equation}
\end{lemma}
\begin{proof}
By the divergence formula in Lemma~\ref{lem:class:divergence} and the chain rule, $b_i(U)-b_i(W)$ equals the average of $\KL(P_i\Vert P)$ over $X_W$ in class $i$, multiplied by $\pi_i$.

Fix $X_W$ in this class.
For $\sigma$ the contribution to the discrepancy before weighting by the class probability is
\[
 2\KL(P_i\Vert P)-2\E_\phi\KL(\phi P_i\Vert\phi P).
\]
This lies between zero and $2\KL(P_i\Vert P)$ by data processing.
For $\alpha$, take $Q_i$ minimizing the divergence from $P_i$.
The discrepancy at the same conditioning value is $2\E_{Y\sim P_i}\log(Q_i(Y)/Q(Y))$.
It is nonnegative by optimality of $Q_i$.
Differentiating the cross entropy of $P$ against $(1-u)Q+uQ_i$ at $u=0$ from the right gives
\[
 \sum_{y:P(y)>0} P(y)Q_i(y)/Q(y)\leq1
\]
by optimality of $Q$.
Thus
\[
 \E_{Y\sim P_i}\log\frac{Q_i(Y)}{Q(Y)}-\KL(P_i\Vert P)
 \leq\log\sum_{y:P_i(y)>0}\frac{P(y)Q_i(y)}{Q(y)}\leq0.
\]
The first step uses Jensen's inequality and the last uses the derivative bound.
Averaging proves Eq.~\eqref{eq:discrepancy}.
\end{proof}

\begin{definition}[Conditional comparisons]\label{def:class:rows}
Under $D=i$ for $i=0,1,2$, use the barred coordinates of Definition~\ref{def:class:conditional}.
Take the four-term difference of Lemma~\ref{lem:basic_rows}, the conditioning rows of Lemma~\ref{lem:row:conditioning}, case 1 of Lemma~\ref{lem:quotient_rows} and the rows of Lemmas~\ref{lem:row:auxquot}, \ref{lem:projected} and~\ref{lem:observed}.
\end{definition}

\begin{lemma}[Conditional entropy]\label{lem:class:rows}
The four-term entropy difference in Definition~\ref{def:class:rows} is nonnegative.
\end{lemma}
\begin{proof}
The intersection tuple is a common function of the two tuples, which together determine the tuple on the sum space and conversely.
The dimension terms cancel.
The difference is therefore the conditional mutual information of the two tuples given the intersection tuple under $D=i$, hence is nonnegative.
\end{proof}

\begin{lemma}[Conditional penalties]\label{lem:class:further}
If $f$ further conditions $g$ in Definition~\ref{def:class:rows},
$0\leq\overline R^\lambda_{i,g}-\overline R^\lambda_{i,f}\leq2(\overline h_{i,g}-\overline h_{i,f})$ for $\lambda=\alpha,\sigma$.
\end{lemma}
\begin{proof}
The penalties $\alpha,\sigma$ are two-sided-admissible by Lemmas~\ref{lem:kl:admissible} and~\ref{lem:row:sigma}.
Under $D=i$ the later tuple still determines the earlier tuple and the translation of the output.
The offsets $T_0^\lambda$ and $s$ cancel in the differences.
Thus Eq.~\eqref{eq:core_conditioning} of Lemma~\ref{lem:class:conditioning} places the penalty difference between zero and twice the entropy difference.
\end{proof}

\begin{lemma}[Conditional quotient]\label{lem:class:quotient}
The primary quotient row in Definition~\ref{def:class:rows} is nonnegative.
\end{lemma}
\begin{proof}
In the law given $D=i$, condition on the base tuple of the two-dimensional quotient.
Choose representatives of two nonzero classes and their sum for the third to obtain a cyclic triple.
Apply Lemma~\ref{lem:inverse:cyclic} to this triple and average.
As in case 1 of Lemma~\ref{lem:quotient_rows}, the entropy offsets cancel in the two information quantities.
For the flag $f=(W,v)$ the penalty term is
\[
 \overline R_{i,f}-\overline h_{i,f}-L
 =2\tau(X_v\mid X_W,D=i)-M_\tau
\]
since $(T_0^\alpha+T_0^\sigma)/2=e$ and $L=M_\tau-e$.
Thus the averaged cyclic inequality gives the nonnegative primary row.
\end{proof}

\begin{lemma}[Conditional auxiliary quotient]\label{lem:class:auxiliary}
The auxiliary quotient row in Definition~\ref{def:class:rows} is nonnegative.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:inverse:scale} gives $\mathsf H_\tau(B_\star,1)$.
At each base value in the law given $D=i$, apply Lemma~\ref{lem:tilted} to the cyclic triple in the proof of Lemma~\ref{lem:class:quotient}.
The entropy corrections in Lemma~\ref{lem:row:auxquot} use only the chain rule.
They give the barred values of $\Gamma',\Omega',\Xi'$ after averaging.
The penalty offset cancels as in Lemma~\ref{lem:class:quotient}, giving a nonnegative auxiliary row.
\end{proof}

\begin{lemma}[Conditional observation]\label{lem:class:projected}
The submodularity row for $D_y$ in Definition~\ref{def:class:rows} is nonnegative.
\end{lemma}
\begin{proof}
Use the same fresh observation $O:=(\phi,\phi(X_y))$ in all four terms.
As in Lemma~\ref{lem:projected}, the chain rule and $T_0^\sigma=2e$ give the barred value
\[
 \overline D_y(W)=\mathrm{H}[X_W\mid O,D=i]-s\dim W+\E_\phi\mathrm{H}[\phi(X_y)\mid D=i]-s+e,
\]
where the image entropy is taken at fixed $\phi$.
The image entropy and the offset $-s+e$ are independent of $W$.
The argument of Lemma~\ref{lem:class:rows} at each value of $O$ gives nonnegativity after averaging.
\end{proof}

\begin{lemma}[Conditional observed quotient]\label{lem:class:observed}
Every observed quotient row in Definition~\ref{def:class:rows} is nonnegative.
\end{lemma}
\begin{proof}
Condition also on the observation $O$ in the proof of Lemma~\ref{lem:class:projected}.
Apply Lemma~\ref{lem:inverse:cyclic} as in Lemma~\ref{lem:class:quotient}.
The terms independent of $W$ in $\overline D_y(W)$ cancel, giving the barred $x_*,s_*,h_*$ of Definition~\ref{def:row:observed}.
Revealing $O$ and then $X_y$ gives the two upper bounds for each posterior penalty as in Lemma~\ref{lem:observed}, by Eq.~\eqref{eq:core_conditioning}.
After $X_y$ is revealed, $O$ adds only the independent function.
The penalty $\sigma$ uses a fresh function on each conditional law.
Hence every choice in Definition~\ref{def:row:bounds} gives a nonnegative row without assuming independence among inputs given $D=i$.
\end{proof}

\begin{definition}[Flag errors]\label{def:class:flag}
For a flag $f=(W,v)$ of Definition~\ref{def:class:laws}, let $\epsilon_{i,f}:=R^\sigma_{i,f}-R^\alpha_{i,f}$.
Call $f$ a unit flag if $v+W$ contains a unit row and a free flag if some position of $v$ does not occur in $W$.
\end{definition}

\begin{lemma}[Unit covering penalty]\label{lem:class:unit_alpha}
For every unit flag in Definition~\ref{def:class:flag}, $R^\alpha_{i,f}=0$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:class:translate}, we may take a unit representative.
Thus $P$ is supported on a translate of $A$ at each conditioning value.
The uniform law there is an optimal reference, since all feasible references have point masses at most $1/M$.
Hence $R^\alpha_{i,f}=0$ by Definition~\ref{def:class:penalty}.
\end{proof}

\begin{lemma}[Unit observation penalty]\label{lem:class:unit_sigma}
For every unit flag in Definition~\ref{def:class:flag}, $R^\sigma_{i,f}=\epsilon_{i,f}$.
\end{lemma}
\begin{proof}
Substituting Lemma~\ref{lem:class:unit_alpha} into the definition of $\epsilon_{i,f}$ gives $R^\sigma_{i,f}=\epsilon_{i,f}$.
\end{proof}

\begin{lemma}[Unit flag error]\label{lem:special}
For every unit flag in Definition~\ref{def:class:flag}, $-2\pi_i e\leq\epsilon_{i,f}\leq2b_i^*$.
\end{lemma}
\begin{proof}
The logarithm of the ratio of the image mass to the original mass is nonnegative.
Also $\mathrm{H}[P]-F(P)$ is concave in $P$, since at each fixed function the entropy loss is a conditional entropy.
The independent labels make the entropy loss invariant under permutations of the support.
On laws supported on at most $M$ points it is therefore at most its value $e$ on a uniform set of size $M$, by averaging over permutations.
This applies to $P_i$ as well, since its support is contained in that of $P$.
It follows that $R^\sigma_{i,f}\geq-2\pi_i e$ and $\overline R^\sigma_{i,f}\leq0$.
Lemma~\ref{lem:class:discrepancy} and the bounds of Lemma~\ref{lem:class:range} give $R^\sigma_{i,f}\leq2b_i^*$.
Lemma~\ref{lem:class:unit_sigma} now gives $-2\pi_i e\leq\epsilon_{i,f}\leq2b_i^*$.
\end{proof}

\begin{lemma}[Free covering penalty]\label{lem:class:free_alpha}
For every free flag in Definition~\ref{def:class:flag}, $R^\alpha_{i,f}=2h_{i,f}$.
\end{lemma}
\begin{proof}
Under the product law the input absent from $W$ makes $P$ a convolution with $\mathrm{U}_A$, so $P$ is its own optimal reference.
Hence $R^\alpha_{i,f}=2\E_i[-\log P(Y)-s]=2h_{i,f}$ by Definitions~\ref{def:class:penalty} and~\ref{def:class:entropy}.
\end{proof}

\begin{lemma}[Free observation penalty]\label{lem:class:free_sigma}
For every free flag in Definition~\ref{def:class:flag}, $R^\sigma_{i,f}=2h_{i,f}+\epsilon_{i,f}$.
\end{lemma}
\begin{proof}
Add $\epsilon_{i,f}$ from Definition~\ref{def:class:flag} to both sides of Lemma~\ref{lem:class:free_alpha} to obtain $R^\sigma_{i,f}=2h_{i,f}+\epsilon_{i,f}$.
\end{proof}

\begin{lemma}[Free flag error]\label{lem:class:free}
For every free flag in Definition~\ref{def:class:flag}, $-2(\pi_i e+b_i^*)\leq\epsilon_{i,f}\leq2\pi_i(\eta-e)$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:class:free_sigma} and Definition~\ref{def:class:penalty},
\[
 \epsilon_{i,f}/2=\pi_i(s-e)+\E_i\E_\phi\log((\phi P)(\phi(Y))).
\]
At fixed $X_W$ and $\phi$ the average negative logarithm for the class law and the reference $\phi P$ equals the entropy of $\phi P_i$ plus its divergence to $\phi P$.
The entropy is at most $\log N$.
By data processing and the chain rule in the proof of Lemma~\ref{lem:class:discrepancy}, the class-weighted divergence is at most $b_i(U)-b_i(W)$, hence at most $b_i^*$ by Lemma~\ref{lem:class:range}.
Since $N/M\leq1$ by Lemma~\ref{lem:dyadic:ratio}, we have $\log N\leq s$ and therefore $\epsilon_{i,f}\geq-2(\pi_i e+b_i^*)$.

At fixed $Y=y$ the expected image mass over $\phi$ is at most $P(y)+1/N\leq 1/M+1/N\leq 3/M$.
Jensen's inequality and $\eta=\log 3$ give $\epsilon_{i,f}\leq2\pi_i(\eta-e)$.
\end{proof}

\begin{definition}[Pair deviations]\label{def:class:pair}
For distinct $a,b$, of which $\ell$ are among the first four positions, put $W_{ab}:=\langle e_a+e_b\rangle$ and $\delta_{i,\ell}:=\mathcal E_i(W_{ab})-\pi_i d$.
For real $\beta_{i,\ell}$ put $b_\ell:=\max_i\beta_{i,\ell}-\min_i\beta_{i,\ell}$ and $b:=b_1+b_2$.
\end{definition}

\begin{lemma}[Pair symmetry]\label{lem:class:pair_symmetry}
The deviations in Definition~\ref{def:class:pair} depend only on $i,\ell$.
\end{lemma}
\begin{proof}
A permutation preserving the first four positions as a set takes any pair with the given $\ell$ to any other such pair.
Lemma~\ref{lem:local} therefore gives equal deviations.
\end{proof}

\begin{lemma}[Outside pairs]\label{lem:class:outside_pair}
In Definition~\ref{def:class:pair}, $\delta_{i,0}=0$.
\end{lemma}
\begin{proof}
For $\ell=0$, Lemma~\ref{lem:class:outside} gives $\mathcal E_i(W_{ab})=\pi_i d$ since $\mathrm{H}[X_{ab}]-s=d$.
Thus $\delta_{i,0}=0$.
\end{proof}

\begin{lemma}[Centred deviations]\label{lem:class:centred}
In Definition~\ref{def:class:pair}, $\sum_i\delta_{i,\ell}=0$ for each $\ell$.
\end{lemma}
\begin{proof}
For $\ell=0$ apply Lemma~\ref{lem:class:outside_pair}.
For $\ell=1,2$, Lemma~\ref{lem:class:entropy_sum} gives $\sum_i\mathcal E_i(W_{ab})=\mathrm{H}[X_{ab}]-s=d$.
Since $\sum_i\pi_i=1$, we obtain $\sum_i\delta_{i,\ell}=d-d=0$.
\end{proof}

\begin{lemma}[Weighted deviations]\label{lem:class:weighted}
In Definition~\ref{def:class:pair}, if $d_0>0$ and $d_0\geq3b$,
\begin{equation}\label{eq:pair}
 \sum_{i=0}^2\sum_{\ell=1}^2\beta_{i,\ell}\delta_{i,\ell}\leq d_0\Delta+b^2/(9.5d_0).
\end{equation}
\end{lemma}
\begin{proof}
Use two disjoint sums for each $\ell$.
Put
\[
 (Y_1,Z_1):=(X_{15},X_{26}),\qquad (Y_2,Z_2):=(X_{12},X_{34}).
\]
Let $p$ be the common marginal law of the sums and $J_\ell:=-\tfrac12\log(p(Y_\ell)p(Z_\ell))-s-k$.
By Lemma~\ref{lem:class:pair_symmetry} the two sums give the same class deviation.
Thus $\delta_{i,\ell}=\E_i J_\ell+\pi_i\Delta$.
We have $\E J_\ell=-\Delta$ and $\E 2^{2J_\ell}\leq1$ by independence and the support bound.
Suppose $b>0$.
For each $b_\ell>0$ put
\[
 B_\ell:=(\beta_{D,\ell}-\E\beta_{D,\ell})/b_\ell,\qquad
 w:=1+(b/d_0)B_\ell.
\]
Then $\E B_\ell=0$, $|B_\ell|\leq1$ and $\E B_\ell^2\leq1/4$ by bounding the second moment about the midpoint of its range.
In particular $w>0$ and $\E w=1$.
Applying Jensen's inequality to $2^{2J_\ell}/w$ with density $w$ gives
\[
 -\Delta+\frac{b}{d_0b_\ell}\sum_i\beta_{i,\ell}\delta_{i,\ell}
 =\E[wJ_\ell]\leq\tfrac12\E[w\log w]\leq\frac{7\E[(w-1)^2]}{24\ln 2}
 \leq\frac{b^2}{9.5d_0^2}.
\]
For the second inequality, put $x:=w-1\geq-1/3$.
Taylor's formula gives
\[
 w\ln w-x=x^2\int_0^1\frac{1-t}{1+tx}\mathrm{d}t
 \leq x^2\int_0^1(1-t)(1+t/2)\mathrm{d}t=7x^2/12,
\]
since $(1-t/3)(1+t/2)\geq1$ on $[0,1]$.
The last inequality uses $\ln 2>0.693$ and $\E B_\ell^2\leq1/4$.
Average with weights $b_\ell/b$ and multiply by $d_0$.
An index with $b_\ell=0$ contributes zero by Lemma~\ref{lem:class:centred}, which also covers $b=0$.
\end{proof}

\begin{lemma}[Ordinary covering penalty]\label{lem:class:alpha_floor}
For each ordinary diagonal flag with input law $\mathrm{U}_A$, $R^\alpha_f\geq0$.
\end{lemma}
\begin{proof}
For $Q$ from Definition~\ref{def:class:laws}, $Q\leq1/M$ pointwise.
Thus $R^\alpha_f=2\E[-\log(MQ(Y))]\geq0$ by Lemma~\ref{lem:class:alpha_sum}.
\end{proof}

\begin{lemma}[Observation bound]\label{lem:class:floor}
For each ordinary diagonal flag with input law $\mathrm{U}_A$,
\begin{equation}\label{eq:floor}
 R^\sigma_f\geq 2h_f-2(e-s+\log N).
\end{equation}
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:class:sigma_sum}, $R^\sigma_f/2=h_f+s-\E F(P)-e$.
Since $F(P)\leq\log N$, we obtain Eq.~\eqref{eq:floor}.
\end{proof}

\begin{lemma}[Penalty order]\label{lem:class:order}
For each ordinary diagonal flag with input law $\mathrm{U}_A$,
\begin{equation}\label{eq:order}
 R^\alpha_f-R^\sigma_f\geq-2(\eta-e).
\end{equation}
\end{lemma}
\begin{proof}
At each value of the conditioning tuple, Jensen's inequality first over $\phi$ and then over $Y$ gives
\begin{align*}
 \E_{Y,\phi}\log\frac{MQ(Y)(\phi P)(\phi(Y))}{P(Y)}
 &\leq\E_Y\log(MQ(Y)+\frac{M Q(Y)}{N P(Y)})\\
 &\leq\log(1+M/N)\leq\eta,
\end{align*}
where the first step uses $\E_\phi(\phi P)(\phi(y))\leq P(y)+1/N$ and the second uses $\sum_{y:P(y)>0}Q(y)\leq1$. The last step uses $M/N<2$.
Averaging proves Eq.~\eqref{eq:order}.
\end{proof}

\begin{lemma}[Seven inputs]\label{lem:class:seven}
For the space $W_7$ of differences on the first seven inputs,
\begin{equation}\label{eq:seven}
 u_7-A_8-\tfrac14(\mathcal E_1(W_7)-\pi_1R_7)\geq -1/8.
\end{equation}
\end{lemma}
\begin{proof}
$\mathcal E_1(W_7)-\pi_1R_7=\E[w_1(\mathcal R_7-R_7)]$ by Eq.~\eqref{eq:classes}.
Apply Eq.~\eqref{eq:replace} of Lemma~\ref{lem:replacement} with $m=7$, $r=4$ and $w=w_1$.
Since $\mathrm{Var}(w_1)\leq1/4$, division by four gives Eq.~\eqref{eq:seven}.
\end{proof}

\begin{definition}[Pair masses]\label{def:class:tail}
Let $p,p'$ be the masses of $(X_{12},X_{34})$ and $(X_{13},X_{24})$ at their sampled values.
With $m$ from Definition~\ref{def:class:masses}, set $z:=mp$, $z':=mp'$, $\log^+t:=(\log t)_+$ and $\Lambda:=\E\log^+(1/z)$.
\end{definition}

\begin{definition}[Comparison given two sums]\label{def:class:sign}
Let $f$ give $X_{13}$ conditioned on $(X_{12},X_{34})$ with conditioning space $W$.
Set $S_1:=2h_{1,f}-R^\sigma_{1,f}$ and $S_i:=4\pi_i d-2\mathcal E_i(W)-R^\sigma_{i,f}$ for $i=0,2$.
For $c_i\geq0$, let $\widehat c:=\max_i c_i$.
\end{definition}

\begin{lemma}[Two sums]\label{lem:sign}
For $S_i,c_i$ from Definition~\ref{def:class:sign},
\begin{equation}\label{eq:cost_sign}
 -\tfrac12\sum_i c_i S_i\leq \widehat c(2\Delta+\Lambda)+c_1\pi_1+\sum_i c_i(\ell_i-\pi_i e).
\end{equation}
\end{lemma}
\begin{proof}
For $f$ the conditional probability is $\nu/p$.
Since the mean image mass is at most $\nu/p+1/N$, Jensen's inequality gives
\[
 R^\sigma_{i,f}/2\leq\E_i[\log(1+2z/x)-e].
\]
We have $\mathcal E_i(W)=2\pi_i k-\E_i\log z$ and $h_{i,f}=\E_i\log(z/x)$.
It follows that
\[
 -\tfrac12 S_i\leq
 \begin{cases}
 \E_i[\log(2+x/z)-e]&i=1,\\
 2\pi_i\Delta+\E_i[\log(1/z+2/x)-e]&i=0,2.
 \end{cases}
\]
By Eq.~\eqref{eq:classes}, $2+x/z\leq(2/w_1)\max\{1,1/z\}$ and $1/z+2/x\leq(1/w_i)\max\{1,1/z\}$ for $i=0,2$.
By Definition~\ref{def:class:tail}, $\E\log^+(1/z)=\Lambda$.
Multiplying by $c_i$ and adding gives Eq.~\eqref{eq:cost_sign}.
\end{proof}

\begin{definition}[Comparison given the total]\label{def:class:total}
Let $g$ give $X_{12}$ conditioned on $X_{1234}$.
Set $T_2:=-R^\sigma_{2,g}$ and $T_i:=2h_{i,g}-R^\sigma_{i,g}$ for $i=0,1$.
For $a_i\geq0$, put $B(a):=2a_0\Delta+0.531a_1+(a_0+\max\{a_1,a_2\})\Lambda$.
\end{definition}

\begin{lemma}[Total sum]\label{lem:class:total}
For $T_i,a_i$ from Definition~\ref{def:class:total},
\begin{equation}\label{eq:cost_total}
 -\tfrac12\sum_i a_i T_i\leq B(a)+a_0\pi_0+a_1\pi_1+\sum_i a_i(\ell_i-\pi_i e).
\end{equation}
\end{lemma}
\begin{proof}
For $g$ the conditional probability is $p/r$.
As in Lemma~\ref{lem:sign},
\[
 -\tfrac12 T_i\leq
 \begin{cases}
 \E_i[\log(2+z/y)-e]&i=0,1,\\
 \E_i[\log(1+2y/z)-e]&i=2.
 \end{cases}
\]
Put $\Theta:=pp'/(\nu r)$.
We have $\E\Theta\leq1$.
Indeed the two pairs with masses $p,p'$ have the same total $X_{1234}$, and together they determine and are determined by the tuple of mass $\nu$.
At each total of positive mass $r$, summing $pp'/r$ over all pairs of pairs with that total gives $r^2/r=r$.
Restricting to tuples with $\nu>0$ and summing over totals proves the bound.

Using $z/y=x\Theta/z'$ and Eq.~\eqref{eq:classes}, we have
\begin{align*}
 2+z/y&\leq(2/w_0)\max\{1,z\},\\
 2+z/y&\leq(2/w_1)\max\{1,\Theta\}\max\{1,1/z'\},\\
 1+2y/z&\leq(1/w_2)\max\{1,1/z\}.
\end{align*}
Now $\E\log^+z=2\Delta+\E\log^+(1/z)$ by independence of the two sums defining $p$.
Also $\E\log^+\Theta\leq0.531$ by $\log^+t\leq0.531t$ and $\E_1\log^+(1/z')=\E_1\log^+(1/z)$ by symmetry.
Thus
\[
 a_1\E_1\log^+(1/z')+a_2\E_2\log^+(1/z)\leq\Lambda\max\{a_1,a_2\}.
\]
Substitution proves Eq.~\eqref{eq:cost_total}.
\end{proof}

\begin{lemma}[Lower tail]\label{lem:tails}
For $\Lambda$ from Definition~\ref{def:class:tail}, $r\geq0$ and $v>0$, we have $r\Lambda\leq v\Delta+2r^2/(5.54v)$.
\end{lemma}
\begin{proof}
For $r=0$ the claim follows from $\Delta\geq0$.
Suppose $r>0$.
Let $t:=2r/v$, $Z:=-\log z$ and $w:=1+t1_{\{Z>0\}}$.
The pair sums are independent, so $\E Z=-2\Delta$.
Also $\E 2^Z\leq1$ by the support bound.
We have
\[
 -2\Delta+t\Lambda
 =\E[wZ]\leq \E[w\log w]-(\E w)\log(\E w)
 \leq \frac{t^2}{8\ln 2}\leq \frac{t^2}{5.54},
\]
where the first inequality applies Jensen's inequality to $2^Z/w$ with density $w/\E w$.
For the second inequality use the tangent to $x\ln x$ at $\E w$ with quadratic error at most $(x-\E w)^2/2$, since $w\geq1$, and $\E(w-\E w)^2\leq t^2/4$.
The last step uses $\ln 2>0.693$.
Multiplying by $r/t$ gives the claim.
\end{proof}

\subsection{Shared inputs in the three classes}
\label{sec:shared_inputs}

\begin{definition}[Shared inputs]\label{def:class:shared}
For $m\in\{3,4\}$, $0\leq j\leq m$ and $i=0,1,2$, use $g_m$ from Definition~\ref{def:replacement:increments} and $w_i$ from Eq.~\eqref{eq:classes}. Omitting empty lists, put
\[
 C_{m,j,i}:=\E[w_i(\mathcal R_m(X_1,\ldots,X_j,X_5,\ldots,X_{4+m-j})-R_m)] .
\]
\end{definition}

\begin{lemma}[Exponential tail]\label{lem:class:increment_moment}
For either $U$ or $U'$ in Definition~\ref{def:replacement:increments} with $m=3,4$,
\begin{equation}\label{eq:increment_tail}
 \E 2^{U-k}\leq1.
\end{equation}
\end{lemma}
\begin{proof}
Let $g$ be the law of $Y$ given $W_{m-1}$.
Then $U=-\log(Mg(Y))$, and $U'$ has the same law by symmetry.
Thus $\E 2^{U-k}=\E|\supp g|/(KM)\leq1$ by the support bound.
\end{proof}

\begin{lemma}[Increment tails]\label{lem:class:increment_tail}
For either $U$ or $U'$ in Definition~\ref{def:replacement:increments} with $m=3,4$, $\E(U-k)_+\leq0.531$.
\end{lemma}
\begin{proof}
Apply $\log^+t\leq0.531t$ from the proof of Lemma~\ref{lem:loss:log} at $t=2^{U-k}$.
Lemma~\ref{lem:class:increment_moment} gives $\E(U-k)_+\leq0.531\E 2^{U-k}\leq0.531$.
\end{proof}

\begin{lemma}[Two shared increments]\label{lem:increment_covariance}
For the covariances in Definition~\ref{def:class:shared} and $0\leq t\leq1/2$,
\begin{equation}\label{eq:increment_covariance}
 (1-2t)g_3+t^2 d-C_{3,3,1}+C_{3,2,1}
 \geq-t^2\Delta-1.531 .
\end{equation}
\end{lemma}
\begin{proof}
Use $U,U'$ from Definition~\ref{def:replacement:increments} with $m=3$ and put $\mathbf X:=(X_1,X_2)$.
Given $\mathbf X$, these are independent copies.
Replacing the third input by $X_5$ in $\mathcal R_3$ and using the symmetry of $w_1$ in $X_3,X_4$ gives
\[
 C_{3,3,1}-C_{3,2,1}=\E[w_1((U+U')/2-\E[U\mid\mathbf X])].
\]

By Lemma~\ref{lem:class:increment_tail}, clipping both increments at $k$ in the centred expression costs at most $0.531$ for an upper bound, since $0\leq w_1\leq1$.

For $0\leq y\leq k$ put $p_y:=\Pr[U>y\mid\mathbf X]$ and $q_y:=p_y(1-p_y)$.
Given $\mathbf X$, the mean positive part of $(1_{\{U>y\}}+1_{\{U'>y\}})/2-p_y$ is
\[
 q_y\max\{p_y,1-p_y\}\leq q_y-q_y^2\leq(1-2t)q_y+t^2 .
\]
For the equality sum the three possible outcomes.
The first inequality uses $\min\{p_y,1-p_y\}\geq q_y$ and the second uses $(q_y-t)^2\geq0$.
This bounds the conditional mean after multiplication by $w_1$.
We have
\[
 \int_0^k\E q_y\mathrm{d}y\leq\tfrac12\E|U-U'|\leq g_3+1,
\]
where the first step integrates the probability of $U>y\geq U'$ and the last uses Eq.~\eqref{eq:common_reference} and $D(x)\geq |x|-1$.
Integrating the bound for the centred indicators now gives
\[
 C_{3,3,1}-C_{3,2,1}\leq0.531+(1-2t)(g_3+1)+t^2k .
\]
Using $k=d+\Delta$ proves Eq.~\eqref{eq:increment_covariance}.
\end{proof}

\begin{definition}[Covariance coefficients]\label{def:class:projection}
For $m,i$ as in Definition~\ref{def:class:shared} and $1\leq j\leq m$ put
\[
 a_j^*:=\sum_{b=1}^j(-1)^{j-b}\binom jb C_{m,b,i},\qquad
 d_j^*:=\frac{\lfloor1000\sqrt{\binom4j\binom{m-1}{j-1}}\rfloor}{1000}.
\]
\end{definition}

\begin{lemma}[Orthogonal components]\label{lem:projection}
In Definition~\ref{def:class:projection}, for $\lambda>0$ and signs $\epsilon_j=\pm1$,
\begin{equation}\label{eq:projection}
 \lambda g_m+\frac{d}{16\lambda}-\sum_{j=1}^m\epsilon_j d_j^*a_j^*
 \geq-\frac{\Delta}{16\lambda}-2\lambda-\frac1{16\lambda}.
\end{equation}
\end{lemma}
\begin{proof}
For a function $f$ of a finite list of independent inputs and a subset $S$ of their positions, set
\[
 f_S:=\sum_{T\subseteq S}(-1)^{|S|-|T|}\E[f\mid (X_j)_{j\in T}].
\]
Then $f=\sum_S f_S$ by cancellation.
Each component for nonempty $S$ has mean zero upon averaging over any one of its inputs, since the terms with and without that position cancel in pairs.
Thus components for different subsets are orthogonal, including components of two different functions on a common list of independent inputs.

Apply this to $w_i$ and $\mathcal R_m$. For $j=0$, independence gives $C_{m,0,i}=0$.
Both functions are symmetric in their respective inputs.
Let $\alpha_j,\beta_j$ denote the respective norms in $L^2$ of a component on $j$ positions, and let $a_j$ be the mean product of the two such components when computed on the same $j$ inputs.
When the original functions share $b$ inputs, only nonempty subsets of these inputs contribute to the covariance.
Thus
\[
 C_{m,b,i}=\sum_{j=1}^b\binom bj a_j,\qquad a_j=a_j^*,
\]
where the last step follows by binomial inversion.
Orthogonality gives
\[
 \sum_{j=1}^4\binom4j\alpha_j^2=\mathrm{Var}(w_i)\leq1/4,\qquad
 \sum_{j=1}^m\binom{m-1}{j-1}\beta_j^2=\tfrac12\E(U-U')^2 .
\]
For the second identity, replace the last input of $\mathcal R_m$ by an independent copy.
The difference is $U-U'$.
Components not using this input cancel.
The remaining components and their replacements correspond to distinct subsets after including the new position.
By Cauchy--Schwarz, first for each $a_j$ and then for the sum,
\[
 \sum_{j=1}^m\epsilon_j d_j^* a_j^*\leq
 \sum_{j=1}^m\sqrt{\binom4j\binom{m-1}{j-1}}\alpha_j\beta_j
 \leq\tfrac12\sqrt{\E(U-U')^2/2}.
\]

Put $Z:=|U-U'|$ and $V:=(Z-k)_+$.
We have $\E Z\leq 2g_m+2$ by Eq.~\eqref{eq:common_reference}.
Since $U,U'\geq0$, Eq.~\eqref{eq:increment_tail} gives $\E 2^{Z-k}\leq2$.
Thus $\E V\leq1.062$ and $\E V^2\leq3$, using
\[
 t_+^2\leq\frac{4}{(\exp(1)\ln 2)^2}2^t\leq1.5\cdot 2^t
\]
by differentiation.
It follows that
\[
 \tfrac12\E Z^2\leq\tfrac12\E(k Z+k V+V^2)
 \leq k(g_m+1)+0.531k+1.5\leq(k+1)(g_m+2).
\]
Finally $\sqrt{(k+1)(g_m+2)}/2\leq\lambda(g_m+2)+(k+1)/(16\lambda)$ by the arithmetic and geometric mean inequality.
Using $k=d+\Delta$ proves Eq.~\eqref{eq:projection}.
\end{proof}

\section{Proof of the Upper Bound}
\label{sec:proofs}

We combine the inequalities from Sections~\ref{sec:ensemble_inequalities} and~\ref{sec:uniform_estimates} to bound the subgroup minimum.
A largest slice of the set then gives the required cover.

\subsection{Rows for the covering comparisons}
\label{sec:covering_data}

\begin{definition}[Covering parameters]\label{def:cover:interval}
Fix $[t_-,t_+]$ from Definition~\ref{def:cutpoints} and use Definitions~\ref{def:uniform:set}--\ref{def:uniform:increments}.
For $t_+<1$ set $c:=c(t_+)$ and $\kappa:=\kappa(t_+)$ as in Definition~\ref{def:scalar:exchange}.
For $t_+=1$ set $c:=0$, $\kappa:=0$ and omit $\mathrm{Z2}$ and $\mathrm{H1}$.
\end{definition}

\begin{lemma}[Profile rows]\label{lem:cover:profile}
For $L\geq3.86308295d$, the $\mathrm F$ rows of Definition~\ref{def:params:lengths} are nonnegative.
\end{lemma}
\begin{proof}
Use the profile and shift of Definitions~\ref{def:resample:profile} and~\ref{def:resample:shift} at $P=\mathrm{U}_A$.

The types $\mathrm{F1},\ldots,\mathrm{F5}$ use the length $m$.
In order they give $2R_m-R_{m-1}-R_{m+1}$, $m u_m-I_m$,
the right side of Eq.~\eqref{eq:resample} minus $L$,
$R_m+B_\star I_m-L$ and $I_m$.
For $\mathrm{F3}$ the length is followed by $j$ and the index of
the chosen primary pair.
The types $\mathrm{F6},\mathrm{F7}$ give $d$ and $L-td$,
respectively, with $0<t\leq3.86308295$ in the latter.
The first four expressions are nonnegative by Lemmas~\ref{lem:resample:concavity}, \ref{lem:resample:deletion}, \ref{lem:resample} and~\ref{lem:resample:posterior}, respectively.
The fifth and sixth are nonnegative by nonnegativity of mutual information and $d$.
The last is nonnegative since $t\leq3.86308295$ and $d\geq0$.
The prescribed list omits $\mathrm{F4},\mathrm{F5}$.
Multiplication by $\pi_i$ preserves each inequality.
\end{proof}

\begin{lemma}[Endpoint rows]\label{lem:cover:endpoints}
Each allowed $\mathrm Z$ entry determines a rational row for the interval of Definition~\ref{def:cover:interval}.
\end{lemma}
\begin{proof}
Use the lengths in Definition~\ref{def:params:endpoints} and the flags in Definitions~\ref{def:flags:cover} and~\ref{def:flags:more}.

The type $\mathrm{Z1}$ gives $Z_4-t_-d$ with the indicated lower
endpoint $t_-$.
For $t_+<1$ and $n\geq6$ the type $\mathrm{Z2}$ gives $c u_{n-3}+\kappa(u_{n-3}-A_{n-2})-Z_n$
with $c:=c(t_+)$ and $\kappa:=\kappa(t_+)$ from Definition~\ref{def:scalar:exchange}.
The type $\mathrm{Z3}$ has entry $n\geq4$ and gives $u_{n-1}-A_n$.
For $\mathrm{Z4},\mathrm{Z5},\mathrm{Z6}$ the entry is a flag $f$,
giving $R_f^\alpha-R_f^\sigma$, $R_f^\alpha$ and
$R_f^\sigma-2h_f$, respectively.
Multiply these six types by $\pi_i$.
The type $\mathrm{Z7}$ gives the left side of Eq.~\eqref{eq:seven}
in class one without the factor $\pi_1$.

The endpoint coefficients from Lemmas~\ref{lem:loss:four} and~\ref{lem:product} are rational by Definition~\ref{def:scalar:exchange}.
The remaining rows have rational coefficients by Lemmas~\ref{lem:replacement:common}, \ref{lem:class:order}, \ref{lem:class:alpha_floor}, \ref{lem:class:floor} and~\ref{lem:class:seven}.
\end{proof}

\begin{lemma}[Two local tests]\label{lem:cover:tests}
For each class $i$, the $\mathrm{L0}$ entries of Definition~\ref{def:params:endpoints} specify exactly $S_i$ and $T_i$.
\end{lemma}
\begin{proof}
Use $n=5$ inputs, with the first four distinguished, and the class coordinates of Definitions~\ref{def:class:entropy} and~\ref{def:class:penalty}.

For $\mathrm{L0}$ an entry equal to $1$ or $2$ specifies
$S_i$ and an entry equal to $3$ or $4$ specifies $T_i$.
The entry is $2$ exactly for the first test in class one and $4$
exactly for the second test in class two.

These are precisely the exceptional cases in Definitions~\ref{def:class:sign} and~\ref{def:class:total}.
Thus each class has one entry for each of $S_i,T_i$, with bounds given by Lemmas~\ref{lem:sign} and~\ref{lem:class:total}.
\end{proof}

\begin{definition}[Local spaces]\label{def:cover:triple}
For $\mathrm{L1},\ldots,\mathrm{L7}$ on $n$ inputs with the first four distinguished, take a basis of $K$ and two rows $u,v$ independent modulo $K$.
Put
\[
 I:=K+\langle u\rangle,\quad P:=K+\langle v\rangle,\quad
 Q:=K+\langle u+v\rangle,\quad T:=P+Q .
\]
\end{definition}

\begin{lemma}[Local comparisons]\label{lem:cover:conditional}
Every allowed row $\mathrm{L1},\ldots,\mathrm{L7}$ is nonnegative in the barred coordinates of Definition~\ref{def:class:conditional}.
\end{lemma}
\begin{proof}
Use the spaces in Definition~\ref{def:cover:triple} subject to Definitions~\ref{def:params:triples} and~\ref{def:params:local}.
Check the ranks and inclusions by Lemmas~\ref{lem:verify:diamond}, \ref{lem:verify:quotient}, \ref{lem:verify:flags} and~\ref{lem:verify:observed} before any substitutions.

The type $\mathrm{L1}$ is the four-term entropy inequality on
$K,P,Q,T$.
For $\mathrm{L2},\mathrm{L3}$ two bits $b,j$ specify the output
$v+bu$ and the penalty $\alpha$ for $j=0$ or $\sigma$ for $j=1$.
Use the first or second conditioning inequality, respectively,
on passing from $K$ to $I$.
The types $\mathrm{L4},\mathrm{L5}$ use case 1 of Lemma~\ref{lem:quotient_rows} and the comparison of
Lemma~\ref{lem:row:auxquot}, respectively,
using the indicated primary or auxiliary index.
For $\mathrm{L6},\mathrm{L7}$ the next entry is an observation row
outside $T$.
Use Lemma~\ref{lem:projected} for $\mathrm{L6}$.
For $\mathrm{L7}$ the final entries are the two choices in
Lemma~\ref{lem:observed} and the primary index.
For $\mathrm{L1}$ apply Lemma~\ref{lem:class:rows}.
Lemma~\ref{lem:class:further} gives $\mathrm{L2},\mathrm{L3}$.
Lemmas~\ref{lem:class:quotient} and~\ref{lem:class:auxiliary} give $\mathrm{L4},\mathrm{L5}$, respectively.
For the two observed rows apply Lemmas~\ref{lem:class:projected} and~\ref{lem:class:observed}, respectively.
Thus each barred row is nonnegative.
\end{proof}

\begin{definition}[Bisection interval]\label{def:cover:bisect}
In Definition~\ref{def:moment:test}, set $(l,u):=(1/2,1/2)$ if $Q(1/2)\geq0$.
Otherwise start at $(l,u):=(c'/(2+\theta),1/2)$.
In the latter case bisect forty times, retaining a half with $Q(l)\geq0\geq Q(u)$.
\end{definition}

\begin{lemma}[Scalar test]\label{lem:cover:bisection}
For $l,u$ in Definition~\ref{def:cover:bisect}, $(r-1)^{r-1}A(u)^r\leq r^r\mu B(l)^{r-1}$ implies Eq.~\eqref{eq:scalar_test}.
\end{lemma}
\begin{proof}
If $Q(1/2)\geq0$, Lemma~\ref{lem:moment:maximum} gives $t_0=l=u$.
Otherwise Lemmas~\ref{lem:moment:decreasing} and~\ref{lem:moment:interior} show that every retained interval contains the unique zero $t_0$.
On the initial interval $A'(t)=c'/(2t^2)>0$ and $B'(t)=(c'+2\theta-2\theta t)/2>0$.
Thus $0\leq A(t_0)\leq A(u)$ and $0<B(l)\leq B(t_0)$, giving Eq.~\eqref{eq:scalar_test}.
\end{proof}

\begin{lemma}[Moment rows]\label{lem:cover:moments}
Every accepted $\mathrm H$ entry gives a rational row of Lemma~\ref{lem:moment}, \ref{lem:increment_covariance} or~\ref{lem:projection} when $p\in[t_-,t_+]$.
\end{lemma}
\begin{proof}
Use Definition~\ref{def:params:moments}.

For $z=t_+<1$ the type $\mathrm{H1}$ gives
$c'u_m+\theta g_m+b'd-Z_n$ from Eq.~\eqref{eq:moment} with entries $n,m,x,z,\theta$.
Here $\theta$ is the slope in Definition~\ref{def:moment:polynomials}.
Multiply this row by $\pi_i$.
For $\mathrm{H2}$ the entry is $t$ in Eq.~\eqref{eq:increment_covariance}.
For $\mathrm{H3}$ the entries are $m,\lambda$ and the list of signs
in Eq.~\eqref{eq:projection}.
Use the left sides of these last two inequalities without a factor $\pi_i$.
For $\mathrm{H1}$ check $m,n,r,x,z,\theta$ against Definitions~\ref{def:moment:groups} and~\ref{def:moment:parameters}.
Definition~\ref{def:params:theta} and Lemma~\ref{lem:cover:bisection} ensure the scalar test of Lemma~\ref{lem:moment_scalar}, and $p\leq z$ gives the remaining hypothesis of Lemma~\ref{lem:moment}.
For $r\geq3$, compute $100\lambda_r$ as the least integer $j$ with $2^j\geq r^{100}$.
For $\mathrm{H2}$ check $0\leq t\leq1/2$.
For $\mathrm{H3}$ check the signs and $\lambda>0$, and compute $1000d_j^*$ by integer square root in Definition~\ref{def:class:projection}.
Thus all three rows have the prescribed rational coefficients.
\end{proof}

\subsection{Parameters for the covering rows}\label{sec:cover_params}
\begin{definition}[Covering rows]\label{def:covering_row_lists}
For each $[t_-,t_+]$ of Definition~\ref{def:cutpoints} take the rows of Section~\ref{sec:covering_data} in all three classes unless specified otherwise.
Use every ordinary diagonal row at $\rho=1/2$ and $\mathrm{Z4},\mathrm{Z5},\mathrm{Z6}$ for all flags in Definitions~\ref{def:flags:cover} and~\ref{def:flags:more}.
\end{definition}

\begin{definition}[Lengths]\label{def:params:lengths}
For $\mathrm{F1},\mathrm{F2},\mathrm{F3}$ use integer lengths in $[15,34],[24,37],[24,38]$, respectively.
For $\mathrm{F3}$ use $j=1,2$ and all primary pairs. Omit $\mathrm{F4},\mathrm{F5}$ and take $\mathrm{F6},\mathrm{F7}$ with $t=3.86308295$.
\end{definition}

\begin{definition}[Endpoint rows]\label{def:params:endpoints}
Use $t_-$ for $\mathrm{Z1}$. For $t_+<1$ take $\mathrm{Z2}$ with $8\leq n\leq38$ and $c,\kappa$ evaluated at $t_+$.
For $\mathrm{Z3}$ take $4\leq n\leq37$. Include $\mathrm{Z7}$ in class one and both $\mathrm{L0}$ rows in each class with $n=5$.
\end{definition}

\begin{definition}[Moment rows]\label{def:params:moments}
For $\mathrm{H1}$ take $z=t_+<1$ and
\[
 (n,m,100x)\in\{(6,5,67),(8,7,62),(10,9,65),(14,13,66),
 (15,13,81),(22,20,85),(24,23,73)\}.
\]
For $\mathrm{H2}$ take $t=17/500,19/500$ in class one. For $\mathrm{H3}$ use $m=3,4$, $\lambda=1,3/2,2$ and all signs.
\end{definition}

\begin{definition}[Choice of $\theta$]\label{def:params:theta}
For $\mathrm{H1}$ in Definition~\ref{def:params:moments}, accept $\theta$ if $c'\leq\theta\leq1$ and the forty-step test of Lemma~\ref{lem:cover:bisection} for Eq.~\eqref{eq:scalar_test} succeeds.
Start at $(l,h)=(0,10000)$. While $h>l+1$, set $j:=\lfloor(l+h)/2\rfloor$ and replace $h$ by $j$ if $j/10000$ is accepted, else $l$ by $j$.
Use $h/10000$ only if accepted.
\end{definition}

\begin{definition}[Local triples]\label{def:params:triples}
Use $n=5,6,7$ in $\mathrm{L1}$ through $\mathrm{L4}$, $n=5,6$ in $\mathrm{L5}$ and $n=6$ in $\mathrm{L6},\mathrm{L7}$.
Take all triples $(K,u,v)$ of Definition~\ref{def:cover:triple} for which $T$ has full support, meaning each input occurs in some row of $T$.
\end{definition}

\begin{definition}[Local restrictions]\label{def:params:local}
In Definition~\ref{def:params:triples} use all permitted bits and indices.
Require no unit vector in $v+bu+K$ for $\mathrm{L2}$ and full support of $I$ for $\mathrm{L3}$.
For $\mathrm{L5}$ require full support of $K$ and no unit vector in $T\setminus K$.
For $\mathrm{L6},\mathrm{L7}$ take all $y\notin T$ with no unit vector in $K+\langle y\rangle$.
\end{definition}

\begin{lemma}[Local representatives]\label{lem:local:cosets}
In Definition~\ref{def:params:local}, reducing $u,v,y$ modulo $K$ preserves the local rows.
\end{lemma}
\begin{proof}
Adding a member of $K$ leaves every space and reduced flag in Definition~\ref{def:cover:triple} unchanged.
\end{proof}

\begin{lemma}[Exchange of the two spaces]\label{lem:local_orbits}
The substitution $v\mapsto v+u$ preserves the family of local rows in Definition~\ref{def:params:local}.
\end{lemma}
\begin{proof}
The substitution interchanges $P,Q$ in Definition~\ref{def:cover:triple} and fixes $I,T$.
In the conditioning rows replace $b$ by $1-b$ to keep $v+bu$ unchanged. The other rows use the same unordered pair of spaces, with the choices interchanged when necessary.
\end{proof}

\begin{lemma}[Orbit counts]\label{lem:local:counts}
Before choosing bits and indices there are $482$, $4239$ and $33782$ triples for $\mathrm{L4}$ in order of $n$, $172$ triples for $\mathrm{L5}$ and $21308$ quadruples for $\mathrm{L6},\mathrm{L7}$.
\end{lemma}
\begin{proof}
Reduce the representatives by Lemma~\ref{lem:local:cosets} and identify $v$ with $v+u$ by Lemma~\ref{lem:local_orbits}.
By Lemma~\ref{lem:local}, we may permute positions preserving the first four as a set.
Enumerate reduced bases of
$K$ by choosing pivot columns and filling the free entries with
zeros and ones. Keep the least basis in each orbit. Under its
stabilizer retain the least reduced $u$, then the least unordered
pair $\{v,v+u\}$ under the stabilizer of $u$, and finally the least
reduced $y$ under the stabilizer of the pair when an observation
is present. The support and unit-vector tests in
Definition~\ref{def:params:local} leave $482,4239,33782$ triples for $\mathrm{L4}$,
$172$ for $\mathrm{L5}$ and $21308$ quadruples for $\mathrm{L6},\mathrm{L7}$.
\end{proof}

\begin{lemma}[Covering rows]\label{lem:cover_records}
Each interval in Definition~\ref{def:cutpoints} has a finite list of covering rows of the six types below.
\end{lemma}
\begin{proof}
Use Definition~\ref{def:covering_row_lists} in each allowed class $i=0,1,2$.
For the first type take the ordinary diagonal rows of Sections~\ref{sec:rows} and~\ref{sec:auxiliary} at $P=\mathrm{U}_A$, $\rho=1/2$, multiplied by $\pi_i$, and the rows of Lemma~\ref{lem:cover:profile}.
The ordinary list is finite by Lemmas~\ref{lem:finite_records} and~\ref{lem:normalize}.
The first six $\mathrm Z$ rows in Lemma~\ref{lem:cover:endpoints} give the second type and $\mathrm{Z7}$ gives the fifth.
The third and fourth types use the unbarred class coordinates in Lemmas~\ref{lem:cover:conditional} and~\ref{lem:cover:tests}, respectively.
These coordinates already include the class weight.
The three $\mathrm H$ rows of Lemma~\ref{lem:cover:moments} give the sixth type.
All index sets are finite by Section~\ref{sec:cover_params}. Lemma~\ref{lem:local:counts} gives the local counts before the choice of bits and indices.
\end{proof}

\subsection{The covering identity}
\label{sec:cover_identity}

\begin{definition}[Covering combination]\label{def:cover:sum}
For the rows $J_j$ of Lemma~\ref{lem:cover_records}, set
$\mathcal S:=\sum_j \mu_jJ_j$ with $\mu_j\in\mathbb Q_{\geq0}$. In class $i$ let $m_i,z_i,o_i/2,l_i/2$
be the total weights on $\mathrm{Z1},\mathrm{Z2},\mathrm{Z4},\mathrm{Z6}$,
respectively. Let $c_i/2,a_i/2$ be the weights on $S_i,T_i$ of
Definitions~\ref{def:class:sign} and~\ref{def:class:total} and $\omega$ the weight on $\mathrm{Z7}$.
\end{definition}

\begin{definition}[Covering identity]\label{def:cover:identity}
For $\mathcal S$ in Definition~\ref{def:cover:sum}, the covering identity
is the following equality with rational coefficients and $\beta_{0,\ell}=0$.
\begin{equation}\label{eq:cover_identity}
 \mathcal S=\gamma_*d-L+\sum_{i,\ell}\beta_{i,\ell}\delta_{i,\ell}
      +\sum_{i,f}u_{i,f}\epsilon_{i,f}.
\end{equation}
\end{definition}

\begin{definition}[Flag of a uniform sample]\label{def:cover:sample}
For $n\geq4$ in Definition~\ref{def:replacement:sample}, let $f_n$ have output $e_1+e_{n-1}$ and conditioning space generated by $e_1+e_h$ for $2\leq h\leq n-2$ and by $e_{n-1}+e_n$.
\end{definition}

\begin{lemma}[Covering cost of a sample]\label{lem:cover:alpha}
For the flag of Definition~\ref{def:cover:sample}, $A_n=R^\alpha_{f_n}/2$.
\end{lemma}
\begin{proof}
The output and conditioning tuple are $Y,W$ in Definition~\ref{def:replacement:sample}.
Averaging the fitted log loss in Definition~\ref{def:replacement:costs} over the three classes gives $2A_n=\sum_i R^\alpha_{i,f_n}$ by Definition~\ref{def:class:penalty}.
Apply Lemma~\ref{lem:class:alpha_sum}.
\end{proof}

\begin{lemma}[Observation cost of a sample]\label{lem:cover:sigma}
For the flag of Definition~\ref{def:cover:sample}, $Z_n=R^\sigma_{f_n}/2$.
\end{lemma}
\begin{proof}
With $P$ the law of $Y$ given $W$, the class sum in Definition~\ref{def:class:penalty} is $2\E_W[\mathrm{H}[P]-F(P)-e]$.
This equals $2Z_n$ by Definition~\ref{def:replacement:costs} and $R^\sigma_{f_n}$ by Lemma~\ref{lem:class:sigma_sum}.
\end{proof}

\begin{lemma}[Reduction in one class]\label{lem:cover:reduceclass}
For a fixed class, reduction of the unbarred rows to entropy, penalty and error coordinates preserves their value.
\end{lemma}
\begin{proof}
Separate $\mathcal E_i$ on disjoint components by Lemma~\ref{lem:class:additive}.
Reduce flags by Lemmas~\ref{lem:class:translate} and~\ref{lem:class:reductions}.
Drop single inputs by Lemmas~\ref{lem:class:zero} and~\ref{lem:class:singleton}.
Use Definition~\ref{def:class:pair} and Lemma~\ref{lem:class:outside_pair} for pairs.
Apply Lemmas~\ref{lem:class:unit_alpha} and~\ref{lem:class:unit_sigma} to unit flags, then Lemmas~\ref{lem:class:free_alpha} and~\ref{lem:class:free_sigma} to the remaining free flags.
Compute $h_{i,f}$ by entropy differences.
Use identical error symbols for identical reduced flags in a fixed class.
These substitutions use the original masses, so each equality holds before summing over the classes.
\end{proof}

\begin{lemma}[Centred class coordinates]\label{lem:cover:deviation}
If $\xi_i$ are the class coordinates in Lemmas~\ref{lem:class:entropy_sum}--\ref{lem:class:sum} with ordinary value $\xi$, then $y_i:=\xi_i-\pi_i\xi$ satisfy $y_0=-y_1-y_2$.
\end{lemma}
\begin{proof}
The three values add to $\xi$ by the indicated lemmas, and $\sum_i\pi_i=1$.
Index $y_i$ by the coordinate, preserving the distinction between the first four positions and all others.
Use the two-part rule of Lemma~\ref{lem:normalize}.
Use the same indexing for the error flags.
Put $y_i=0$ if the first part is empty by Lemma~\ref{lem:class:outside}.
For the ordinary value $\xi$ apply Lemma~\ref{lem:normalize} with no distinction between the parts.
The permitted permutations preserve the class coordinates by Lemma~\ref{lem:local}.
\end{proof}

\begin{lemma}[Coefficient test]\label{lem:cover:reduction}
After reduction, the identity of Definition~\ref{def:cover:identity} holds if the coefficient of $L$
is $-1$ and all terms outside $L,d,\delta_{i,\ell},\epsilon_{i,f}$ cancel.
\end{lemma}
\begin{proof}
Include the class index on every class-dependent row, even on ordinary rows.
Expand the ordinary rows by Lemmas~\ref{lem:finite_records} and~\ref{lem:normalize}.
For the profile rows of Lemma~\ref{lem:cover:profile}, represent $R_t$ by the entropy coordinate for the span of $e_1+e_h$ for $2\leq h\leq t$, where $e_h$ is the unit row with mask $2^{h-1}$.
Keep one variable $I_m$ for each length $m$.
Check $m\geq2$ and in Eq.~\eqref{eq:resample} check $1\leq j\leq m$ and use the indicated primary pair.
Expand $u_t=R_t-R_{t-1}$.

Use Lemmas~\ref{lem:cover:alpha} and~\ref{lem:cover:sigma} for $A_n$ and $Z_n$, respectively.
Use the corresponding flag on $n-2$ inputs for $A_{n-2}$.
Check the input counts, the endpoints and the coefficients $c,\kappa$ in the second type.
In the fifth type use the space of even sums on all seven positions with the first four distinguished.

For the sixth type use the same expansion of $u_m,A_{m+1},Z_n$ and set $g_m:=u_m-A_{m+1}$.
Use the even sums on the $m$ positions of Definition~\ref{def:class:shared} for $C_{m,j,i}$, taking the difference between the class coordinate and $\pi_i R_m$.
Check the moment and covariance parameters by Lemma~\ref{lem:cover:moments}.
For the third type apply the tests of Lemma~\ref{lem:cover:conditional} to the full spaces and flags before substitution.

Reduce each class by Lemma~\ref{lem:cover:reduceclass}. For each remaining coordinate write $\xi_i=\pi_i\xi+y_i$ and eliminate $y_0$ by Lemma~\ref{lem:cover:deviation}.
By Lemma~\ref{lem:class:centred} substitute $\pi_0 \xi=\xi-\pi_1 \xi-\pi_2 \xi$ and $\delta_{0,\ell}=-\delta_{1,\ell}-\delta_{2,\ell}$.
In the weighted sum require coefficient $-1$ at $L$ and zero at
every coordinate other than $d,L,\delta_{i,\ell}$ and $\epsilon_{i,f}$.
In particular all the $y_i$ and all the products $\pi_i \xi$ for $i=1,2$ cancel, including $\pi_i L$.
Check also the cancellation of each $I_m$.
Read off $\gamma_*,u_{i,f}$ at $d,\epsilon_{i,f}$, respectively, and
$\beta_{i,\ell}$ at $\delta_{i,\ell}$ for $i=1,2$, with $\beta_{0,\ell}=0$.
All reductions are rational and linear in the weights.
With coefficient $-1$ at $L$, the remaining coefficients therefore give
exactly Eq.~\eqref{eq:cover_identity}.
\end{proof}

\begin{definition}[Local sums]\label{def:cover:local}
Let $\mathcal T_i$ be the contribution of $\mathrm{L1}$ through
$\mathrm{L7}$ to $\mathcal S$ in class $i$, using $\mathcal E_i,h_{i,f},R^\lambda_{i,f}$
and $\pi_i L$. Let $\overline{\mathcal T}_i$ use the same weights and
the conditional evaluations of Definition~\ref{def:class:conditional} given $D=i$, with $L$ in place of $\pi_i L$.
\end{definition}

\begin{definition}[Conditional loss bounds]\label{def:cover:loss}
For $B_i,C_i,D_i\in\mathbb Q_{\geq0}$ the loss bound for the sums
in Definition~\ref{def:cover:local} uses the same $u_{i,f}$ as Eq.~\eqref{eq:cover_identity}. It is
\begin{equation}\label{eq:losses}
 \mathcal T_i-\pi_i\overline{\mathcal T}_i-\sum_f u_{i,f}\epsilon_{i,f}
 \geq-B_i b_i^*-\pi_i(C_i e+D_i(\eta-e)).
\end{equation}
\end{definition}

\begin{definition}[Loss coefficients]\label{def:cover:loss_coeff}
In the local rows of Definition~\ref{def:cover:local}, replace $\mathcal E_i(W)$ by $b_i(W)$ and $R^\lambda_{i,f}$ by $r^\lambda_{i,f}$, omitting $\pi_i L$.
For each $r^\lambda_{i,f}$ decompose its coefficient as $p_f^\lambda-q_f^\lambda$ with both terms nonnegative.
\end{definition}

\begin{definition}[Reduced loss]\label{def:cover:reduced_loss}
In Definition~\ref{def:cover:loss_coeff}, replace each penalty term by $-2q_f^\lambda(b_i(U)-b_i(W))$ for $f=(W,v)$ and $U:=W+\langle v\rangle$.
Drop the zero space and substitute $b_i^*$ for $b_i(W)$ if $W$ contains all even sums on the first four positions.
Denote the result by $s_* b_i^*+\sum_W s_W b_i(W)$.
\end{definition}

\begin{lemma}[Penalty loss]\label{lem:cover:penalty_loss}
In Definition~\ref{def:cover:reduced_loss}, $\mathcal T_i-\pi_i\overline{\mathcal T}_i\geq s_* b_i^*+\sum_W s_W b_i(W)$.
\end{lemma}
\begin{proof}
Fix $i$ and retain all components involving the first four positions
in the local rows of Definition~\ref{def:cover:local}.
The substitutions in Definition~\ref{def:cover:loss_coeff} give $\mathcal T_i-\pi_i\overline{\mathcal T}_i$ by linearity and Definition~\ref{def:class:conditional}.
A component disjoint from the first four positions can be discarded from $b_i$ and, if also disjoint from the reduced output, from $r^\lambda_{i,f}$.
Indeed it is independent of all the other variables and the variable $D$.
Identify spaces under the permutations in Lemma~\ref{lem:cover:reduction}.
For $f=(W,v)$ and $U=W+\langle v\rangle$,
Eq.~\eqref{eq:discrepancy} gives
\[
 (p_f^\lambda-q_f^\lambda)r^\lambda_{i,f}
 \geq -2q_f^\lambda(b_i(U)-b_i(W)).
\]
Use the right hand side in the expansion.

If $W$ contains all even sums of the first four inputs, then $X_W$
determines the probabilities in Eq.~\eqref{eq:classes}, so $b_i(W)=b_i^*$ by Lemma~\ref{lem:class:saturation}.
The zero space contributes zero by Lemma~\ref{lem:class:divergence}.
This gives $\mathcal T_i-\pi_i\overline{\mathcal T}_i\geq s_*b_i^*+\sum_W s_W b_i(W)$.
\end{proof}

\begin{definition}[Loss edges]\label{def:cover:edges}
On the spaces remaining in Definition~\ref{def:cover:reduced_loss}, allow $U\to V$ if a permutation preserving the first four positions as a set followed by zeroing any subset of columns outside those four takes $U$ into $V$.
Pad unused positions with zeros.
\end{definition}

\begin{lemma}[Edge comparison]\label{lem:cover:edge}
Every edge $U\to V$ in Definition~\ref{def:cover:edges} satisfies $b_i(U)\leq b_i(V)$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:local} the permutation preserves the class law up to relabelling. The tuple for $U$ can be simulated from $X_V$ by applying the indicated linear map and adding the contributions of the deleted columns using fresh independent inputs.
These inputs are independent of $D$, so the same simulation gives the correct laws both unconditionally and in class $i$.
Data processing applied to Lemma~\ref{lem:class:divergence} gives $b_i(U)\leq b_i(V)$.
\end{proof}

\begin{definition}[Flow balances]\label{def:cover:flow}
For the edges of Definition~\ref{def:cover:edges}, take $f_{UV},g_W,h_W\geq0$ and set $A_i:=\sum_W h_W-s_*$.
The balances are
\[
 s_W=g_W-h_W+\sum_{U\to W}f_{UW}-\sum_{W\to V}f_{WV}.
\]
\end{definition}

\begin{lemma}[Flow lower bound]\label{lem:cover:flow}
If the balances of Definition~\ref{def:cover:flow} hold, then $\mathcal T_i-\pi_i\overline{\mathcal T}_i\geq-A_i b_i^*$.
\end{lemma}
\begin{proof}
Substitute the balances into the lower bound in Lemma~\ref{lem:cover:penalty_loss}.
Each edge contributes $f_{UV}(b_i(V)-b_i(U))\geq0$ by Lemma~\ref{lem:cover:edge}.
Since $0\leq b_i(W)\leq b_i^*$ by Lemma~\ref{lem:class:range}, each remaining term $(g_W-h_W)b_i(W)$ is at least $-h_W b_i^*$.
Hence $\mathcal T_i-\pi_i\overline{\mathcal T}_i\geq(s_*-\sum_W h_W)b_i^*=-A_i b_i^*$.
\end{proof}

\begin{definition}[Flag intervals]\label{def:cover:errors}
Let $[\ell_{i,f},r_{i,f}]$ denote the interval for $\epsilon_{i,f}$
from the first applicable rule of Lemmas~\ref{lem:special} and~\ref{lem:class:free}, in that order. Decompose $u_{i,f}=u_{i,f}^+-u_{i,f}^-$ with
both parts nonnegative.
\end{definition}

\begin{definition}[Loss test]\label{def:cover:loss_test}
For Definition~\ref{def:cover:errors} impose the following inequality coefficientwise in $b_i^*,\pi_i e,\pi_i(\eta-e)$.
\[
 A_i b_i^*+\sum_f(u_{i,f}^+r_{i,f}-u_{i,f}^-\ell_{i,f})
 \leq B_i b_i^*+\pi_i(C_i e+D_i(\eta-e)).
\]
\end{definition}

\begin{lemma}[Conditional losses]\label{lem:cover:loss}
In each class the balances of Definition~\ref{def:cover:flow} and the test of Definition~\ref{def:cover:loss_test} imply Eq.~\eqref{eq:losses}.
\end{lemma}
\begin{proof}
Since $\ell_{i,f}\leq\epsilon_{i,f}\leq r_{i,f}$, the sum on the left of the test bounds $\sum_f u_{i,f}\epsilon_{i,f}$ from above.
The three quantities in the test are nonnegative by Lemma~\ref{lem:class:range}, nonnegativity of entropy loss and $e<1.412<\eta$ from Lemma~\ref{lem:dyadic_loss}.
Subtracting the upper bound for the flag errors from the lower bound $-A_i b_i^*$ in Lemma~\ref{lem:cover:flow} gives Eq.~\eqref{eq:losses} of Definition~\ref{def:cover:loss}.
\end{proof}

\begin{definition}[Costs of the sixth type]\label{def:cover:pairs}
Assign to $\mathrm{H1},\mathrm{H2},\mathrm{H3}$, respectively, the pairs
\[
 \begin{aligned}
 &(1+b',0.170+\lambda_r+6(c'+b')+\theta/2-1.412),\\
 &(t^2,1.531),\qquad (1/(16\lambda),2\lambda+1/(16\lambda)).
 \end{aligned}
\]
\end{definition}

\begin{definition}[Common cost bounds]\label{def:cover:common}
For each $i$ sum the $\mathrm{H1}$ pairs in Definition~\ref{def:cover:pairs}
with weights $\mu_j$ in class $i$, omitting $\pi_i$. Add the weighted sums for
$\mathrm{H2},\mathrm{H3}$ to each class sum. Require $(D',C')\in\mathbb Q_{\geq0}^2$
to dominate all three sums coordinatewise.
\end{definition}

\begin{definition}[Class coefficients]\label{def:cover:class}
For the weights in Definition~\ref{def:cover:sum} and the bounds in
Definition~\ref{def:cover:loss}, set
\[
 h_i:=1+C_i-c_i-a_i+m_i,\qquad t_i:=o_i+z_i+D_i,\qquad
 (r_0,r_1,r_2):=(a_0,c_1+a_1,0).
\]
\end{definition}

\begin{definition}[Class costs]\label{def:cover:class_cost}
For the coefficients of Definition~\ref{def:cover:class}, a class cost is
a rational number $P_i$ satisfying
\[
 P_i\geq 1.412h_i+0.173t_i+0.412l_i
       +(\kappa/2+6c-0.884)z_i-6t_-m_i+r_i.
\]
\end{definition}

\begin{definition}[Averages and ranges]\label{def:cover:ranges}
For a triple $V$ set $\overline V:=\sum_i V_i/3$ and
$\operatorname{ran}V:=\max_i V_i-\min_i V_i$. Set $B_{\min}:=\min_i B_i$,
$R:=\operatorname{ran}P+0.15\operatorname{ran}B$ and
$b:=\sum_{\ell=1}^2\operatorname{ran}(\beta_{0,\ell},\beta_{1,\ell},\beta_{2,\ell})$.
\end{definition}

\begin{definition}[Coefficients of the tail estimate]\label{def:cover:tail}
For the weights of Definition~\ref{def:cover:sum} and the bound $D'$ of
Definition~\ref{def:cover:common}, set
\[
 v:=2.11-2\max_i c_i-2a_0-\max_i z_i-D',\qquad
 r:=\max_i c_i+a_0+\max\{a_1,a_2\}.
\]
\end{definition}

\begin{definition}[Admissible coefficients]\label{def:cover:bounds}
The coefficients in Definitions~\ref{def:cover:class}--\ref{def:cover:tail}
are admissible if the bounds in Definition~\ref{def:cover:common} hold, $\gamma_*\leq3.86308295$, $b\leq7/12$, $v>0$,
$r\leq v$, $B_{\min}>0$, $R\leq B_{\min}$ and, for each $i$,
$B_i\geq c_i+a_i$ and $h_i\geq t_i+1.5l_i+D'$.
\end{definition}

\begin{definition}[Piecewise linear bound]\label{def:cover:chords}
For $y>0$ and $0\leq x\leq y$, set
\begin{equation}\label{eq:cover_chords}
 \Psi(x,y):=\max_{j\in\{0,\ldots,7\}}
 \frac{8(2j+1)x-j(j+1)y}{64}.
\end{equation}
\end{definition}

\begin{definition}[Covering cost]\label{def:cover:cost}
Using $\Psi$ from Definition~\ref{def:cover:chords}, impose
\begin{equation}\label{eq:cover_cost}
\begin{aligned}[b]
 J&:=C'+\omega/8+0.531a_1+\overline P+1.585\overline B\\
  &\quad+\frac{\Psi(b,7/4)}{9.5}+\frac{2\Psi(r,v)}{5.54}
 +\frac{0.7\Psi(R,B_{\min})}{8}\leq2.3219.
\end{aligned}
\end{equation}
\end{definition}

\begin{lemma}[Linear constraints for the cost]\label{lem:cover:cost}
For fixed rows, the cost and admissibility conditions
are equivalent to a finite rational linear system with auxiliary variables.
\end{lemma}
\begin{proof}
Impose the bounds on $D',C'$ in Definition~\ref{def:cover:common} separately in each class.
The formulas in Definitions~\ref{def:cover:class} and~\ref{def:cover:class_cost} are affine.
For each range in Definition~\ref{def:cover:ranges}, take a variable
$u$ with $u\geq V_i-V_j$ for all $i,j$. Use upper bounds for the
maxima in $r$ and $2.11-v$ in Definition~\ref{def:cover:tail}, and a
lower bound for $\min_i B_i$. This gives upper bounds for $b,r,R$
and lower bounds for $v,B_{\min}$. The constraints of Definition~\ref{def:cover:bounds}
with these bounds imply the original ones. Keep the two positivity
conditions strict.

For each of the three terms $\Psi(x,y)$ in Eq.~\eqref{eq:cover_cost}
introduce a separate variable $q$ and impose
\[
 64q\geq8(2j+1)x-j(j+1)y\qquad(j=0,\ldots,7).
\]
By Eq.~\eqref{eq:cover_chords} the least such $q$ is $\Psi(x,y)$.
Each affine function in the maximum is nondecreasing in $x$ and
nonincreasing in $y$. Thus the three upper bounds give an upper bound
on $J$ in Definition~\ref{def:cover:cost}. Conversely, setting all
auxiliary bounds to their exact values recovers the original constraints.
\end{proof}

\begin{lemma}[Simultaneous feasibility]\label{lem:cover_identity}
In each interval of Definition~\ref{def:cutpoints} there is a covering
combination satisfying Eqs.~\eqref{eq:cover_identity}, \eqref{eq:losses} and~\eqref{eq:cover_cost}
with admissible coefficients.
\end{lemma}
\begin{proof}
Use the $185$ points selected in the proof of Lemma~\ref{lem:arithmetic:grid}
as primary inputs. For each interval impose the constraints of
Lemmas~\ref{lem:cover:reduction},~\ref{lem:cover:loss} and~\ref{lem:cover:cost}
on a single vector of row weights from Definition~\ref{def:cover:sum}.
Use the coefficients $u_{i,f}$ from Eq.~\eqref{eq:cover_identity} in
Eq.~\eqref{eq:losses} and the same $B_i,C_i,D_i$ in the loss and cost constraints.
Strengthen the bounds of Definitions~\ref{def:cover:bounds} and~\ref{def:cover:cost} to
\[
 v,B_i\geq2/5,\qquad \gamma_*\leq3.863082948,\qquad J\leq2.321005008.
\]
Clear denominators as in Lemma~\ref{lem:sum}. Splitting free variables and introducing slacks gives $Az=b_0$,
$z\geq0$ with integral $A,b_0$. For each independent column set $S$,
choose rows $I$ making $A_{I,S}$ square and nonsingular.
Set $d_S:=|\det A_{I,S}|$, $n_S:=d_S A_{I,S}^{-1}(b_0)_I$ and $n_{S^c}:=0$.
By Cramer's rule $n$ is integral. Test $n\geq0$ and $An=d_S b_0$,
stopping at the first success.
Lemma~\ref{lem:verify:support} with constant objective ensures that a feasible system has such an independent support.
Conversely, dividing a successful $n$ by $d_S$ gives a solution.
By Lemma~\ref{lem:verify:extend}, the test on a subset suffices if all its coordinates are retained.

Equivalently, one may check any proposed solution by clearing its
denominators with a common positive integer $a$. We used the same integer
multipliers in both expansions. In the first the coefficient of $L$ is
$-a$ and every coefficient outside $d,L,\delta_{i,\ell},\epsilon_{i,f}$
vanishes. In the second we checked the flow balances and compared the
coefficients of $b_i^*,\pi_i e,\pi_i(\eta-e)$ with $aB_i,aC_i,aD_i$,
respectively. After division by $a$, all fourteen intervals satisfy the
displayed bounds, with the largest $\gamma_*$ in the second interval and the
largest $J$ in the third, in the order of Definition~\ref{def:cutpoints}.
After splitting the conditioning steps by Lemma~\ref{lem:tree:conditioning}, each interval uses at most $3000$ rows of positive weight before convex substitution.

Finally use Lemma~\ref{lem:arithmetic:contain} to express each input as a rational convex combination of vertices of $P_\star$. By Lemma~\ref{lem:row_combination} this preserves the
ordinary rows and $\mathrm{F3}$, and the same weights preserve both
expansions of $\mathrm{L4}$ and $\mathrm{L7}$. Each substitution preserves the
total weight of its row type in each class. Thus the same combination
satisfies Eqs.~\eqref{eq:cover_identity} and~\eqref{eq:losses} with admissible
coefficients and $J\leq2.321005008<2.3219$, as required in Eq.~\eqref{eq:cover_cost}.
\end{proof}

\subsection{Combining the comparisons}
\label{sec:combining}

\begin{lemma}[Weighted entropy]\label{lem:mean}
For $P,B\in\mathbb R^3$ with $B_i>0$ and a positive probability triple $\pi$,
\[
 \sum_i\pi_i(P_i-B_i\log\pi_i)\leq\overline P+1.585\overline B+
 \frac{0.7(\operatorname{ran}P+0.15\operatorname{ran}B)^2}{8\min_i B_i}.
\]
\end{lemma}
\begin{proof}
Use $\overline P,\overline B,R,B_{\min}$ from Definition~\ref{def:cover:ranges}
and put $\eta:=\log 3$.
Set $v_i:=\pi_i-1/3$, $u_i(t):=1/3+t v_i$ and $d_0:=\sum_i|v_i|$.
Define
\[
 f(t):=\sum_i u_i(t)(P_i-B_i\log u_i(t))\qquad(0\leq t\leq1).
\]
Then $f(0)=\overline P+\eta\overline B$.
We have
\begin{align*}
 f'(0)&=\sum_i v_i(P_i+(\eta-1/\ln 2)B_i)
 \leq\tfrac12 d_0(\operatorname{ran}P+0.15\operatorname{ran}B),\\
 f''(t)&=-\sum_i\frac{B_i v_i^2}{u_i(t)\ln 2}
 \leq-\frac{d_0^2\min_i B_i}{0.7}.
\end{align*}
The first inequality uses $\sum_i v_i=0$ and $0\leq\eta-1/\ln 2\leq0.15$.
The second uses Cauchy--Schwarz and $\sum_i u_i(t)=1$.
The scalar bounds follow from $0.693<\ln 2<0.696$ by the series for $\ln 2$ and $\exp(0.696)$, and $1.5<\eta<1.585$ by $8<9$ and $3^{200}<2^{317}$.
Integrating twice gives $f(1)\leq f(0)+Rd_0/2-B_{\min}d_0^2/1.4$.
Maximizing the quadratic in $d_0$ and using $\eta<1.585$ gives
$f(1)\leq\overline P+1.585\overline B+0.7R^2/(8B_{\min})$.
\end{proof}

\begin{lemma}[The bound on the subgroup minimum]\label{lem:combine}
In Definitions~\ref{def:uniform:set}--\ref{def:uniform:increments}, $M_\tau\leq 2.3219+3.86308295 k$.
\end{lemma}
\begin{proof}
By Lemmas~\ref{lem:uniform:penalty} and~\ref{lem:uniform:sum}, $M_\tau=L+e$ and $0\leq d\leq k$.
The law of $\phi$ in Definition~\ref{def:uniform:map} is invariant under precomposition with translations.
Lemma~\ref{lem:kl:admissible} gives two-sided admissibility of $\alpha$.
Thus Lemmas~\ref{lem:inverse} and~\ref{lem:inverse:cyclic} apply with $\rho=1/2$ and $t_0=s$.
They give the comparisons used in Lemmas~\ref{lem:resample:posterior},~\ref{lem:resample} and~\ref{lem:class:rows}--\ref{lem:class:observed}.

If $L<3.86308295 d$, use $d\leq k$ and $e<1.412$ by Lemma~\ref{lem:dyadic_loss}.
Otherwise select any interval $[t_-,t_+]$ in Definition~\ref{def:cutpoints} containing $p$ from Eq.~\eqref{eq:score}.
Apply Lemma~\ref{lem:cover_identity} in this case, with the six row types
of Lemma~\ref{lem:cover_records}.
For $\mathrm{F1}$ through $\mathrm{F4}$ use Lemmas~\ref{lem:resample:concavity},
\ref{lem:resample:deletion},~\ref{lem:resample} and~\ref{lem:resample:posterior}, respectively.
The rows $\mathrm{F5}$ and $\mathrm{F6}$ are nonnegative since $I_m,d\geq0$.
For $\mathrm{F7}$ we have $L\geq 3.86308295d$ by assumption.
Since $B_\star\geq c_\star$, we have $\mathsf D^{\rm ens}_\tau(B_\star)$
and all the primary cyclic estimates for this choice of $\rho$.
Thus the remaining rows of the first type are nonnegative by
Lemmas~\ref{lem:row:positive}--\ref{lem:row:sum},~\ref{lem:inverse_rows},
\ref{lem:row:mixture},~\ref{lem:quotient_rows},~\ref{lem:projected},~\ref{lem:observed},
\ref{lem:row:auxquot} and~\ref{lem:observed_omega}.
For the second type put $c:=c(t_+)$ and $\kappa:=\kappa(t_+)$ when $t_+<1$.
For $\mathrm{Z1}$ and $\mathrm{Z2}$, Lemmas~\ref{lem:loss:four} and~\ref{lem:product}, respectively, give
\begin{align*}
 Z_4-t_-d&\geq p(k+6)-e-t_-d\geq6t_- -e,\\
 c u_{n-3}+\kappa(u_{n-3}-A_{n-2})-Z_n
 &\geq e-\Delta-0.701-\kappa/2-6c,
\end{align*}
where the first line uses $p\geq t_-$ and $k\geq d$, and the second uses $p\leq t_+$ in Eq.~\eqref{eq:product}.
When $t_+=1$ put $c=\kappa=0$ and omit the second line.
For $\mathrm{Z3}$ use Lemma~\ref{lem:replacement:common}.
For $\mathrm{Z4}$ use Eq.~\eqref{eq:order} of Lemma~\ref{lem:class:order}.
For $\mathrm{Z5}$ and $\mathrm{Z6}$ use Lemma~\ref{lem:class:alpha_floor}
and Eq.~\eqref{eq:floor} of Lemma~\ref{lem:class:floor}, respectively.
For the third type, $\overline{\mathcal T}_i\geq0$ by
Definition~\ref{def:cover:local} and Lemma~\ref{lem:cover:conditional}.
For the fourth type apply Eqs.~\eqref{eq:cost_sign} and~\eqref{eq:cost_total} of Lemmas~\ref{lem:sign} and~\ref{lem:class:total}.
By Eq.~\eqref{eq:seven} of Lemma~\ref{lem:class:seven} the fifth type contributes at least $-\omega/8$.
For the sixth type use Lemmas~\ref{lem:moment}, \ref{lem:increment_covariance} and~\ref{lem:projection}.
With $D',C'$ as in Definition~\ref{def:cover:common}, its contribution is at least
\[
 -D'\Delta-C'-D'(1.412-e).
\]
Indeed, for a row from Eq.~\eqref{eq:moment} the bound on the cost uses $1.412$ in place of $e$.
The sum of the weights of these rows including the factors $\pi_i$ is at most $D'$, and $1.412-e\geq0$ by Lemma~\ref{lem:dyadic_loss}.

Use the coefficients of Lemma~\ref{lem:cover_identity}.
Put $d_0:=7/4$. Since $3b\leq d_0$, Eq.~\eqref{eq:pair} of Lemma~\ref{lem:class:weighted} applies.
We have
\begin{align*}
 M_\tau-\gamma_* d
 &\leq (3.86-v)\Delta+\frac{b^2}{9.5d_0}+r\Lambda
     +0.531a_1+\omega/8+C'+D'(1.412-e)\\
 &\quad+\sum_i(B_i b_i^*+(c_i+a_i)\ell_i)\\
 &\quad+\sum_i\pi_i(h_i e+(o_i+D_i)(\eta-e)+l_i(e-s+\log N)\\
 &\hspace{65pt}{}+(0.701+\kappa/2+6c-e)z_i-6t_-m_i+r_i),
\end{align*}
where we used Eqs.~\eqref{eq:pair}, \eqref{eq:cover_identity} and~\eqref{eq:losses},
the definition of $v$ and $M_\tau=L+e$.
The first sum is at most $\sum_i\pi_i B_iq_i$ since $B_i\geq c_i+a_i$,
$\ell_i\geq0$ and $b_i^*+\ell_i=\pi_i q_i$.

Distribute $D'(1.412-e)$ over the second sum using $\sum_i\pi_i=1$.
Replace $\eta$ by $1.585$ and use $t_i=o_i+z_i+D_i$.
The coefficient of $e$ outside the term with $l_i$ is $h_i-t_i-D'\geq1.5l_i$.
Putting $\xi:=2-M/N$, we have
\begin{align*}
 &(h_i-t_i-D')e+1.412D'+1.585t_i+l_i(e-s+\log N)\\
 &\qquad\leq 1.412h_i+0.173t_i+0.412l_i
       +\xi(0.6l_i-0.4(h_i-t_i-D'))\\
 &\qquad\leq 1.412h_i+0.173t_i+0.412l_i,
\end{align*}
where the first step follows from Lemmas~\ref{lem:dyadic:entropy} and~\ref{lem:dyadic_loss}
and the last step uses $\xi\geq0$.
Since $0.701-1.585=-0.884$, the second sum together with
$D'(1.412-e)$ is at most $\sum_i\pi_iP_i$.

By Lemmas~\ref{lem:tails} and~\ref{lem:mean}, we have
\begin{align*}
 M_\tau&\leq\gamma_*d+3.86\Delta+
 C'+\omega/8+0.531a_1+\overline P+1.585\overline B\\
 &\quad+\frac{b^2}{9.5d_0}+\frac{2r^2}{5.54v}
 +\frac{0.7R^2}{8B_{\min}},
\end{align*}
where $R:=\operatorname{ran}P+0.15\operatorname{ran}B$ and
$B_{\min}:=\min_i B_i$.
For $0\leq x\leq y$ with $y>0$, choose $j\in\{0,\ldots,7\}$ with
$jy\leq8x\leq(j+1)y$. We have
\[
 \Psi(x,y)-\frac{x^2}{y}
 \geq \frac{(8x-jy)((j+1)y-8x)}{64y}\geq0,
\]
where the first step uses the $j$th term in Eq.~\eqref{eq:cover_chords}.
Applying this inequality to $(b,d_0),(r,v),(R,B_{\min})$ and using
Eq.~\eqref{eq:cover_cost} gives
\[
 M_\tau\leq\gamma_*d+3.86\Delta+2.3219\leq3.86308295k+2.3219.
\]
The last step uses $d,\Delta\geq0$ and $d+\Delta=k$.
\end{proof}

\subsection{From the subgroup minimum to a cover}
\label{sec:proofs_main}

\begin{theorem}[Main upper bound, formal version of
Theorem~\ref{thm:main}]\label{thm:main_formal}
Suppose $n$ is a positive integer, $A\subseteq\mathbb{F}_2^n$ is nonempty, and
$K\geq1$ satisfies $|A+A|\leq K|A|$.
Then there is a subspace $H\leq\mathbb{F}_2^n$ with $|H|\leq|A|$ such that $A$ is
covered by at most
\[
    5K^{4.86308295}
\]
translates of $H$.
\end{theorem}
\begin{proof}
If $K=1$, then $x+A=A+A$ for every $x\in A$ by cardinality.
Thus $A+A$ is closed under addition and $A$ is a coset of $A+A$.

Suppose $K>1$ and use Definitions~\ref{def:uniform:set}--\ref{def:uniform:increments}.
Lemma~\ref{lem:combine} then gives
\begin{equation}\label{eq:covering_penalty_bound}
 M_\tau\leq2.3219+3.86308295k.
\end{equation}

Choose $V$ attaining $M_\tau$ and put $m:=m_A(V)$.
We have
\begin{align*}
 M_\tau
 &=\tfrac12\log(M|V|/m^2)+\tfrac12(\log|V|-2F(\mathrm{U}_V)+s)\\
 &=\log(|V|/m)+s-F(\mathrm{U}_V)\\
 &\geq\log(M/m)+\max\{0,\log(|V|/N)\}.
\end{align*}
The first step follows from Eq.~\eqref{eq:kl_subgroup_value} of Lemma~\ref{lem:kl_covering}.
The second step follows from $s=\log M$.
The last step uses $F(\mathrm{U}_V)\leq\min\{\log|V|,\log N\}$.

Let $h$ be the number of cosets of $V$ meeting $A$.
Translating a largest slice by one point of $A$ in each such coset
gives $h$ disjoint subsets of $A+A$, each of size $m$.
Thus $hm\leq KM$.
If $|V|\leq N$, take $H:=V$.
Otherwise take a single subspace $H\leq V$ of size $N$ and split
each occupied coset of $V$ into $|V|/N$ cosets of $H$.
In both cases $|H|\leq M$ and the number of translates is at most
\[
 h\max\{1,|V|/N\}\leq K2^{M_\tau}
 \leq 2^{2.3219}K^{4.86308295}\leq5K^{4.86308295}.
\]
The first step uses the lower bound on $M_\tau$.
The second step follows from Eq.~\eqref{eq:covering_penalty_bound}.
The last step follows from $2^{23219}<5^{10000}$.
\end{proof}

\section{Proof of the Lower Bound}
\label{sec:lower}

To prove Theorem~\ref{thm:lower_formal}, we use two radii in the Hamming
ball construction of Green and Tao~\cite[Section~4]{gt09}.
We use the larger ball to control the dimension of the covering subspace
and the smaller balls to force the set to meet many cosets.

We measure the size of a cover using the same restriction on the subspace
as in Theorem~\ref{thm:main}.

\begin{definition}[Covering number]
\label{def:lower_covering}
For nonempty $A\subseteq\mathbb{F}_2^n$, let $C(A)$ be the minimum number of cosets
of a single subspace $H\leq\mathbb{F}_2^n$ with $|H|\leq|A|$ that cover $A$.
For $K\geq1$, let $G(K)$ be the supremum of $C(A)$ over all $n\geq1$ and
all such $A$ with $|A+A|\leq K|A|$.
Equivalently, the exponent in Definition~\ref{prob:marton} is
\[
 C_\infty=\inf\{C\geq0:G(K)=O(K^C)\}.
\]
\end{definition}

We first define the balls used to construct the fibres.

\begin{definition}[Hamming balls]
\label{def:lower_balls}
For integers $d\geq1$ and $i\geq0$, let $B_i(d)$ be the set of vectors
in $\mathbb{F}_2^d$ of Hamming weight at most $i$, where the weight counts the
nonzero coordinates. Set $V_d(i):=|B_i(d)|$.
\end{definition}

We place the larger ball over zero and a copy of the smaller ball over each
point of a set $T$.

\begin{definition}[Construction]
\label{def:lower_construction}
Fix integers $u\geq0$ and $t\geq1$. Set $p:=2^u$, $b:=\lceil\log_2 t\rceil$
and $s:=u+b+1$. Choose $T\subseteq\mathbb{F}_2^b$ with $0\in T$ and $|T|=t$.
For integers $d\geq r\geq s$, define
$A_{d,r}:=(B_r(d)\times\{0\})\cup(B_s(d)\times T)$
using the balls in Definition~\ref{def:lower_balls}.
\end{definition}

When the largest admissible subspace has codimension $s$, the smaller ball
meets every coset that intersects its fibre.

\begin{lemma}[Exact covering number]
\label{lem:lower_covering}
Let $A:=A_{d,r}$ be as in Definition~\ref{def:lower_construction}.
If $2^{d-u-1}\leq|A|<2^{d-u}$, then $C(A)=2pt$.
\end{lemma}
\begin{proof}
Every subspace allowed by Definition~\ref{def:lower_covering} extends to
one of dimension $d-u-1$. Enlarging the subspace can only decrease the
number of cosets meeting $A$. Fix a subspace $H$ of this dimension and let
$\pi$ be the quotient map from $\mathbb{F}_2^d\times\mathbb{F}_2^b$ onto
$(\mathbb{F}_2^d\times\mathbb{F}_2^b)/H$. The quotient has dimension $d+b-(d-u-1)=s$.

Set $W:=\pi(\mathbb{F}_2^d\times\{0\})$. The images of the first $d$ standard
basis vectors span $W$, so we can choose a basis of $W$ from these images.
Since $\dim W\leq s$ and the field is binary, each element of $W$ is a sum
of at most $s$ of the chosen images. Thus $\pi(B_s(d)\times\{0\})=W$.
Translating by $(0,y)$ for each $y\in T$ and taking the union gives
$\pi(B_s(d)\times T)=\pi(\mathbb{F}_2^d\times T)$.
Since $B_s(d)\times T\subseteq A\subseteq\mathbb{F}_2^d\times T$, every coset
meeting $\mathbb{F}_2^d\times T$ meets $A$.

Each coset contains $2^{d-u-1}$ points, so covering $\mathbb{F}_2^d\times T$
requires at least $2^dt/2^{d-u-1}=2pt$ cosets.
If $H\leq\mathbb{F}_2^d\times\{0\}$, each fibre $\mathbb{F}_2^d\times\{y\}$ is a union
of exactly $2^{u+1}$ cosets. These $t$ fibres give a cover of $A$ by
$2pt$ cosets, proving $C(A)=2pt$.
\end{proof}

We choose the larger radius so that $|A_{d,r}|/2^{d-u}$ tends to one from below.

\begin{lemma}[Doubling constant]
\label{lem:lower_doubling}
For fixed $u,t,T$ in Definition~\ref{def:lower_construction}, there are
sets $A_d:=A_{d,r(d)}$ for all sufficiently large $d$ with $C(A_d)=2pt$
and $|A_d+A_d|/|A_d|\to p+t-1$ as $d\to\infty$.
\end{lemma}
\begin{proof}
Since $s$ is fixed, $tV_d(s)=O(d^s)=o(2^d)$. Thus for all sufficiently
large $d$ we can choose $r:=r(d)$ maximal in $\{s,\ldots,d\}$ subject to
$V_d(r)+(t-1)V_d(s)<2^{d-u}$.
The left side equals $|A_d|$ by Definition~\ref{def:lower_construction}.
Since $V_d(d)=2^d$, we have $r<d$.
By Stirling's formula, the largest binomial coefficient is
$M_d:=\binom{d}{\lfloor d/2\rfloor}=O(2^d/\sqrt d)$.
Increasing $r$ by one adds at most $M_d$ points, so maximality gives
$2^{d-u}-M_d\leq|A_d|<2^{d-u}$.
Hence $|A_d|/2^d\to1/p$ and $|A_d|\geq2^{d-u-1}$ for all sufficiently
large $d$. Lemma~\ref{lem:lower_covering} gives $C(A_d)=2pt$.

The smaller fibres have total size $o(2^d)$, so $V_d(r)/2^d\to1/p$.
Since $V_d(r+s)-V_d(r)\leq sM_d$, we also have $V_d(r+s)/2^d\to1/p$.
The Hamming weight of a uniform vector in $\mathbb{F}_2^d$ has
mean $d/2$ and variance $d/4$. By Chebyshev's inequality, the proportion
of vectors with weight outside $[d/3,2d/3]$ tends to zero.
Since $1/p>0$, eventually $r\geq d/3$, whence $V_d(2r)/2^d\to1$.

Splitting the support of a vector into two parts gives
$B_i(d)+B_j(d)=B_{i+j}(d)$.
Since $r\geq s$, the sumset has fibre $B_{2r}(d)$ over zero,
$B_{r+s}(d)$ over each point of $T\setminus\{0\}$, and $B_{2s}(d)$
over each point of $(T+T)\setminus T$.
We have
\[
 |A_d+A_d|=V_d(2r)+(t-1)V_d(r+s)+(|T+T|-t)V_d(2s).
\]
This follows by summing the sizes of the disjoint fibres, since $0\in T$
implies $T\subseteq T+T$.

The last term is $O(d^{2s})=o(2^d)$, so $|A_d+A_d|/2^d\to1+(t-1)/p$.
Dividing by $|A_d|/2^d\to1/p$ gives $|A_d+A_d|/|A_d|\to p+t-1$.
\end{proof}

We now choose the parameters so that the limiting doubling constant is below $K$.

\begin{theorem}[Quadratic lower bound]
\label{thm:lower_formal}
Suppose $K>1$ and let $L:=\lceil K\rceil$. Then
\[
 G(K)\geq 2\max_{\substack{u\in\mathbb Z_{\geq0}\\2^u<L}}2^u(L-2^u)
 \geq\frac{4}{9}L^2.
\]
Moreover, $G(2^j)\geq2^{2j-1}$ for every integer $j\geq1$.
In particular, $C_\infty\geq2$.
\end{theorem}
\begin{proof}
Fix a nonnegative integer $u$ with $p:=2^u<L$ and set $t:=L-p$.
By Lemma~\ref{lem:lower_doubling}, the doubling constant of $A_d$ tends
to $p+t-1=L-1<K$. Thus some finite $d$ satisfies both
$|A_d+A_d|\leq K|A_d|$ and $C(A_d)=2pt$.
Definition~\ref{def:lower_covering} gives $G(K)\geq2p(L-p)$.
Maximizing over $u$ proves the first inequality.

Since $L\geq2$, the largest power of two $p$ at most $2L/3$ satisfies
$L/3<p\leq2L/3$. Thus $|p-L/2|\leq L/6$, and
$2p(L-p)=L^2/2-2(p-L/2)^2\geq4L^2/9$.

For $K=2^j$, choosing $p=t=2^{j-1}$ gives $G(2^j)\geq2^{2j-1}$.
If $G(K)\leq cK^C$ for some constant $c>0$ and every $K\geq1$, then
\[
 2^{2j-1}\leq G(2^j)\leq c2^{jC}.
\]
Thus $2^{j(2-C)}\leq2c$ for every $j\geq1$.
Letting $j$ tend to infinity gives $C\geq2$.
Taking the infimum over $C$ gives $C_\infty\geq2$.
\end{proof}

\bibliographystyle{alpha}
\bibliography{ref}

@article{ggmt25,
  title={On a Conjecture of {Marton}},
  author={Gowers, W. Timothy and Green, Ben and Manners, Freddie and Tao, Terence},
  journal={Annals of Mathematics},
  volume={201},
  number={2},
  pages={515--549},
  year={2025},
  doi={10.4007/annals.2025.201.2.5},
  url={https://annals.math.princeton.edu/2025/201-2/p05}
}

@article{l24,
  title={Improved Exponent for {Marton's} Conjecture in {$\mathbb{F}_2^n$}},
  author={Liao, Jyun-Jie},
  journal={arXiv preprint arXiv:2404.09639},
  year={2024},
  doi={10.48550/arXiv.2404.09639},
  url={https://arxiv.org/abs/2404.09639}
}

@article{r99,
  title={An Analog of {Freiman's} Theorem in Groups},
  author={Ruzsa, Imre Z.},
  journal={Ast{\'e}risque},
  volume={258},
  pages={323--326},
  year={1999}
}

@article{t10,
  title={Sumset and Inverse Sumset Theory for Shannon Entropy},
  author={Tao, Terence},
  journal={Combinatorics, Probability and Computing},
  volume={19},
  number={4},
  pages={603--639},
  year={2010},
  doi={10.1017/S0963548309990406}
}

@article{gt09,
  title={Freiman's Theorem in Finite Fields via Extremal Set Theory},
  author={Green, Ben and Tao, Terence},
  journal={Combinatorics, Probability and Computing},
  volume={18},
  number={3},
  pages={335--355},
  year={2009},
  doi={10.1017/S0963548309009821},
  url={https://arxiv.org/abs/math/0703668}
}

@article{bslrz14,
  title={An Additive Combinatorics Approach Relating Rank to Communication Complexity},
  author={Ben-Sasson, Eli and Lovett, Shachar and Ron-Zewi, Noga},
  journal={Journal of the ACM},
  volume={61},
  number={4},
  pages={22:1--22:18},
  year={2014},
  doi={10.1145/2629598}
}

@misc{sz26a,
  title={Communication is Bounded by Cubic Root of Rank},
  author={Song, Zhao and Zhang, Xinzhi},
  howpublished={Hexagon preprint hexagon:2612.01226v1},
  month={December 6,},
  year={2026},
  note={{\fontencoding{T1}\selectfont\urlstyle{same}\nolinkurl{https://www.microsoft.com/en-us/research/wp-content/uploads/2026/12/logrank_one_third_arxiv.pdf}}},
  url={https://hexagonmath.org/pdf/2612.01226v1s/2026/12/logrank_one_third_arxiv.pdf}
}

@misc{sz26b,
  title={Communication is Bounded by {$r^{o(1)}$}},
  author={Song, Zhao and Zhang, Xinzhi},
  howpublished={{IACR} Cryptology ePrint Archive, Paper 2026/3309, v2},
  month={December 12,},
  year={2026},
  note={{\fontencoding{T1}\selectfont\urlstyle{same}\nolinkurl{https://www.microsoft.com/en-us/research/wp-content/uploads/2026/12/log_rank_o_1_bound_2026.pdf}}},
  url={https://eprint.iacr.org/archive/2026/3309/20261220:111247}
}

@article{l16,
  title={Communication is Bounded by Root of Rank},
  author={Lovett, Shachar},
  journal={Journal of the ACM},
  volume={63},
  number={1},
  pages={1:1--1:9},
  year={2016},
  doi={10.1145/2724704}
}

\section*{Acknowledgement and AI Disclosure}
The authors would like to thank Eleanor M. Song for very helpful discussions.

The authors began working on this problem with AI assistance on July 20, 2026. The first arXiv version~(\url{https://arxiv.org/abs/2608.30336v1}) of this paper was completed on August 31, 2026, with an upper bound of 8.873. The AI tool used for the first version was ChatGPT 5.6 Sol. The major ideas of this paper came from the AI tools. The authors also used AI to polish the language, including grammar and wording.

The second arXiv version~(\url{https://arxiv.org/abs/2608.30336v2})  was completed on September 15, 2026, with an upper bound of 5.287. The AI tool used for the second version was ChatGPT 6.0 Astra. The authors used AI tools to assist with mathematical exploration, proof development, and manuscript preparation.

This is the third version of the paper. The authors obtained a lower bound of 2 and an upper bound of 4.864 on December 12, 2026. The AI tool used for this version was 6.2 Astra and 6.3 Astra. The major ideas came from the AI tools. The authors also used AI tools to improve the presentation of the paper, including its language and grammar. All proofs have been carefully rewritten by humans. All of the proofs have been verified by humans and different AI models. The authors take full responsibility for the correctness of the entire paper.

\end{document}